\documentclass[a4paper,11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{mathpazo}
\usepackage{amsmath,amsthm,amssymb,mathtools,graphicx}
\usepackage[top=2.5cm,bottom=2.5cm,left=2cm,right=2cm]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=red,
urlcolor=blue,pdfencoding=auto,psdextra]{hyperref}
\usepackage{enumitem}
\setlist[itemize]{leftmargin=2em,itemsep=0.25em,topsep=0.35em}
\setlist[enumerate]{leftmargin=2.25em,itemsep=0.25em,topsep=0.35em}

\renewcommand{\P}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{The critical window of the Derrida–Retaux model}
\author{ChatGPT, directed by Igor Kortchemski \thanks{CNRS \& DMA, \'Ecole normale
sup\'erieure, PSL University,  75005 Paris, France,
\texttt{igor.kortchemski@math.cnrs.fr}}}
\date{}

\begin{document}
\nocite{AHM2025,Bertoin2017,Chen2026,CDDHLS2021,CDDS2020,CDHLS2019,CHS2022,CHS2024,CS2021,CEGM1984}
\nocite{deBranges1961,deBranges1968,DZ2010,DHV1992,DDS2024,DR2014,DS2020,DS2026,HMP2020,HS2018,KL2024,LZScaling2024,LZ2025Discrete,TC2001}
\maketitle

\begin{abstract}
We study the critical window of the integer-valued Derrida--Retaux recursion. For initial laws $(1-p)\delta_0+p\mathcal L(Y)$ with a finite exponentially weighted third moment and $p_c<1$, we prove a uniform local limit in the window $p=p_c+\lambda N^{-2}$. It yields the conjectured critical survival and mean asymptotics and identifies the constant in the essential singularity of the free energy. Under an exponential moment beyond $m$, we establish the subcritical exponential decay rate and its near-critical constant, proving the dual Derrida--Retaux conjecture in this class. The genealogy of positive-mass vertices, conditioned on the root mass, converges to a growth-fragmentation process, including convergence of the completed trees with their mass marks. At criticality, the limit is the cell system conjectured by Hu, Mallein and Pain. The proof combines moment estimates, an entire-function rigidity argument and geometric comparison. A Lean 4 formalization of all numbered results accompanies the paper.
\end{abstract}

\section{Introduction}\label{sec:intro}

The Derrida--Retaux model describes a competition between aggregation
and a fixed loss of mass. It was introduced by Derrida and
Retaux~\cite{DR2014}
as a simplified model of depinning in a disordered
medium, motivated by the hierarchical wetting model of Derrida, Hakim
and Vannimenus~\cite{DHV1992}; its recursive map had already appeared
in the spin-glass model of Collet, Eckmann, Glaser and
Martin~\cite{CEGM1984}. We study its critical transition through the
mass distribution, the free energy and the genealogy of a surviving
mass on the underlying deterministic tree.

A common family of continuum profiles connects these quantities.
The profiles describe exponentially weighted probabilities at masses
of the same order as the number of iterations. Their evolution
determines when the recursion leaves the critical regime, while ratios
of local probabilities determine the branching law of the genealogy.
We prove convergence of the discrete recursion to these profiles,
identify the constants on both sides of the transition, and establish
convergence of the conditioned genealogy.

Fix an integer $m\ge2$ and write $\beta=m-1$. The recursion is
\begin{equation}\label{eq:model}
 X_{n+1}\overset d=\left(X_n^{(1)}+\cdots+X_n^{(m)}-1\right)^+,
 \qquad \mathcal L(X_0(p))=(1-p)\delta_0+p\mathcal L(Y),
\end{equation}
where $X_n^{(1)},\ldots,X_n^{(m)}$ are independent copies of $X_n$.
It may be realized on the complete $m$-ary tree by placing independent
initial masses at its leaves and computing masses towards the root.

For the family $X_n(p)$ in~\eqref{eq:model}, we assume throughout
\begin{equation}\label{eq:hyp}
 Y\in\{1,2,\ldots\},\qquad \E[Y^3m^Y]<\infty,\qquad
 p_c:=\frac1{1+\E[(\beta Y-1)m^Y]}<1.
\end{equation}
Results formulated for other initial laws use their own stated hypotheses.
The free energy
$$
 F_\infty(p)=\lim_{n\to\infty}m^{-n}\E X_n(p)
$$
is well defined by the standard monotonicity bounds~\cite[(1.6)]{HS2018};
see also Lemma~\ref{lem:representation}. The criticality criterion of Collet, Eckmann, Glaser and Martin~\cite{CEGM1984}, in the general-$m$ form of Chen, Derrida, Hu, Lifshits and Shi~\cite[Theorem~1]{CDHLS2019}, gives $F_\infty(p)>0$ exactly when $p>p_c$.
We call a probability law $\mu$ on $\{0,1,\ldots\}$ critical if,
for $X_0\sim\mu$, $\E[(\beta X_0-1)m^{X_0}]=0$.
Every nonconstant critical law with a finite tilted third moment has the representation in~\eqref{eq:model} at $p=p_c$. The only constant critical law, $m=2$ and $X_0\equiv1$, is excluded by $p_c<1$ (Lemma~\ref{lem:representation}).

\subsection{The signed critical window}\label{sec:intro-window}

We consider $p=p_c+\lambda N^{-2}$ at generations and masses of order
$N$. The dependence on the initial law is encoded by
$$
 P_c=p_c\E[Y(Y+1)(\beta Y-1)m^Y],\qquad
 \kappa=\sqrt{\frac3{2p_cP_c}}.
$$
Here $P_c>0$, and $P_c$ is the initial value of the cubic invariant in Lemma~\ref{lem:identities}. For $c\in\R$, let $u_c$ solve $u_c''+cu_c=0$, $u_c(0)=0$, $u_c'(0)=1$, and let $T_c$ be its first positive zero:
\begin{equation}\label{eq:signed-sine}
 u_c(t)=
 \begin{cases}
  \sin(\sqrt c\,t)/\sqrt c,&c>0,\\
  t,&c=0,\\
  \sinh(\sqrt{-c}\,t)/\sqrt{-c},&c<0,
 \end{cases}
 \qquad
 T_c=\begin{cases}\pi/\sqrt c,&c>0,\\ \infty,&c\le0.\end{cases}
\end{equation}
Write $w_n(k;p)=\beta m^k\P(X_n(p)=k)$ for $k\ge1$. For $0<t<T_c$ and $x\ge0$, define
\begin{equation}\label{eq:profile-family}
 f_c(t,x)=\frac4{u_c(t)^2}
       \exp\!\left(-2\frac{u_c'(t)}{u_c(t)}x\right).
\end{equation}
Subscripts in $p_c$ and $P_c$ refer to criticality; in $u_c$, $f_c$ and
$T_c$, they denote the real parameter $c$.

\begin{theorem}[Signed local limit]\label{thm:window}
Under \eqref{eq:hyp}, let $p_N=p_c+\lambda_N/N^2$ with
$\lambda_N\to\lambda\in\R$, let $N\to\infty$ through real values, and set
$c=\kappa^2\lambda$.

\textup{(i) Coefficients and ordinary observables.}
Set $k_N(x)=1+\lfloor Nx\rfloor$. For every compact
$\mathcal K\subset\{(\ell,t,x)\in\R\times(0,\infty)\times[0,\infty):
t<T_{\kappa^2\ell}\}$,
\begin{equation}\label{eq:window-local}
 \sup_{(\ell,t,x)\in\mathcal K}
 \left|N^2w_{\lfloor Nt\rfloor}(k_N(x);p_c+\ell/N^2)
             -f_{\kappa^2\ell}(t,x)\right|\longrightarrow0.
\end{equation}
In particular, $N^2w_{\lfloor Nt\rfloor}(k_N(x);p_N)\to f_c(t,x)$
locally uniformly for $0<t<T_c$ and $x\ge0$. On the same time domain,
\begin{equation}\label{eq:window-survival}
 N^2\P(X_{\lfloor Nt\rfloor}(p_N)>0)\longrightarrow
 \frac4{\beta^2u_c(t)^2},\qquad
 N^2\E X_{\lfloor Nt\rfloor}(p_N)\longrightarrow
 \frac{4m}{\beta^3u_c(t)^2}
\end{equation}
locally uniformly.

\textup{(ii) Tilted moments.} For $j=0,1,2,3$,
\begin{equation*}
 N^{1-j}\sum_{k\ge1}k^jw_{\lfloor Nt\rfloor}(k;p_N)
 \longrightarrow\int_0^\infty x^jf_c(t,x)\dd x
\end{equation*}
locally uniformly while $u_c'>0$: on $(0,T_c/2)$ if $c>0$,
and $(0,\infty)$ otherwise. For $c>0$ the scaled moments tend to
$+\infty$ at each $t\in[T_c/2,T_c)$.
\end{theorem}

The total positive tilted mass is of order $N^{-1}$ while $u_c'>0$,
with masses of order $N$ described by $f_c$. For $c>0$, the profile
becomes constant in $x$ at $T_c/2$ and increasing in $x$ afterwards: its
moments are infinite from $T_c/2$ onwards, although local coefficient
convergence continues up to $T_c$. The ordinary survival probability
and mean are governed by masses of order one.

The exponential profiles and their parameter flow were introduced by
Derrida and Retaux~\cite[Section~3.2]{DR2014}; see also the form
in Chen, Dagard, Derrida and Shi~\cite[(24)--(26)]{CDDS2020}.
Theorem~\ref{thm:window} proves convergence of the discrete
recursion to this family and identifies the parameter $c$ from the
initial law.

At criticality, the local limit extends uniformly to all masses and yields the following asymptotics.

\begin{corollary}[Critical asymptotics]\label{cor:critical}\label{cor:higher-moments}
Under \eqref{eq:hyp}, write $X_n=X_n(p_c)$. Then
\begin{equation}\label{eq:critical-local}
 \sup_{k\ge1}
 \left|\beta n^2m^k\P(X_n(p_c)=k)-4e^{-2k/n}\right|
 \longrightarrow0.
\end{equation}
Moreover,
$\P(X_n>0)\sim4/(\beta^2n^2)$,
$\E X_n\sim4m/(\beta^3n^2)$ and
$\E[m^{X_n}]-1\sim2/(\beta n)$.
For $0<s<m$,
\begin{equation}\label{eq:critical-pgf}
 n^2\bigl(\E[s^{X_n}]-1\bigr)
 \longrightarrow\frac{4m(s-1)}{\beta^2(m-s)},
\end{equation}
locally uniformly in $s$. Conditionally on $X_n>0$, $X_n$ converges
in total variation to the geometric law
$\P(Z=k)=\beta m^{-k}$, $k\ge1$, with convergence of every positive
moment.
For every integer $r\ge1$ such that
$\E[Y^{\max(3,r)}m^Y]<\infty$,
\begin{equation}\label{eq:higher-moments}
 n^{1-r}\E[X_n^rm^{X_n}]
 \longrightarrow \frac{r!}{\beta 2^{r-1}}.
\end{equation}
\end{corollary}

For $m=2$, Collet, Eckmann, Glaser and Martin~\cite[Appendix~III]{CEGM1984}
predicted the survival and generating-function asymptotics
(see also~\cite[Section~3.2]{DR2014}), and Derrida and
Shi~\cite[(21) and~(24)]{DS2020} recorded the exponential profile and
tilted-moment predictions. For general $m$, Corollary~\ref{cor:critical}
settles Conjectures~1--4 of Chen, Derrida, Hu, Lifshits and
Shi~\cite{CDHLS2019} under~\eqref{eq:hyp}. Assuming an exponential
moment beyond $m$, Chen, Hu and Shi~\cite[Theorem~1.2]{CHS2022}
proved that survival and mean are $n^{-2+o(1)}$.

Shmalo~\cite[Corollary~1.4]{ShmaloNonuniversal} showed that
under~\eqref{eq:hyp}, if $n^2\P(X_n>0)$ converges, its limit is $4/\beta^2$.
He deduced the geometric limit and convergence of all positive conditional
moments from the survival asymptotic~\cite[Theorems~1.1 and~1.2]{ShmaloMoments}.
For each $0<r<3$, he also constructed critical laws with
$\E[X_0^rm^{X_0}]<\infty$ for which this asymptotic
fails~\cite[Theorem~1.3]{ShmaloNonuniversal}. A binary example
has $\liminf_n n^2\P(X_n>0)\le3/2$~\cite[Theorem~1.1]{ShmaloHeavy}.

\subsection{Free energy and the subcritical decay rate}\label{sec:intro-energy}

Derrida and Retaux~\cite[Section~3.2]{DR2014} conjectured that the free energy
has a Berezinskii--Kosterlitz--Thouless singularity of the form
\[
 F_\infty(p)=\exp\{-(C+o(1))/\sqrt{p-p_c}\}
 \qquad\text{as }p\downarrow p_c
\]
for some $C>0$.
Under~\eqref{eq:hyp} with $\P(Y\ge2)>0$, Chen, Dagard, Derrida, Hu,
Lifshits and Shi~\cite[Theorem~1.1]{CDDHLS2021} proved that
$F_\infty(p)=\exp\{-(p-p_c)^{-1/2+o(1)}\}$.

On the subcritical side, Chen, Hu and
Shi~\cite[(1.8)--(1.9), Theorem~1.1 and Problem~4.1]{CHS2024}
conjectured that the mean decays exponentially at rate
$r(p)=(p_c-p)^{1/2+o(1)}$ as $p\uparrow p_c$. They write $\kappa(p)$ for $r(p)$.
Assuming $\P(Y\ge2)>0$ and an exponential moment beyond $m$, they gave
two-sided logarithmic estimates, leaving existence of the rate open.
The next theorem proves this \emph{dual Derrida--Retaux conjecture}
under the stated hypotheses and identifies both constants.

\begin{theorem}[Free energy and subcritical decay]\label{thm:energy}
Under \eqref{eq:hyp},
\begin{equation}\label{eq:energy}
 \lim_{p\downarrow p_c}\sqrt{p-p_c}\,\log F_\infty(p)
 =-\frac{\pi\log m}{\kappa}.
\end{equation}
If also $\E[s_0^Y]<\infty$ for some $s_0>m$, then for $0<p<p_c$,
\begin{equation}\label{eq:rate-definition}
 r(p)=-\lim_{n\to\infty}\frac1n\log\P(X_n(p)>0)
     =-\lim_{n\to\infty}\frac1n\log\E X_n(p)
\end{equation}
exists in $(0,\infty)$, and
\begin{equation}\label{eq:dual}
 \lim_{p\uparrow p_c}\frac{r(p)}{\sqrt{p_c-p}}=2\kappa.
\end{equation}
\end{theorem}

The two positive constants $\pi\log m/\kappa$ and $2\kappa$ have product
$2\pi\log m$, independent of the law of $Y$.
For $p=p_c+N^{-2}$, the constant comes from the pole time $\pi/\kappa$
of the limiting profile: the predicted free-energy scale is
$m^{-\pi N/\kappa}$. This pole-time relation was proposed by Derrida
and Retaux~\cite[Section~3.2]{DR2014}; see also Chen, Dagard, Derrida
and Shi~\cite[(27)--(29)]{CDDS2020}.
For $p=p_c-N^{-2}$, the logarithmic slope in
mass of the subcritical profile tends to $-2\kappa$ as $t\to\infty$.
Section~\ref{sec:dual} relates this slope to the radius of exponential
moments uniform in the generation. The additional assumption is
needed for the subcritical conclusion: for
$\P(Y=k)\asymp m^{-k}k^{-5}$, \eqref{eq:hyp} holds but $r(p)=0$
for $0<p<p_c$ (Remark~\ref{rem:extra-moment}).

\subsection{Genealogies}\label{sec:intro-tree}

Realize~\eqref{eq:model} on the complete $m$-ary tree of height $H_N=\lfloor Nh\rfloor$. The \emph{red tree} consists of positive-mass vertices connected to the root through positive-mass vertices. Give each edge length $N^{-1}$ and divide masses by $N$. At depth $\lfloor Ns\rfloor$, write
\begin{equation}\label{eq:tree-process}
 \mu_N(s)=\sum_{v\in\mathcal R_{N,\lfloor Ns\rfloor}}
                  \delta_{X(v)/N},\qquad 0\le s\le H_N/N,
\end{equation}
where $\mathcal R_{N,j}$ is the red population at depth $j$. Unary chains are contracted, retaining their lengths and mass paths.

Seen from the root, a red vertex of mass $k$ has positive children of total mass $k+1$. Along a unary chain, this gives unit-speed growth after rescaling; at a branching, the mass is shared between the children. For $0<h<T_c$ and $x\ge0$, let $\mu^{c,h,x}$ be the cell system on $[0,h)$ started from mass $x$. Each cell grows at speed one; independently of the others, a cell of mass $y$ at time $s$ divides at rate
\begin{equation}\label{eq:window-tree-rate}
 \frac{2y}{u_c(h-s)^2}
\end{equation}
into masses $zy$ and $(1-z)y$, with $z$ uniform on $[0,1]$.
The spaces and metrics in the following statement are defined in
Section~\ref{sec:tree-defs}.

\begin{theorem}[Genealogies]\label{thm:tree}
Under \eqref{eq:hyp}, let $p_N=p_c+\lambda_NN^{-2}$ with
$\lambda_N\to\lambda\in\R$, $c=\kappa^2\lambda$ and $0<h<T_c$.
If $k_N$ are positive integers with $k_N/N\to x\ge0$, then, conditionally on
$X_{H_N}(p_N)=k_N$, the following hold.

\textup{(i) Mass process.} For every $0\le T<h$,
\begin{equation}\label{eq:tree-limit}
 \mu_N\Rightarrow\mu^{c,h,x}
 \quad\text{in }D([0,T],\mathcal N_f([0,\infty)))
 \text{ with the }J_1\text{ topology}.
\end{equation}

\textup{(ii) Truncated genealogies.} For every $0\le T<h$, ordered
genealogies truncated at $T$ converge in distribution in the finite
plane skeleton space $\mathbb S_T$. Corresponding edge mass paths
converge uniformly after linear identification of their lifetimes.

\textup{(iii) Complete marked trees.}
After compact completion, the complete trees converge in distribution
on rooted isometry classes for the rooted Gromov--Hausdorff distance.
With their closed incident-mass graphs they converge in distribution
on rooted decorated isometry classes for the distance $d_{\rm dec}$.

All conclusions also hold
conditionally on $X_{H_N}(p_N)>0$, with $x=0$.
\end{theorem}

The limiting split is uniform because the product of the exponential weights
of two children depends only on their total mass.
Chen, Dagard, Derrida and Shi~\cite[(64)--(72)]{CDDS2020} formally
derived lifetime and splitting laws for general scaling profiles.
Section~\ref{sec:tree} proves a transfer theorem under uniform local
limits, including root masses that vanish after rescaling.
For $c=0$ and $h=1$, Hu, Mallein and Pain~\cite[Theorem~4.5 and Remark~4.6]{HMP2020}
obtained this cell system in continuous time and conjectured the same
limit for the discrete recursion. See also Duquesne and
Shi~\cite[Introduction]{DS2026} and the comparison with the open tree
at the end of Section~\ref{sec:tree}.

\subsection{Related work}\label{sec:intro-related}

The AI-assisted working paper~\cite[Theorems~1 and~3]{DRAmplitudes} reports
the critical local limit~\eqref{eq:critical-local} and the survival
asymptotic under~\eqref{eq:hyp}. The argument uses de Branges' inverse
theorem for canonical systems to identify the limit of
$n(\E[m^{X_n}]-1)$. With a finite tilted fourth moment,
\cite[Theorem~9]{DRAmplitudes} gives the first correction
$4(m+1)(\log n)/(\beta^3 n^3)$ to the survival probability.

The accompanying notes~\cite[H46, Section~7]{DRNotes} report the profile
\eqref{eq:profile-family} for affine perturbations on both sides of criticality.
For~\eqref{eq:model}, their parameter $\lambda P_*/p_c$ is $c$, since
$P_*=3/(2P_c)=p_c\kappa^2$ by~\eqref{eq:critical-Pi}.
They also report the free-energy constant~\eqref{eq:energy}
and, under an exponential moment beyond $m$, the subcritical
rate and its asymptotic~\eqref{eq:dual}~\cite[H47 and H48]{DRNotes}.
For $m=2$, $Y\equiv2$ and $p=1/5+N^{-2}$, the expansion proposed
in~\cite[H53, H68, H69 and H71]{DRNotes} is
\[
 -\log_2 F_\infty(p)=U(N)+\Phi(U(N))+o(1),\qquad
 U(N)=\frac{4\pi}{5}N+\frac{e^2}{2}\log N,
\]
where $\Phi$ is nonconstant of period one.
The project describes the results of~\cite{DRAmplitudes,DRNotes}
as awaiting independent verification. Our proofs do not rely on them.

Chen~\cite[Theorem~1.1 in arXiv:2405.09741v1]{Chen2026} proved infinite differentiability
of the free energy when $\P(Y\ge2)>0$ and
$\E[s^Y]<\infty$ for every $1<s<m$.
Hu and Shi~\cite{HS2018} studied tail-dependent free-energy regimes.
For a random number of summands, Kotova and
Lotnikov~\cite[Theorem~1]{KL2024} gave sufficient conditions for
subcriticality and supercriticality; their subcritical criterion
assumes bounded offspring.
Li and Zhang~\cite[Theorem~1.3 and Corollaries~1.5, 1.6, 1.8 and~1.9]{LZ2025Discrete}
obtained sharp asymptotics for geometric-type marginals with
geometric offspring.
For solvable models on geometric Galton--Watson trees, Alsmeyer, Hu
and Mallein~\cite[Theorem~1.3 and (1.16)]{AHM2025} proved BKT
asymptotics, including an explicit boundary value for the constant.

Derrida, Duquesne and Shi~\cite[Sections~2.4 and~3]{DDS2024} studied
population and mass laws for the critical cell system and related it
to Bertoin's growth-fragmentations~\cite{Bertoin2017}. Duquesne and
Shi~\cite[Theorem~1.6]{DS2026} gave a Brownian-tree representation.
Li and Zhang~\cite[Theorems~2.8 and~5.5]{LZScaling2024} obtained a forward
process by aggregating with probability $a/k$ per step, accelerating
time by $k$ and dividing masses by $k$. Here we trace the genealogy
backwards from the root, with aggregation at every generation.

\subsection{Strategy of the proofs}\label{sec:intro-strategy}

Sections~\ref{sec:discrete}--\ref{sec:compact} establish uniform
window estimates and compactness. Coupling the Bernoulli choices
which select the nonzero leaf masses, then differentiating in $p$,
compares nearby parameters through a walk stopped when it reaches
zero. The moment recurrences and uniform control of cubic tails
determine the behaviour of any limiting profile as time tends to
zero. In
Section~\ref{sec:entrance}, two corrected moments remove the
perturbation terms from those recurrences. They turn the
Laplace-transform Riccati equation into a linear boundary problem
with bounded coefficients. An entire-function argument reduces its
solution to a polynomial, leaving a scalar equation which identifies
both the profile and its parameter.

Section~\ref{sec:energy} continues the profile by two-sided geometric
barriers. Near the supercritical pole, truncated profiles produce a
fixed law with positive free energy; comparison with the generation
at which it appears gives the logarithmic constant.
Section~\ref{sec:dual} treats the subcritical side: critical derivative
bounds extend the local limit to a small exponential tilt, and
trapping and escape for a scalar recursion locate the uniform moment
radius. Finally, Section~\ref{sec:tree} turns local coefficients into
conditional offspring kernels. Conditional independence permits
iteration over successive divisions, and population bounds give
convergence on finite truncations. Control of the largest
mass near the terminal height yields convergence of the completed
trees with their incident mass marks.

\subsection{AI use}

This work was developed through extensive, iterative interaction with OpenAI’s ChatGPT, including the use of multiple AI agents. ChatGPT proposed proof strategies and generated and revised substantial portions of the mathematical arguments and manuscript text. This contribution extended to the central arguments concerning the critical local limit theorem, the near-critical free-energy asymptotics, and the convergence of genealogies to a continuous growth-fragmentation process. The author selected the research questions and directed the investigation and successive revisions, including the simplification of arguments, organization of the manuscript and attribution of prior work. ChatGPT also assisted with literature searches and reference checks. Claude was used for editorial and bibliographic audits.

All numbered results of this paper, together with the results it uses from~\cite{CDHLS2019,CS2021}, are formalized in Lean~4 with Mathlib (about 70{,}000 lines). The formalization has no unproved step, uses only the standard axioms of Lean, and is available at \url{https://github.com/igor-kortchemski/Derrida-Retaux}. It was written entirely by AI agents. Claude Opus~5.5 (Anthropic), running in Claude Code, coordinated the work. GPT-6.2 Sol and GPT-6 Luna (OpenAI, through Codex), Kimi K3.1 Pro (Moonshot AI, through Open Math OS) and Claude Opus~5.5 wrote the proofs, following proof plans by GPT-6.2 Astra (OpenAI). Claude Sonnet~5.5 and Claude Opus~5.5 reviewed the statements and proofs. The author approved the Lean statements of the main results before the proofs were written, and these statements were then kept fixed. Independent AI reviewers compared each numbered result with its Lean counterpart. No human has read the Lean proofs line by line; their correctness rests on Lean's kernel. The formalization took about twelve hours of wall-clock time (18--19 November 2026), mostly unattended. It used about $2.0$ billion tokens: Kimi K3.1 Pro $0.95$ billion, Claude Opus~5.5 $0.58$ billion, GPT-6.2 Sol $0.38$ billion, GPT-6 Luna $63$ million, Claude Sonnet~5.5 $46$ million and GPT-6.2 Astra $17$ million. Almost all of these are input tokens, the agents' context re-read at each step and mostly served from cache. Output tokens, reasoning included, number about $7$ million.

\smallskip
\noindent\emph{Related formalizations and computations.}
Google DeepMind~\cite{DeepMindKL} formalized the criticality criteria
of Kotova and Lotnikov and documented amendments to the arXiv version.
Open Math Agents~\cite{OMAChen} formalized Chen's
bound~\cite[Lemma~4.4 in arXiv:2405.09741v1]{Chen2026} that
$\P(X_n=1)\le1/2$ for large $n$ when $m=2$ and $\P(Y\ge2)>0$.
For exact rational computations of~\eqref{eq:G} and~\eqref{eq:off-d}
with $m=2$ and finitely supported initial laws, see~\cite{BinaryDR}.

\clearpage
\tableofcontents
\clearpage

\section{Generating functions near the tilt point}\label{sec:discrete}

We first obtain estimates uniform in the window $|p-p_c|(n+1)^2\le\eta$.
The main input is a comparison between the derivatives in $p$ of two tilted moments, obtained from a random walk killed at zero. A block argument then turns moment bounds into a pointwise estimate for $w_n$.

Throughout this section, we suppress $p$ from the notation and use a superscript $c$ at $p=p_c$. Constants denoted by $C$ depend only on $m$ and the law of $Y$ and may change from line to line.

\subsection{Tilted moments and their recursions}\label{sec:tilted-moments}

Write $\zeta_n=\P(X_n=0)$, $G_n(z)=\E[z^{X_n}]$ and $g_n=G_n(m)$. We call $z=m$ the tilt point. For $v\ge0$, put
\begin{gather*}
 h_n(v)=(1+v)G_n\bigl(m(1+v)^{-\beta}\bigr),\qquad
 \varphi(v)=m(1+v)-(1+v)^m,\\
 d_n=\beta\E[X_nm^{X_n}]-g_n,\qquad
 \Pi_n=\prod_{j<n}g_j^\beta,\\
 K_n=\E[X_n(\beta X_n-1)m^{X_n}],\qquad
 P_n=\E[X_n(X_n+1)(\beta X_n-1)m^{X_n}].
\end{gather*}
In the recursion for $h_n$, the zero-state correction is proportional to $\varphi$, whose derivative vanishes at $v=0$.

We record the standard generating-function recursion and the
propagation of the criticality parameter~\cite[(7), (10), (13)]{CDHLS2019},
together with their differentiated forms in the coordinates used here.

\begin{lemma}[Generating-function identities]\label{lem:identities}
For every $p\in[0,1]$ and $n\ge0$, $\E[X_n^3m^{X_n}]<\infty$ and the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $z>0$, allowing infinite values,
\begin{equation}\label{eq:G}
 G_{n+1}(z)=z^{-1}G_n(z)^m+(1-z^{-1})\zeta_n^m.
\end{equation}
\item For $v\ge0$,
\begin{equation}\label{eq:h}
 h_{n+1}(v)=m^{-1}\bigl(h_n(v)^m+\zeta_n^m\varphi(v)\bigr).
\end{equation}
\item The first three right derivatives at zero are
\begin{equation*}
 h_n'(0)=-d_n,\qquad h_n''(0)=\beta K_n,\qquad
 h_n'''(0)=-\beta^2P_n+(m-2)\beta K_n.
\end{equation*}
\item The tilted moments satisfy
\begin{align}
 d_{n+1}&=g_n^\beta d_n,\qquad
 d_n=\frac{(p-p_c)\Pi_n}{p_c},\label{eq:off-d}\\
 K_{n+1}&=g_n^\beta K_n+g_n^{m-2}d_n^2-\zeta_n^m,\label{eq:off-K}\\
 P_{n+1}&=g_n^\beta P_n+3g_n^{m-2}d_nK_n
 +\frac{m-2}{\beta}g_n^{m-3}d_n^2(g_n+d_n).\label{eq:off-P}
\end{align}
\item At criticality, $P_n^c=P_c\Pi_n^c$.
\end{enumerate}
Terms with the factor $m-2$ are absent when $m=2$.
\end{lemma}

\begin{proof}
The inequality $X_{n+1}\le\sum_{i=1}^mX_n^{(i)}$ and independence propagate the finite tilted third moment from time zero. Splitting according to whether this sum vanishes gives~\eqref{eq:G}; the change of variables defining $h_n$ gives~\eqref{eq:h}.

The series
\begin{equation*}
 h_n(v)=\zeta_n(1+v)+\sum_{k\ge1}m^k\P(X_n=k)(1+v)^{-(\beta k-1)}
\end{equation*}
may be differentiated three times on $v\ge0$: the differentiated summands are dominated by a constant times $(1+k^3)m^k\P(X_n=k)$. Their values at zero give~(iii). Since
$\varphi'(0)=0$, $\varphi''(0)=-m\beta$ and
$\varphi'''(0)=-m\beta(m-2)$, differentiating~\eqref{eq:h} gives the three recursions in~(iv). In the third one, substitute~\eqref{eq:off-K} to cancel the terms in $\zeta_n^m$ and $g_n^\beta K_n$. Also
\begin{equation*}
 d_0=p\bigl(1+\E[(\beta Y-1)m^Y]\bigr)-1=(p-p_c)/p_c,
\end{equation*}
which proves the product formula for $d_n$. At $p=p_c$, $d_n=0$ and $P_0=P_c$, so~\eqref{eq:off-P} gives~(v). For $m=2$, this cubic invariant goes back to Collet, Eckmann,
Glaser and Martin~\cite[Appendix~III]{CEGM1984}.
Its general-$m$ form is recorded by Chen, Derrida, Hu, Lifshits
and Shi~\cite[equations~(18)--(19)]{CDHLS2019}:
expanding the polynomial in the definition of $P_n$ gives
$P_n=\beta m^3G_n'''(m)+(4m-5)m^2G_n''(m)+2(m-2)mG_n'(m)$, which at criticality is $m^2D_n(m)$ in their notation.
\end{proof}

The following lemma collects standard free-energy bounds and
elementary facts about the critical parametrization.
Part~\textup{(i)} is recorded in Hu and Shi~\cite[(1.6)]{HS2018}
and in Chen, Derrida, Hu, Lifshits and Shi~\cite[(2)]{CDHLS2019};
the binary bounds already appear, in shifted variables, in
Derrida and Retaux~\cite[(11)]{DR2014}.
Parts~\textup{(ii)--(iv)} are elementary consequences of the
criticality identity~\cite{CEGM1984,CDHLS2019} and the stated
assumptions. We include the short proofs.

\begin{lemma}[Critical laws and the free energy]\label{lem:representation}
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\E X_0<\infty$, then $m^{-n}\E X_n$ is nonincreasing and $m^{-n}(\E X_n-\beta^{-1})$ is nondecreasing; both converge to the same limit $F_\infty\in[0,\E X_0]$.
\item Under~\eqref{eq:hyp}, $p_c>0$ and $P_c\ge2(1-p_c)>0$.
\item Every nonconstant critical law $\mu$ with $\E_\mu[X^3m^X]<\infty$ has the representation in~\eqref{eq:model} at $p=p_c$, with $Y$ satisfying~\eqref{eq:hyp}. Here $p_c=\mu(X>0)$ and $\mathcal L(Y)=\mu(\,\cdot\mid X>0)$.
\item The only critical point mass is $m=2$, $X_0\equiv1$; it corresponds to $Y\equiv1$ and $p_c=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
The inequalities $m\E X_n-1\le\E X_{n+1}\le m\E X_n$ give the two monotonicities in~(i); the sequences differ by $m^{-n}/\beta$, and the first is nonnegative. For~(ii), the denominator defining $p_c$ is finite, and
$Y(Y+1)(\beta Y-1)\ge2(\beta Y-1)$ gives
$P_c\ge2p_c\E[(\beta Y-1)m^Y]=2(1-p_c)$.

For~(iii), write $q=\mu(X>0)$. Criticality excludes $q=0$; if $q=1$, the nonnegative variable $(\beta X-1)m^X$ has mean zero, forcing $\beta X=1$ almost surely. Thus $0<q<1$. Conditioning on positivity preserves the tilted third moment, and criticality becomes
$q\E[(\beta Y-1)m^Y]=1-q$, hence $p_c=q$. Finally, a point mass at $a$ is critical precisely when $\beta a=1$, proving~(iv).
\end{proof}

\subsection{Bounds in the critical window}\label{sec:window-bounds}

Set
\begin{equation*}
 W_n=\sum_{k\ge1}w_n(k),\qquad B_n=\sum_{k\ge1}k^3w_n(k),\qquad
 \mathcal W_\eta=\{(p,n)\in[0,1]\times\mathbb Z_{\ge0}:
 |p-p_c|(n+1)^2\le\eta\}.
\end{equation*}
\begin{lemma}[Window bounds]\label{lem:matching}
There are $\eta>0$ and $C<\infty$ such that, with $\epsilon=|p-p_c|$, uniformly on $\mathcal W_\eta$,
\begin{gather}
 |g_n-g_n^c|\le C\epsilon(n+1),\qquad
 |\log(\Pi_n/\Pi_n^c)|\le C\epsilon(n+1)^2,\label{eq:matching}\\
 P_n/\Pi_n=P_c+O(\epsilon(n+1)^2),\qquad
 K_n\le C(n+1).\label{eq:matching-P}
\end{gather}
Consequently $P_n\asymp(n+1)^2$, $|d_n|\le C\epsilon(n+1)^2$,
$W_n\le C/(n+1)$ and $B_n\le C(n+1)^2$.
\end{lemma}

\begin{proof}
\emph{Critical bounds and monotonicity.}
The criticality identity, the finite tilted third moment and
$\P(X_0=0)=1-p_c>0$ allow us to apply Chen, Derrida, Hu, Lifshits
and Shi~\cite[Theorem~3 and Propositions~1--2]{CDHLS2019}:
\begin{equation}\label{eq:coarse}
 g_n^c-1\asymp(n+1)^{-1},\qquad
 \Pi_n^c\asymp(n+1)^2\qquad(n\ge0).
\end{equation}
Their product through generation $n$ is $\Pi_{n+1}$; changing constants
covers the initial indices. Fix $A_0,C_\Pi$ with
$g_n^c-1\le A_0/(n+1)$ and $\Pi_n^c\le C_\Pi(n+1)^2$.

Couple the leaf masses as $Y\one_{\{U\le p\}}$, with $U$ uniform
and independent of $Y$. Since the recursion is nondecreasing in each
input, $X_n(p)$ is stochastically nondecreasing in $p$. Thus $g_n$ and
$\Pi_n$ are nondecreasing in $p$; for $p\le p_c$,
$1\le g_n\le g_n^c$ and $\Pi_n\le\Pi_n^c$.

\emph{The derivative of the tails.}
Differentiation of this Bernoulli leaf coupling is also used by
Chen~\cite[Lemma~3.1 and equation~(3.6) in arXiv:2405.09741v1]{Chen2026}.
The underlying convolution transport also appears in the
pivotal-vertex recursion of Chen, Hu and
Shi~\cite[proof of Theorem~2.2, (2.10)]{CHS2022}.
We record the resulting tail transport explicitly.
For fixed $n,k$, the probabilities $\P(X_n=k)$ and $\P(X_n\ge k)$ are polynomials in $p$. This follows by induction from the finite sums expressing $\P(X_{n+1}=k)$ and $\P(X_{n+1}<k)$. Put
$\chi_n(k)=m^k\partial_p\P(X_n\ge k)$ for $k\ge1$; by monotonicity, $\chi_n\ge0$.
At $p=0$ and $p=1$, derivatives are taken from within $[0,1]$,
equivalently by differentiating the polynomial continuation.
For $k\ge1$, the truncation at zero is accounted for by
$\{X_{n+1}\ge k\}=\{\sum_{i=1}^mX_n^{(i)}\ge k+1\}$.

Let $\Sigma_n$ be the sum of $\beta$ independent copies of $X_n$. Differentiating the convolution for $\P(X_{n+1}\ge k)$, using symmetry between its $m$ inputs and summation by parts, gives
\begin{equation*}
 \partial_p\P(X_{n+1}\ge k)
 =m\sum_{j=1}^{k+1}\partial_p\P(X_n\ge j)\P(\Sigma_n=k+1-j).
\end{equation*}
Define independent nonnegative integer-valued jumps $L_n$ by
$\P(L_n=i)=m^i\P(\Sigma_n=i)/g_n^\beta$, and put $\nu_n=\chi_n/\Pi_n$. Then
\begin{equation}\label{eq:nu-transport}
 \nu_{n+1}(k)=\sum_{j\ge1}\nu_n(j)\P(j+L_n-1=k),\qquad k\ge1.
\end{equation}
Thus $\nu_n$ is transported by a walk killed at zero. Under $\P_{r,j}$,
let $\mathsf R_r=j$, let $\mathsf R_{i+1}=\mathsf R_i+L_i-1$ for
$i\ge r$, and put $\tau=\inf\{i\ge r:\mathsf R_i=0\}$. Then
\begin{equation}\label{eq:nu-walk}
 \nu_n(k)=\sum_{j\ge1}\nu_r(j)\P_{r,j}(\mathsf R_n=k,\tau>n).
\end{equation}
Its mean increment is
$\E L_n-1=\beta\E[X_nm^{X_n}]/g_n-1=d_n/g_n$.

Write $V_n=\sum_k\nu_n(k)$ and $M_n=\sum_kk\nu_n(k)$.
Since $\nu_0(k)=m^k\P(Y\ge k)$, $V_0$ and $M_0$ are finite
and independent of $p$.
The jump mean $\E L_n$ is finite by Lemma~\ref{lem:identities}.
Tonelli applied to~\eqref{eq:nu-transport} gives
$V_{n+1}\le V_n$ and $M_{n+1}\le M_n+(\E L_n)V_n$,
so both moments remain finite by induction.
Since $j+L_n-1\ge0$ for $j\ge1$, killing at zero removes no
first-moment contribution, and therefore
\begin{equation}\label{eq:killed-moment}
 V_{n+1}\le V_n,\qquad M_{n+1}=M_n+(d_n/g_n)V_n.
\end{equation}

Summation by parts gives
$$
 g_n=1+\frac\beta m\sum_{k\ge1}m^k\P(X_n\ge k),\qquad
 d_n=-1+\frac{\beta^2}m\sum_{k\ge1}km^k\P(X_n\ge k).
$$
Integrate each tail derivative over $[q_1,q_2]\subset[0,1]$ and apply Tonelli, using $\chi_n\ge0$. We obtain
\begin{equation}\label{eq:parameter-derivative}
 g_n(q_2)-g_n(q_1)=\frac\beta m\int_{q_1}^{q_2}\Pi_nV_n\,\dd q,\qquad
 d_n(q_2)-d_n(q_1)=\frac{\beta^2}m\int_{q_1}^{q_2}\Pi_nM_n\,\dd q.
\end{equation}
In particular, if $V_n(q)\le C'M_n(q)/(n+1)$ throughout this interval, then
\begin{equation}\label{eq:g-by-d}
 g_n(q_2)-g_n(q_1)
 \le\frac{C'}{\beta(n+1)}\bigl(d_n(q_2)-d_n(q_1)\bigr).
\end{equation}

\emph{Killing and the window.}
Since $\P(L_i=0)=\zeta_i^\beta/g_i^\beta$ and
$g_i-1\ge\beta(1-\zeta_i)$, we have $\P(L_i>0)\le m(g_i-1)$.
Suppose $g_i-1\le A/(i+1)$ for $\lfloor n/2\rfloor\le i<n$.
A walk started from $j\le n-\lfloor n/2\rfloor$ at time $\lfloor n/2\rfloor$ survives to $n$ only if one of its next $j$ jumps is positive. A union bound gives a survival probability at most $2mAj/(n+1)$; for larger $j$, the bound $1\le2j/(n+1)$ suffices. Hence
\begin{equation}\label{eq:killed-mass}
 V_n\le\frac{C_A}{n+1}M_{\lfloor n/2\rfloor},
 \qquad C_A=2\max\{mA,1\}.
\end{equation}
This also holds at $n=0$.

For $p\ge p_c$, $M_n$ is nondecreasing. Choose $A=2A_0$ and
$C_1\ge eC_AC_\Pi/(\beta p_c)$, then choose $\eta>0$ so that
$\beta C_1\eta\le1$ and $C_1\eta\le A_0$.
We prove, by induction on $n$, uniformly for $q\ge p_c$ with $(q,n)\in\mathcal W_\eta$, that
$0\le g_n(q)-g_n^c\le C_1(q-p_c)(n+1)$.
The previous generations give
\begin{equation*}
 0\le\log\frac{\Pi_n(q)}{\Pi_n^c}
 \le\beta C_1(q-p_c)\sum_{j<n}(j+1)\le1.
\end{equation*}
For every $q'\in[p_c,q]$, they also give $g_j(q')-1\le A/(j+1)$ for $j<n$. Thus~\eqref{eq:killed-mass} and~\eqref{eq:g-by-d}, followed by~\eqref{eq:off-d}, yield
\begin{equation*}
 g_n(q)-g_n^c\le\frac{C_A d_n(q)}{\beta(n+1)}
 \le\frac{eC_AC_\Pi}{\beta p_c}(q-p_c)(n+1)
 \le C_1(q-p_c)(n+1).
\end{equation*}
The argument includes $n=0$, when the induction hypothesis is empty.
It closes the induction and proves~\eqref{eq:matching} above $p_c$.

For $p<p_c$, monotonicity gives the bound on $g_j$ needed in~\eqref{eq:killed-mass} without induction. For every $q\in[p,p_c]$ and $j\le n$,
$M_j(q)\le M_0$, $V_j(q)\le CM_0/(j+1)$, and
$|d_j(q)|/g_j(q)\le C(p_c-q)(j+1)^2$.
Consequently
\begin{equation*}
 M_n(q)\ge M_0-C(p_c-q)M_0\sum_{j<n}(j+1)\ge M_0/2
\end{equation*}
after reducing $\eta$. Thus $V_n(q)\le CM_n(q)/(n+1)$ uniformly on $[p,p_c]$. Applying~\eqref{eq:g-by-d} on this interval gives
$0\le g_n^c-g_n\le C|d_n|/(n+1)\le C\epsilon(n+1)$.
Summing $\log(g_j^c/g_j)\le g_j^c-g_j$ proves the second bound in~\eqref{eq:matching}.
We may therefore reduce $\eta$ further so that throughout the window
\begin{equation}\label{eq:window-basic}
 e^{-1}\Pi_n^c\le\Pi_n\le e\Pi_n^c,\qquad
 |d_n|\le C\epsilon(n+1)^2\le1,\qquad g_n-1\le C/(n+1).
\end{equation}

\emph{The higher moments.}
Cauchy--Schwarz with the nonnegative weights
$(\beta k-1)m^k\P(X_n=k)$, $k\ge1$, gives
\begin{equation}\label{eq:K-by-P}
 K_n^2\le(\zeta_n+d_n)P_n\le2P_n.
\end{equation}
Divide~\eqref{eq:off-P} by $\Pi_{n+1}$ and use $d_j/\Pi_j=d_0$:
\begin{equation}\label{eq:ratio}
 \frac{P_n}{\Pi_n}=P_0+3d_0\sum_{j<n}\frac{K_j}{g_j}
 +\frac{m-2}{\beta}d_0\sum_{j<n}
 \left(\frac{d_j}{g_j}+\frac{d_j^2}{g_j^2}\right).
\end{equation}
Writing $\varrho_j=P_j/\Pi_j$, we have
$K_j\le C(j+1)\sqrt{\varrho_j}$ and therefore
$|\varrho_{j+1}-\varrho_j|\le C\epsilon(j+1)(1+\varrho_j)$.
Discrete Gronwall bounds $\varrho_j$ uniformly in the window, since
$P_0=pP_c/p_c$ and $\epsilon\sum_{j<n}(j+1)\le\eta$.
Substituting this bound into~\eqref{eq:ratio} gives
$\varrho_n=P_c+O(\epsilon(n+1)^2)$ and $K_n\le C(n+1)$.
For smaller $\eta$, $\varrho_n\in[P_c/2,3P_c/2]$, so $P_n\asymp(n+1)^2$.
Finally,
$W_n=\beta(g_n-\zeta_n)\le m(g_n-1)$ and
$B_n\le2P_n+W_n$; the latter follows by treating $k=1$ separately and using $\beta k-1\ge\beta k/2$ for $k\ge2$.
\end{proof}

\subsection{The tilted coefficients}\label{sec:coefficients}

Convolution below is on the positive integers, with zero extension elsewhere.

\begin{lemma}[Coefficient recursion]\label{lem:w}
For $n\ge0$ and $k\ge1$,
\begin{equation}\label{eq:w}
 w_{n+1}(k)=\zeta_n^\beta w_n(k+1)
 +\sum_{a=2}^m c_a\zeta_n^{m-a}w_n^{*a}(k+1),\qquad
 c_a=\frac{\binom ma}{m\beta^{a-1}}.
\end{equation}
Here $c_2=1/2$ and
$c_a=\frac1{a!}\prod_{i=1}^{a-1}\frac{m-i}{\beta}\le1/a!$.
\end{lemma}

\begin{proof}
Split the event $\sum_{i=1}^mX_n^{(i)}=k+1$ according to its $a$ positive summands. For a fixed set of $a$ slots, the other summands contribute $\zeta_n^{m-a}$; multiplying by $\beta m^k$ converts the positive summands into their $w_n$ weights with factor $1/(m\beta^{a-1})$.
\end{proof}

\begin{lemma}[Local bound]\label{lem:upper}
Uniformly on $\mathcal W_\eta$,
\begin{equation}\label{eq:upper}
 w_n(k)\le\frac{C(n+1)}{(n+k+1)^3}\quad(k\ge1),\qquad
 1-\zeta_n=O((n+1)^{-2}).
\end{equation}
\end{lemma}

\begin{proof}
For a nonnegative sequence $b$, write $B(b)=\sum_{\ell\ge1}\ell^3b(\ell)$.
Convexity gives
\begin{equation}\label{eq:B-conv}
 B(b^{*a})\le a^3B(b)\|b\|_1^{a-1}.
\end{equation}
Fix a block $[r,r+T]$ in the window, with $1\le T\le R:=r+1$, and undo the unary shifts by putting
$\widetilde w_j(\ell)=w_{r+j}(\ell-j)$, $0\le j\le T$.
Lemma~\ref{lem:matching} gives
$\|\widetilde w_j\|_1\le C/R$ and
$B(\widetilde w_j)\le C(B_{r+j}+j^3W_{r+j})\le CR^2$.
Dropping the zero-state factors in~\eqref{eq:w} yields
\begin{equation*}
 \widetilde w_{j+1}\le\widetilde w_j+D_j,\qquad
 D_j(\ell)=\sum_{a=2}^mc_a\widetilde w_j^{*a}(\ell+(a-1)j).
\end{equation*}
For $\ell\le j+1$ the left side is zero, so this inequality holds for every $\ell\ge1$. By~\eqref{eq:B-conv},
$\|D_j\|_1\le CR^{-2}$ and $B(D_j)\le CR$.
Thus the single sequence
$U=\max_{j\le T}\widetilde w_j\le\widetilde w_0+\sum_{j<T}D_j$
satisfies $\|U\|_1\le C/R$ and $B(U)\le CR^2$.

For fixed $a\ge2$, the integers $k+T+(a-1)j$, $0\le j<T$, are distinct and at least $k+T$. Hence
\begin{align*}
 w_{r+T}(k)&\le w_r(k+T)+\sum_{a=2}^mc_a
       \sum_{j<T}U^{*a}(k+T+(a-1)j)\\
 &\le w_r(k+T)+\sum_{a=2}^mc_a\frac{B(U^{*a})}{(k+T)^3}.
\end{align*}
Using~\eqref{eq:B-conv} once more gives the block estimate
\begin{equation}\label{eq:block}
 w_{r+T}(k)\le w_r(k+T)+\frac{C(r+1)}{(k+T)^3}.
\end{equation}
The distinct evaluation points are what avoid a factor $T$ here.

Iterate~\eqref{eq:block} backwards along $s_0=n$,
$s_{i+1}=\lfloor s_i/2\rfloor$, until $s_I=0$.
At the $i$th application the argument becomes $k+n-s_{i+1}$, which is at least $(k+n)/2$, while
$\sum_{i<I}(s_{i+1}+1)=O(n+1)$.
The remaining initial term satisfies
$w_0(k+n)\le B_0/(k+n)^3$, uniformly in $p$.
This proves the first bound, including $n=0$ by the same initial estimate.
Summing it against $\beta^{-1}m^{-k}$ proves the second.
\end{proof}
\section{Compactness in the signed window}\label{sec:compact}

Let $\lambda_N\to\lambda\in\mathbb R$, $p_N=p_c+\lambda_NN^{-2}$, where $N\to\infty$ may be real.
Since only the limit as $N\to\infty$ matters, we restrict to a tail
$N\ge N_0$ on which $|\lambda_N|\le|\lambda|+1$ and $p_N\in[0,1]$.
All suprema over $N$ in this section and Section~\ref{sec:entrance}
refer to this retained tail.
Put
\begin{equation*}
 F_N(t,x)=N^2w_{\lfloor Nt\rfloor}(1+\lfloor Nx\rfloor;p_N),\qquad
 \mathcal M_j(F)=\int_0^\infty x^jF(x)\dd x.
\end{equation*}
The next lemma reduces convergence on a short time interval to identification of an entrance profile. Its principal technical input is uniform integrability of the cubic moment under~\eqref{eq:hyp}, without a higher-moment assumption.

\begin{lemma}\label{lem:compact}
For some $\tau_0>0$, every sequence has a subsequence along which $F_N$ converges locally uniformly on $(0,\tau_0)\times[0,\infty)$ to a continuous $f\ge0$. The moments of $F_N(t,\cdot)$ through order three converge to those of $f(t,\cdot)$, locally uniformly in time. Set
\begin{gather*}
 S=\mathcal M_0(f),\qquad d=\mathcal M_1(f)-1,\qquad
 K=\mathcal M_2(f),\qquad P=\mathcal M_3(f),\\
 H(t,s)=\int_0^\infty e^{-sx}f(t,x)\dd x-S(t)+s
 \qquad(s\ge0).
\end{gather*}
Then
\begin{equation}\label{eq:off-continuum}
 d'=Sd,\qquad K'=SK+d^2-1,\qquad P'=SP+3dK,\qquad
 H_t=SH+\tfrac12H^2-\tfrac12s^2.
\end{equation}
On $(0,\tau_0)$,
\begin{equation}\label{eq:limit-bounds}
 S\le C/t,\qquad |d|\le Ct^2,\qquad K\asymp t,\qquad
 P\asymp t^2,\qquad
 \lim_{t\downarrow0}\frac dP=\frac{\lambda}{p_cP_c}.
\end{equation}
The endpoint $\tau_0$ and the constants depend only on $m$, the law of $Y$ and $\sup_N|\lambda_N|$, not on the subsequence.
For every $\delta>0$ and every fixed $s>0$,
\begin{gather}
 \frac1{P(t)}\int_{x>\delta}x^3f(t,x)\dd x\longrightarrow0
 \qquad(t\downarrow0),\label{eq:entrance}\\
 H(t,s)=-sd(t)+\tfrac12s^2K(t)-\tfrac16s^3P(t)+o(P(t))
 \qquad(t\downarrow0).\label{eq:entrance-expansion}
\end{gather}
\end{lemma}

\subsection{A modulus of continuity for the tilted coefficients}\label{sec:modulus}

Let $(\mathsf Tb)(k)=b(k+1)$ for sequences on the positive integers.

\begin{lemma}[Modulus of continuity]\label{lem:modulus}
For $(p,n)\in\mathcal W_\eta$ with $n\ge1$, $k\ge1$ and integers $\ell\ge0$,
\begin{equation}\label{eq:spatial}
 n^2|w_n(k+\ell)-w_n(k)|
 \le C\left(\frac{\ell+1}{n}\right)^{1/4}.
\end{equation}
For every integer $i\ge0$ such that $(p,n+i)\in\mathcal W_\eta$,
\begin{equation}\label{eq:time-modulus}
 n^2|w_{n+i}(k)-w_n(k)|
 \le C\left(\frac in+\left(\frac{i+1}{n}\right)^{1/4}\right).
\end{equation}
\end{lemma}

\begin{proof}
At each generation used below, Lemmas~\ref{lem:matching} and~\ref{lem:upper} give
\begin{equation}\label{eq:window-sup}
 W_j\le C(j+1)^{-1},\qquad
 \|w_j\|_\infty\le C(j+1)^{-2},\qquad
 1-\zeta_j\le C(j+1)^{-2}.
\end{equation}
Young's inequalities applied to~\eqref{eq:w} separate the binary term:
\begin{equation}\label{eq:smoothing-rec}
 w_{j+1}=\mathsf Tw_j+\tfrac12\mathsf T(w_j^{*2})+\mathcal E_j,\qquad
 \|\mathcal E_j\|_\infty\le C(j+1)^{-4},\quad
 \|\mathcal E_j\|_1\le C(j+1)^{-3}.
\end{equation}
Indeed the unary correction contains $1-\zeta_j^\beta$, the binary correction contains $1-\zeta_j^{m-2}$, and a convolution of order $a\ge3$ has norms at most $\|w_j\|_\infty W_j^{a-1}$ and $W_j^a$.
Put $v_j=w_j^{*2}$ and $\varepsilon_j=\frac12\mathsf Tv_j+\mathcal E_j$.
Then $\|\varepsilon_j\|_\infty\le C(j+1)^{-3}$ and
$\|\varepsilon_j\|_1\le C(j+1)^{-2}$.
The identity
\begin{equation*}
 ((\mathsf Tw_j)*(\mathsf Tw_j))(k)
 =v_j(k+2)-2w_j(1)w_j(k+1)
\end{equation*}
and expansion of $(\mathsf Tw_j+\varepsilon_j)^{*2}$ give
\begin{equation}\label{eq:convolution-shift}
 v_{j+1}(k)=v_j(k+2)+\mathcal Q_j(k),\qquad
 \|\mathcal Q_j\|_\infty\le C(j+1)^{-4}.
\end{equation}
Thus the convolution square travels two units per generation, whereas the unary term travels one.

For $0\le r\le n$, iterating~\eqref{eq:smoothing-rec} gives
\begin{equation}\label{eq:transport}
 w_n(k)=w_r(k+n-r)+\mathcal C_{r,n}(k)+O((r+1)^{-3}),\qquad
 \mathcal C_{r,n}(k)=\frac12\sum_{j=r}^{n-1}v_j(k+n-j),
\end{equation}
uniformly in $k$. Reindexing with~\eqref{eq:convolution-shift} gives the telescoping identity
\begin{equation*}
 \mathcal C_{r,n}(k+1)-\mathcal C_{r,n}(k)
 =\frac12\bigl(v_n(k)-v_r(k+n-r)\bigr)
 -\frac12\sum_{j=r}^{n-1}\mathcal Q_j(k+n-j-1).
\end{equation*}
Its right side is $O((r+1)^{-3})$. Combining $\ell$ such increments with~\eqref{eq:upper} for the initial terms in~\eqref{eq:transport}, we obtain
\begin{equation}\label{eq:spatial-r}
 |w_n(k+\ell)-w_n(k)|
 \le C\left(\frac{r+1}{(n+k+1)^3}
                 +\frac{\ell+1}{(r+1)^3}\right).
\end{equation}
For $\ell<n$, choose $r=\lfloor n^{3/4}(\ell+1)^{1/4}\rfloor$; for $\ell\ge n$, use~\eqref{eq:window-sup}. This proves~\eqref{eq:spatial}.
Finally, the bound on $\varepsilon_j$ gives
$|w_{n+i}(k)-w_n(k+i)|\le Ci(n+1)^{-3}$ by iteration. Together with~\eqref{eq:spatial}, this proves~\eqref{eq:time-modulus}.
\end{proof}

\subsection{Uniform cubic tails}\label{sec:cubic-tails}

\begin{lemma}[Uniform cubic tails]\label{lem:cubic-tail}
There is a nonincreasing function $\varpi:[1,\infty)\to[0,\infty)$, depending only on $m$ and the law of $Y$, with $\varpi(q)\to0$ as $q\to\infty$, such that
\begin{equation}\label{eq:UI}
 \sup_{\substack{(p,n)\in\mathcal W_\eta\\ n\ge1}}
 \frac1{n^2}\sum_{k>q n}k^3w_n(k)\le\varpi(q)
 \qquad(q\ge1).
\end{equation}
\end{lemma}

\begin{proof}
We use a damped cubic moment whose recursion still cancels the zero-state term. Set $\mathcal D=(m-2)\partial_v^2-(1+v)\partial_v^3$ and
\begin{equation}\label{eq:damped-cubic}
 \mathcal P_j(v)=\beta^{-2}\mathcal Dh_j(v)
 =\frac1\beta\sum_{k\ge1}w_j(k)k(k+1)(\beta k-1)(1+v)^{-\beta k-1}.
\end{equation}
The identity follows by termwise differentiation as in Lemma~\ref{lem:identities}; only the tilted third moment is used. In particular
$0\le\mathcal P_j(v)\le\mathcal P_j(0)=P_j$.
Since $\mathcal D$ annihilates both $1+v$ and $(1+v)^m$, it annihilates $\varphi$. Applying it to~\eqref{eq:h} and expanding the derivatives of $h_j^m$ gives
\begin{equation}\label{eq:damped-product}
 \mathcal P_{j+1}=h_j^\beta\mathcal P_j+
 \frac1\beta\left((m-2)h_j^{m-2}(h_j')^2
 -3(1+v)h_j^{m-2}h_j'h_j''
 -(m-2)(1+v)h_j^{m-3}(h_j')^3\right).
\end{equation}
All terms are evaluated at $v$; those with factor $m-2$ are absent for $m=2$. At $v=0$, this is~\eqref{eq:off-P}.

Fix $(p,n)\in\mathcal W_\eta$, $n\ge1$, and $0\le v\le1/n$. For $j\le n$, the coefficient formulas give
\begin{gather*}
 0\le h_j''(v)\le\beta K_j,\qquad |h_j'''(v)|\le\beta^2P_j,\\
 |h_j'(v)+d_j|\le v\beta K_j,\qquad
 |h_j''(v)-\beta K_j|\le v\beta^2P_j.
\end{gather*}
Because $|d_j|\le1$ and $K_j\le C(j+1)\le2Cn$, these imply
$|h_j'(v)|\le C$, $|h_j(v)-g_j|\le Cv$ and $h_j(v)\le C$.
Also $K_j^2\le2P_j$, $2K_j\le P_j$ and $P_j\ge1/C$, so
$1+K_j+K_j^2\le CP_j$.

Subtract~\eqref{eq:damped-product} at $v$ from its value at zero. The leading terms differ by
\begin{equation*}
 g_j^\beta(P_j-\mathcal P_j(v))
 +(g_j^\beta-h_j(v)^\beta)\mathcal P_j(v).
\end{equation*}
The second summand is $O(vP_j)$. The powers of $h_j$ in the bracket of~\eqref{eq:damped-product} are bounded and change by $O(v)$. The products $(h_j')^2$ and $(h_j')^3$ change by $O(vK_j)$, while
\begin{equation*}
 |h_j'(v)h_j''(v)-h_j'(0)h_j''(0)|
 \le v\beta^2K_j^2+|d_j|v\beta^2P_j.
\end{equation*}
It follows that
\begin{equation*}
 P_{j+1}-\mathcal P_{j+1}(v)
 \le g_j^\beta(P_j-\mathcal P_j(v))+CvP_j.
\end{equation*}
For $p\ge p_c$, $d_j\ge0$ and~\eqref{eq:off-P} gives
$P_{j+1}\ge g_j^\beta P_j\ge P_j>0$.
Thus, with $\psi_j(v)=1-\mathcal P_j(v)/P_j$,
\begin{equation}\label{eq:deficit}
 \psi_n(v)\le\psi_0(v)+Cnv
 \qquad(p\ge p_c,\ 0\le v\le1/n).
\end{equation}
The initial deficit is independent of $p$:
\begin{equation*}
 \psi_0(v)=\frac{p_c}{P_c}\E\left[
 Y(Y+1)(\beta Y-1)m^Y
 \bigl(1-(1+v)^{-\beta Y-1}\bigr)\right].
\end{equation*}
It is nondecreasing in $v$ and tends to zero at zero by dominated convergence under~\eqref{eq:hyp}.

Take $v=1/(q n)$. If $k>q n$, then
$(1+v)^{-\beta k-1}\le e^{-1/2}$ and $k\ge2$, so~\eqref{eq:damped-cubic} gives
\begin{equation*}
 \frac{1-e^{-1/2}}2\sum_{k>q n}k^3w_n(k)
 \le P_n-\mathcal P_n(v)
 \le P_n\left(\psi_0(1/q)+C/q\right).
\end{equation*}
As $P_n\le Cn^2$ for $n\ge1$ in the window, this proves~\eqref{eq:UI} above $p_c$ with
$\varpi(q)=C(\psi_0(1/q)+1/q)$.
For $p<p_c$, the tail sum is $\beta$ times the expectation of the nondecreasing function
$x^3m^x\one_{\{x>q n\}}$ of $X_n$; stochastic domination by the critical law proves the same bound.
\end{proof}

\subsection{The continuum limit}\label{sec:compact-proof}

\begin{proof}[Proof of Lemma~\ref{lem:compact}]
Put $\bar\lambda=\sup_N|\lambda_N|<\infty$ for the retained tail. Choose $\tau_0>0$, depending only on $\bar\lambda$, $m$ and the law of $Y$, small enough that for all large $N$ and every $n/N\le \tau_0+1/N$ the window bounds apply and give
$|d_n|\le1/2$ and $|P_n/\Pi_n-P_c|\le P_c/2$.
Such a choice follows from
$|p_N-p_c|(n+1)^2\le\bar\lambda((n+1)/N)^2$ and Lemma~\ref{lem:matching}.
For $n=\lfloor Nt\rfloor$, define
\begin{equation*}
 \widehat S_N=NW_n,\qquad \widehat d_N=d_n,\qquad
 \widehat K_N=K_n/N,\qquad \widehat P_N=P_n/N^2.
\end{equation*}
The same bounds give, for $0<t\le \tau_0$,
\begin{equation}\label{eq:rescaled-window}
 \widehat S_N\le C/t,\qquad
 |\widehat d_N|\le C\bar\lambda(t+N^{-1})^2,\qquad
 \widehat K_N\le C(t+N^{-1}),\qquad
 t^2/C\le\widehat P_N\le C(t+N^{-1})^2.
\end{equation}
In the rest of the proof, estimates in $N$ are uniform on compact time intervals in $(0,\tau_0)$.

\emph{Compactness and moments.}
Lemmas~\ref{lem:upper} and~\ref{lem:modulus} imply that the bilinear interpolants of $F_N$, with values at the vertices
$(n/N,(k-1)/N)$, are locally uniformly bounded and have a common local $1/4$-Hölder modulus in space and time.
Indeed, for a coordinate increment $0\le h\le N^{-1}$, the adjacent
mesh bounds give interpolating slopes of order $N^{3/4}$, so the
increment is bounded by $CN^{3/4}h\le Ch^{1/4}$; an interval
crossing a mesh line is split into at most two pieces.
For larger increments, comparison with neighboring mesh vertices
and Lemma~\ref{lem:modulus} give the same local bound.
Adjacent mesh values differ by $O(N^{-1/4})$, so the interpolants differ from $F_N$ by $O(N^{-1/4})$. Arzelà--Ascoli and a diagonal extraction therefore give a continuous limit $f\ge0$ locally uniformly on $(0,\tau_0)\times[0,\infty)$, including at $x=0$.

For $n=\lfloor Nt\rfloor\ge1$, a cell meeting $\{x>q t\}$ has index $k>q Nt\ge q n$, and $x^3\le(k/N)^3$ on that cell. Hence Lemma~\ref{lem:cubic-tail} gives
\begin{equation*}
 \int_{x>q t}x^3F_N(t,x)\dd x
 \le N^{-2}\sum_{k>q n}k^3w_n(k)\le t^2\varpi(q).
\end{equation*}
Passing first on bounded intervals and then letting their upper endpoint tend to infinity gives
\begin{equation}\label{eq:limit-tail}
 \int_{x>q t}x^3f(t,x)\dd x\le t^2\varpi(q).
\end{equation}
On a compact time interval $[t_-,t_+]$, choose a cutoff $R\ge\max(1,t_+)$ and $q=R/t_+$. Both cubic tails beyond $R$ are then bounded by $t_+^2\varpi(R/t_+)$, uniformly in time; the lower-order tails obey the same bound.
Local uniform convergence followed by $R\to\infty$ proves
convergence of the moments through order three, locally uniformly
in time.
The truncated moments of the continuous function $f$ are
continuous in time, and the uniform tail bounds make the full
moments uniform limits of these truncations on compact time
intervals; hence $S,d,K,P$ are continuous.

Integration on a lattice cell gives
\begin{equation*}
 \mathcal M_j(F_N)
 =N^{1-j}\sum_{k\ge1}w_n(k)
       \frac{k^{j+1}-(k-1)^{j+1}}{j+1}.
\end{equation*}
Write $W_n^{(j)}=\sum_kk^jw_n(k)$. The identities
$W_n^{(1)}=g_n+d_n$,
$W_n^{(2)}=K_n+W_n^{(1)}/\beta$ and
$W_n^{(3)}=P_n-(1-1/\beta)W_n^{(2)}+W_n^{(1)}/\beta$,
together with~\eqref{eq:rescaled-window}, yield
\begin{equation*}
 \bigl(\mathcal M_j(F_N)\bigr)_{j=0}^3
 =(\widehat S_N,g_n+\widehat d_N,\widehat K_N,\widehat P_N)+O(N^{-1}).
\end{equation*}
Since $g_n-1=O(N^{-1})$, the four rescaled quantities converge to $S,d,K,P$.

For $s\ge0$, set
$\widehat H_N(t,s)=\beta N[h_n(s/(\beta N))-g_n]$.
The coefficient series for $h_n$ gives, with $v=s/(\beta N)$,
\begin{equation*}
 \widehat H_N(t,s)
 =\zeta_ns+N\sum_{k\ge1}w_n(k)
       \bigl((1+v)^{-(\beta k-1)}-1\bigr).
\end{equation*}
Uniformly for $s$ in a bounded interval, the lattice kernel differs from $e^{-sk/N}$ by at most $C N^{-1}(1+k/N)$; this follows from
$0\le v-\log(1+v)\le v^2/2$ and the Lipschitz bound for the exponential on $(-\infty,0]$.
The resulting error in $\widehat H_N$ is
$O(W_n+W_n^{(1)}/N)=O(N^{-1})$.
Replacing $e^{-sk/N}$ by its average on the cell costs another $O(W_n)$, while $1-\zeta_n=O(N^{-2})$. Therefore
\begin{equation*}
 \widehat H_N(t,s)=s+\int_0^\infty(e^{-sx}-1)F_N(t,x)\dd x+O(N^{-1}).
\end{equation*}
The moment-tail bound proves locally uniform convergence to $H(t,s)$, jointly for $t$ and bounded $s\ge0$.
The same truncation argument shows that $H$ is jointly continuous
on $(0,\tau_0)\times[0,\infty)$: the truncated integrals are continuous
and their tails are uniformly bounded by the zeroth-moment tails.

\emph{The limiting equations.}
Write $\Delta$ for one time step of length $1/N$. Since
$W_n=\beta(g_n-\zeta_n)$, the window estimates give
\begin{equation*}
 N(g_n^\beta-1)=\widehat S_N+O(N^{-1}),\qquad
 g_n-1=O(N^{-1}),\qquad 1-\zeta_n=O(N^{-2}).
\end{equation*}
Substitution into~\eqref{eq:off-d}--\eqref{eq:off-P} gives
\begin{equation}\label{eq:euler-moments}
 N\Delta(\widehat d_N,\widehat K_N,\widehat P_N)
 =(\widehat S_N\widehat d_N,\,
   \widehat S_N\widehat K_N+\widehat d_N^2-1,\,
   \widehat S_N\widehat P_N+3\widehat d_N\widehat K_N)
   +O(N^{-1}).
\end{equation}
For the transform, subtract~\eqref{eq:h} at zero from its value at $v=s/(\beta N)$ and use
$h_n(v)=g_n+\widehat H_N/(\beta N)$.
The quadratic terms are $\frac12g_n^{m-2}\widehat H_N^2$ and $-\frac12\zeta_n^ms^2$; all terms of degree at least three are $O(N^{-1})$. Thus
\begin{equation}\label{eq:euler-transform}
 N\Delta\widehat H_N
 =\widehat S_N\widehat H_N+\tfrac12\widehat H_N^2-\tfrac12s^2
 +O(N^{-1}),
\end{equation}
uniformly also for bounded $s$.
Summing the increments between two fixed times, the local
$O(N^{-2})$ errors accumulate to $O(N^{-1})$.
Uniform convergence and passage to Riemann integrals therefore
give the integrated forms of~\eqref{eq:off-continuum}.
Their right-hand sides are continuous by the moment and transform
continuity proved above, so the fundamental theorem of calculus
gives continuous differentiability and~\eqref{eq:off-continuum}
pointwise, for each fixed $s\ge0$.

\emph{Entrance data.}
The bounds in~\eqref{eq:rescaled-window} pass to every subsequential limit. Moreover $|d|\le1/2$ and Cauchy--Schwarz gives
$(1+d)^2\le SK$, hence $K\ge t/(4C)$. This proves the first four bounds of~\eqref{eq:limit-bounds}, with constants common to all subsequences.
Writing $\varrho_n=P_n/\Pi_n$, the exact identity
\begin{equation*}
 \frac{\widehat d_N(t)}{\widehat P_N(t)}
 =\frac{\lambda_N}{p_c\varrho_n},\qquad
 \varrho_n=P_c+O\bigl(\bar\lambda(t+N^{-1})^2\bigr)
\end{equation*}
shows, first as $N\to\infty$ and then as $t\downarrow0$, that
$d(t)/P(t)\to\lambda/(p_cP_c)$.

For $t\le\delta$, divide~\eqref{eq:limit-tail} with $q=\delta/t$ by $P(t)\ge t^2/C$ to obtain~\eqref{eq:entrance}.
Finally, for fixed $s>0$, the remainder
$\Phi_s(x)=e^{-sx}-1+sx-\frac12s^2x^2+\frac16s^3x^3$
satisfies $0\le\Phi_s(x)\le s^3x^3/6$ and $\Phi_s(x)=o(x^3)$ at zero.
Splitting its integral at $\delta$, dividing by $P(t)$, and letting first $t\downarrow0$ and then $\delta\downarrow0$, using~\eqref{eq:entrance}, gives
$\int\Phi_s(x)f(t,x)\dd x=o(P(t))$.
This is~\eqref{eq:entrance-expansion}.
\end{proof}
\section{Identification of the entrance profile}\label{sec:entrance}

The moment equations of Lemma~\ref{lem:compact} are singular at the entrance and do not give a closed system for the mass $S$. We first remove their perturbation terms by correcting the second and third moments. This yields a linear equation with a bounded coefficient. Positivity of the profile then constrains its solutions, as functions of the Laplace parameter, strongly enough to identify that coefficient.

\begin{proposition}\label{prop:entrance}
There is a $\tau_1\in(0,\tau_0)$, depending only on $m$, the law of $Y$ and $\sup_N|\lambda_N|$, such that every subsequential limit $f$ in Lemma~\ref{lem:compact} satisfies
\begin{equation}\label{eq:profile}
 f=f_c\quad\text{on }(0,\tau_1]\times[0,\infty),\qquad c=\kappa^2\lambda.
\end{equation}
\end{proposition}

\subsection{Corrected moments and the linear equation}\label{sec:corrected}\label{sec:regular}

Fix a limit $f$ from Lemma~\ref{lem:compact}, and use its notation $S,d,K,P,H$. A prime denotes differentiation in time. We write the uniform entrance bounds as
\begin{equation}\label{eq:limit-constants}
 S\le C_{\rm e}/t,\qquad |d|\le C_{\rm e}t^2,\qquad
 c_{\rm e}t\le K\le C_{\rm e}t,\qquad
 c_{\rm e}t^2\le P\le C_{\rm e}t^2,\qquad 0<t<\tau_0,
\end{equation}
where $0<c_{\rm e}\le1\le C_{\rm e}$ depend only on the data in the proposition. Put
\begin{equation}\label{eq:corrected}
 \widetilde K=K-d\int_0^t d,\qquad
 \widetilde P=P-3d\int_0^t K,\qquad
 \xi=\widetilde K^2/\widetilde P
\end{equation}
where the last expression is defined. For $\operatorname{Re}s\ge0$, let $\widehat f(t,s)=\int_0^\infty e^{-sx}f(t,x)\dd x$ and $H(t,s)=\widehat f(t,s)-S(t)+s$.

\begin{lemma}[Corrected moments]\label{lem:corrected}
The functions $S$ and $H(\cdot,s)$, $\operatorname{Re}s\ge0$, are continuous on $(0,\tau_0)$. The functions $d,K,P$ and $H(\cdot,s)$ for real $s>0$ are continuously differentiable and satisfy~\eqref{eq:off-continuum} pointwise. On a common interval $(0,\tau_1]\subset(0,\tau_0)$, we have $|d|\le1/2$,
\begin{gather}
 \widetilde K'=S\widetilde K-1,\qquad
 \widetilde P'=S\widetilde P,\qquad
 d=\frac{2c}{3}\widetilde P,\label{eq:corrected-equations}\\
 \frac{c_{\rm e}}2t\le\widetilde K\le2C_{\rm e}t,\qquad
 \frac{c_{\rm e}}2t^2\le\widetilde P\le2C_{\rm e}t^2,\label{eq:corrected-bounds}\\
 C_\xi^{-1}\le\xi\le C_\xi,\qquad
 \frac{\xi'}{\xi}=S-\frac2{\widetilde K},\label{eq:xi}
\end{gather}
where $C_\xi$ depends only on $c_{\rm e},C_{\rm e}$.
\end{lemma}

\begin{proof}
On a compact positive-time interval, continuity of $f$ and the bound
$\int_L^\infty f(t,x)\dd x\le K(t)/L^2$ give continuity of $\widehat f(\cdot,s)$, hence of $S$ and $H(\cdot,s)$. The integrated equations of Lemma~\ref{lem:compact} first give continuity of $d,K,P$, and then their continuous differentiability and the pointwise equations.

Differentiating~\eqref{eq:corrected}, using $d'=Sd$, cancels the source terms $d^2$ and $3dK$. Moreover,
\begin{equation*}
 \left|d\int_0^t d\right|\le C_{\rm e}^2t^5/3,\qquad
 \left|3d\int_0^t K\right|\le3C_{\rm e}^2t^4/2.
\end{equation*}
Thus a sufficiently small $\tau_1$, chosen from $\tau_0,c_{\rm e},C_{\rm e}$ alone, gives $|d|\le1/2$ and~\eqref{eq:corrected-bounds}. Since $d$ and $\widetilde P$ solve the same linear equation, $d/\widetilde P$ is constant. Also $\widetilde P/P\to1$ at the entrance, so~\eqref{eq:limit-bounds} gives
\begin{equation*}
 \frac d{\widetilde P}=\lim_{t\downarrow0}\frac dP
 =\frac{\lambda}{p_cP_c}=\frac{2c}{3}.
\end{equation*}
The bounds on $\xi$ follow from~\eqref{eq:corrected-bounds}; logarithmic differentiation gives the last identity.
\end{proof}

For self-similar coalescence profiles, Chen, Dagard, Derrida and
Shi~\cite[Section~3.2, equations~(37)--(43)]{CDDS2020} pass from a
Laplace-transform Riccati equation to a linear equation through a
logarithmic derivative. Here the corrected moments regularize the
entrance, while the endpoint flux retains the window parameter $c$.

\begin{lemma}[Regular linear equation]\label{lem:regular}
For real $s>0$, define
\begin{equation}\label{eq:Gamma-Phi}
 \Gamma(t,s)=\exp\left(-\frac12\int_0^tH(\tau,s)\dd\tau\right),\qquad
 \Phi(t,s)=\frac{2H(t,s)\Gamma(t,s)}{s^2\widetilde K(t)},\qquad
 \Psi(t,s)=\xi(t)\partial_t\Phi(t,s).
\end{equation}
Then $\Phi(\cdot,s)$ is twice continuously differentiable on $(0,\tau_1]$, and
\begin{equation}\label{eq:regular}
 (\xi\Phi')'=\frac{s^2}{4}\xi\Phi,\qquad
 \xi\Phi'=\frac{\Gamma}{\widetilde P}
       \left(\frac{2H}{s^2}-\widetilde K\right),\qquad
 \Gamma'=-\frac{s^2}{4}\widetilde K\Phi.
\end{equation}
We have $\Gamma(t,s)\to1$ at the entrance, and $\Phi,\Psi$ extend to Lipschitz functions on $[0,\tau_1]$ with
\begin{equation}\label{eq:regular-data}
 \Phi(0,s)=1,\qquad \Psi(0,s)=-\frac s3-\frac{4c}{3s}.
\end{equation}
In particular,
\begin{equation}\label{eq:regular-integral}
 \Phi(t,s)=1+\int_0^t\frac{\Psi(\tau,s)}{\xi(\tau)}\dd\tau,\qquad
 \Psi(t,s)=-\frac s3-\frac{4c}{3s}
              +\frac{s^2}{4}\int_0^t\xi(\tau)\Phi(\tau,s)\dd\tau.
\end{equation}
\end{lemma}

\begin{proof}
The first moment identity gives
\begin{equation}\label{eq:H-taylor}
 H(t,s)=\int_0^\infty(e^{-sx}-1+sx)f(t,x)\dd x-sd(t).
\end{equation}
Taylor's formula yields
\begin{equation}\label{eq:elementary}
 |e^{-w}-1+w|\le |w|^2/2,\quad
 |1-e^{-w}|\le\min(2,|w|)\quad(\operatorname{Re}w\ge0),
\end{equation}
and $|e^{-v}-1+v-v^2/2|\le v^3/6$ for real $v\ge0$. Consequently
\begin{equation}\label{eq:H-real}
 |H(t,s)+sd(t)|\le s^2K(t)/2,\qquad
 |H(t,s)|\le C_{\rm e}(st^2+s^2t)\quad(s>0).
\end{equation}
This proves integrability at zero and $\Gamma(t,s)\to1$.

From $\Gamma'=-H\Gamma/2$ and the equation for $H$,
$(H\Gamma)'=SH\Gamma-s^2\Gamma/2$. Dividing by $\widetilde K$ gives
$\Phi'=(\Phi-\Gamma)/\widetilde K$, hence the second identity in~\eqref{eq:regular}. Differentiating
$\widetilde P\Psi=2H\Gamma/s^2-\widetilde K\Gamma$ and using~\eqref{eq:corrected-equations} gives
$\Psi'=s^2\xi\Phi/4$. These identities also give the asserted positive-time regularity.

For fixed $s>0$, the cubic entrance expansion~\eqref{eq:entrance-expansion} reads
\begin{equation*}
 \frac{2H}{s^2}=-\frac{2d}s+K-\frac s3P+o(P).
\end{equation*}
Together with $\widetilde K=K+O(t^5)$, $\widetilde P\asymp t^2$,
$P/\widetilde P\to1$ and $d/\widetilde P=2c/3$, it gives~\eqref{eq:regular-data}. Thus $\Phi,\Psi$ are bounded near zero. Since $\xi,\xi^{-1}$ are bounded, so are $\Phi'=\Psi/\xi$ and $\Psi'=s^2\xi\Phi/4$. This proves the Lipschitz extensions and~\eqref{eq:regular-integral}, without assuming that $\xi$ has a limit at zero.
\end{proof}

\subsection{Analytic bounds and polynomial rigidity}\label{sec:analytic}\label{sec:polynomial}

The first estimate controls the exponential type of a bounded-coefficient system; for the canonical-system antecedent, see de Branges~\cite[Theorem~X]{deBranges1961}. The second is the minimal-type Phragm\'en--Lindel\"of principle; see de Branges~\cite[Chapter~I, Theorem~1]{deBranges1968}. We give the needed proofs.

\begin{lemma}\label{lem:analytic-bounds}
\textup{(i)} Let $a$ be measurable, with $a,a^{-1}$ positive and bounded on $(0,T)$, and let
\begin{equation*}
 \partial_t\mathsf U=-z\begin{pmatrix}0&a^{-1}\\a&0\end{pmatrix}\mathsf U,\qquad \mathsf U(0,z)=I
\end{equation*}
define the fundamental matrix $\mathsf U$. For every $\varepsilon>0$,
$\|\mathsf U(T,z)\|\le C_{\varepsilon,T}e^{T|\operatorname{Re}z|+\varepsilon|z|}$.

\textup{(ii)} If $h$ is holomorphic on a half-plane, continuous on its closure, has boundary modulus at most $C$, and satisfies
$|h(z)|\le C_\varepsilon e^{\varepsilon|z|}$ for every $\varepsilon>0$, then $|h|\le C$ throughout that half-plane.
\end{lemma}

\begin{proof}
For (i), choose $0<a_-\le a\le a_+$ and a step function $\bar a$, constant on finitely many intervals, with values in $[a_-,a_+]$ and
$\int_0^T|a-\bar a|<a_-\varepsilon$. On an interval where $\bar a=b$, the change of variables
$\mathbf W=\operatorname{diag}(\sqrt b,1/\sqrt b)\mathbf V$ for any column $\mathbf V$ of $\mathsf U$ gives
\begin{equation*}
 \mathbf W'=-z(J+E)\mathbf W,\qquad
 J=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 \|E\|\le |a-b|/a_-.
\end{equation*}
Since $J$ is Hermitian with norm one,
\begin{equation*}
 \frac12(|\mathbf W|^2)'\le
 (|\operatorname{Re}z|+|z|\|E\|)|\mathbf W|^2
\end{equation*}
almost everywhere. Gronwall's inequality and concatenation prove (i); the finitely many changes of coordinates contribute a constant independent of $z$. The constant may depend on the coefficient $a$, not merely its bounds.

For (ii), reduce to the right half-plane and $C=1$; the case $C=0$ follows by applying the result with every positive boundary bound. In the half-disk $\operatorname{Re}z>0$, $|z|<R$, the harmonic function
$\psi_R(z)=(4/\pi)\operatorname{Re}\arctan(z/R)$ has boundary values zero on the open diameter and one on the open semicircle. The maximum principle, applied to
$h(z)\exp\{-4\Upsilon\arctan(z/R)/\pi\}$ with
$\Upsilon=\max(0,\log C_\varepsilon+\varepsilon R)$, gives
\begin{equation*}
 \log|h(x)|\le\Upsilon\frac4\pi\arctan(x/R),\qquad 0<x<R.
\end{equation*}
At the two corners, continuity of $h$ and $\psi_R\ge0$ give the required boundary upper bound. Let $R\to\infty$, then $\varepsilon\downarrow0$. Vertical translations give the result at every point of the half-plane.
\end{proof}

For real $s>0$, put
\begin{equation}\label{eq:B}
 \mathcal B_t(s)=se^{st/2}\Phi(t,s).
\end{equation}
Multiplication by $s$ removes the pole in the entrance flux; the exponential factor will cancel the growth in the left half-plane.

\begin{lemma}[Polynomial rigidity]\label{lem:polynomial}
Put $\Omega=d/\widetilde K$. For $0<t\le \tau_1$ and $s>0$,
\begin{equation}\label{eq:polynomial-solution}
 \mathcal B_t(s)=s(1-t\Omega)-2\Omega,\qquad
 \Phi(t,s)=e^{-st/2}\left(1-t\Omega-\frac{2\Omega}s\right),
\end{equation}
and $\sqrt\xi(1-t\Omega)$ is constant in time.
\end{lemma}

\begin{proof}
\emph{Entire extension and growth.}
The system~\eqref{eq:regular-integral}, multiplied by $s$, has initial data
$(s,-s^2/3-4c/3)$ and coefficients polynomial in $s$. Its Volterra series converges locally uniformly in $s$, since $\xi,\xi^{-1}$ are bounded. It therefore defines entire functions $\mathcal U_t,\mathcal V_t$, equal to $s\Phi,s\Psi$ for real $s>0$, and $\mathcal B_t=e^{st/2}\mathcal U_t$ is entire.

For complex $s$ with $\operatorname{Re}s\ge0$, the first-moment
identity also gives~\eqref{eq:H-taylor}; its integrals converge
absolutely by~\eqref{eq:elementary}. Applying the complex Taylor
bound in~\eqref{eq:elementary} gives
\begin{equation}\label{eq:H-complex}
 |H(t,s)|\le |s||d(t)|+\tfrac12|s|^2K(t)
 \le C_{\rm e}(|s|t^2+|s|^2t).
\end{equation}
Thus the time integral defining $\Gamma$ is holomorphic in the right half-plane, locally uniformly up to the entrance. The identity theorem gives
\begin{equation}\label{eq:B-formula}
 \mathcal B_t(s)=\frac{2H(t,s)}{s\widetilde K(t)}
       \exp\left(\frac12\int_0^t(s-H(\tau,s))\dd\tau\right),
       \qquad \operatorname{Re}s>0.
\end{equation}
Positivity of $f$ and~\eqref{eq:elementary} imply
\begin{equation*}
 |H|\le |s|(2+d),\qquad
 0\le\operatorname{Re}(s-H)
 \le\min\{2S,|s|(1+d)\}
 \le2C_{\rm e}\min\{t^{-1},|s|\}.
\end{equation*}
As $\int_0^t\min(\tau^{-1},|s|)\dd\tau\le1+\log^+(t|s|)$,
\begin{equation*}
 |\mathcal B_t(s)|\le C_t(1+|s|)^{C_{\rm e}}
       \qquad(\operatorname{Re}s\ge0),
\end{equation*}
where the exponent does not depend on $t$.

For $s\ne0$, the vector $(\mathcal U_t,-2\mathcal V_t/s)$ solves the system in Lemma~\ref{lem:analytic-bounds}(i) with $a=\xi$, $z=s/2$ and initial vector $(s,2s/3+8c/(3s))$. In the left half-plane, multiplication by $e^{st/2}$ cancels $e^{t|\operatorname{Re}s|/2}$. Hence, for each $\varepsilon>0$,
$|\mathcal B_t(s)|\le C_{\varepsilon,t}e^{\varepsilon|s|}$ there; the bounded disk is covered by continuity. Choose an integer $j_0\ge\max(1,C_{\rm e})$. The function
$\mathcal B_t(s)/(1-s)^{j_0}$ has bounded imaginary-axis values and minimal exponential type on the left half-plane. Lemma~\ref{lem:analytic-bounds}(ii) and the right-half-plane bound give a global polynomial bound of degree $j_0$. Cauchy's estimates show that $\mathcal B_t$ is a polynomial of degree at most $j_0$, uniformly in $t$.

\emph{Elimination of the higher coefficients.}
Write $\mathcal B_t(s)=\sum_{j=0}^{j_0}b_j(t)s^j$. Evaluation at $j_0+1$ fixed positive parameters expresses the coefficients through a fixed Vandermonde matrix. Thus they are $C^2$ on positive times and, by~\eqref{eq:regular-data},
$b_j(t)\to\one_{\{j=1\}}$ at zero. The scalar equation gives
\begin{equation*}
 (\xi\,\partial_t\mathcal B_t)'=
 s\left(\xi\,\partial_t\mathcal B_t+\frac{\xi'}2\mathcal B_t\right).
\end{equation*}
If the degree bound is $j\ge2$, its highest coefficient satisfies
$(\sqrt\xi\,b_j)'=0$. Boundedness of $\xi$ and $b_j(t)\to0$ force $b_j=0$. Descending induction leaves
$\mathcal B_t=b_0+b_1s$, with $(\sqrt\xi\,b_1)'=0$.

For fixed $t$, the finite third moment gives
$H=-sd+s^2K/2+O(s^3)$ as $s\downarrow0$. Also~\eqref{eq:H-real} gives
\begin{equation*}
 e^{st/2}\Gamma
 =1+\frac s2\left(t+\int_0^t d\right)+O(s^2).
\end{equation*}
Substitution in~\eqref{eq:B-formula}, using $K-d\int_0^td=\widetilde K$, yields
$\mathcal B_t(s)=-2d/\widetilde K+s(1-td/\widetilde K)+O(s^2)$.
Since $\mathcal B_t$ is affine, this proves the lemma.
\end{proof}

\subsection{The Riccati equation}\label{sec:riccati}

\begin{proof}[Proof of Proposition~\ref{prop:entrance}]
Let $\Lambda=\sup_N|\lambda_N|<\infty$ for the tail fixed in
Section~\ref{sec:compact}. Decrease the common $\tau_1$, if necessary,
so that $\tau_1<\pi/(2\kappa\sqrt{1+\Lambda})$.
Then $u_{\kappa^2\ell}'>0$ on $[0,\tau_1]$ for every real $\ell$ with
$|\ell|\le\Lambda$: for $\ell>0$, its first zero is
$\pi/(2\kappa\sqrt\ell)$, whereas for $\ell\le0$ it is identically
one or a hyperbolic cosine.

By~\eqref{eq:corrected-equations},
$\Omega'=d/\widetilde K^2=2c/(3\xi)$. Lemma~\ref{lem:polynomial} gives
$\xi(1-t\Omega)^2=\xi_0$ for a constant $\xi_0$.
Since $\Omega=O(t)$, we have $1-t\Omega\to1$ at the entrance.
The positive lower bound on $\xi$ therefore implies $\xi_0>0$.
The invariant excludes zeros of $1-t\Omega$; continuity and its
positive entrance limit give $1-t\Omega>0$ throughout $(0,\tau_1]$.
Consequently $\xi\to\xi_0$ at zero.
Differentiating~\eqref{eq:polynomial-solution},
\begin{equation*}
 \xi\Phi'=e^{-st/2}
 \left[-\frac s2\xi(1-t\Omega)-\frac{2c}3t-\frac{4c}{3s}\right].
\end{equation*}
Comparison with the entrance flux~\eqref{eq:regular-data} gives $\xi_0=2/3$. Hence
\begin{equation*}
 \Omega'=c(1-t\Omega)^2,\qquad
 \Theta:=\frac{\Omega}{1-t\Omega},\qquad
 \Theta'=c+\Theta^2,\qquad \Theta(0)=0.
\end{equation*}
We shall also use the invariant
\begin{equation}\label{eq:sine-invariant}
 u_c'^2+cu_c^2=1
\end{equation}
which follows from the defining equation and initial values of $u_c$.
Put $v=u_c'$ and $E=\Theta v-cu_c$. Since $v'=-cu_c$ and
$\Theta'=c+\Theta^2$, we have $E'=\Theta E$ and $E(0)=0$.
The integrating factor gives $E=0$ on $[0,\tau_1]$.
Our common choice of $\tau_1$ gives $v>0$ there, hence
$\Theta=cu_c/u_c'$ and
$\xi=\frac23(1+t\Theta)^2$ throughout $(0,\tau_1]$.

The corrected-moment equations give
$(\widetilde K/\xi)'=1/\xi$ and $\widetilde K/\xi\to0$ at zero. Since
$\bigl(u_c/(u_c'+ctu_c)\bigr)'=(1+t\Theta)^{-2}$,
\begin{equation}\label{eq:identified-moments}
 \widetilde K=\frac{u_c(u_c'+ctu_c)}{u_c'^2},\qquad
 \widetilde P=\frac{3u_c^2}{2u_c'^2},\qquad
 d=\frac{cu_c^2}{u_c'^2},\qquad S=\frac2{u_cu_c'}.
\end{equation}
Here the last identity follows by substituting in $S=\xi'/\xi+2/\widetilde K$ and using~\eqref{eq:sine-invariant}.

Finally,~\eqref{eq:polynomial-solution} gives
\begin{equation*}
 \Phi=e^{-st/2}\frac{su_c'-2cu_c}{s(u_c'+ctu_c)}.
\end{equation*}
The function
$\Gamma_*(t,s)=(su_c+2u_c')e^{-st/2}/(2u_c')$
has entrance value one and derivative $-s^2\widetilde K\Phi/4$. By~\eqref{eq:regular}, it equals $\Gamma$. Therefore
\begin{equation*}
 \widehat f(t,s)=\frac{s^2\widetilde K\Phi}{2\Gamma}+S-s
 =\frac4{u_c(su_c+2u_c')}
 =\int_0^\infty e^{-sx}f_c(t,x)\dd x .
\end{equation*}
Uniqueness of Laplace transforms and continuity identify $f=f_c$.
The bounds of Lemma~\ref{lem:compact} and the additional restriction
on $\tau_1$ depend only on $m$, the law of $Y$ and the common window
bound $\Lambda$, so the interval is common to all limits.
\end{proof}

\subsection{Critical asymptotics}\label{sec:critical-proof}

The higher-moment argument below uses the derivative induction of
Chen and Shi~\cite[Section~2]{CS2021}; see also Chen, Hu and
Shi~\cite[Section~3, (3.4)--(3.6)]{CHS2022} for finite-order
tilted-moment bounds.
We retain the leading quadratic terms to obtain exact constants.

\begin{proof}[Proof of Corollary~\ref{cor:critical}]
At criticality $d_n=0$ and $\beta\E[X_nm^{X_n}]=g_n$. Compactness and Proposition~\ref{prop:entrance} identify every subsequential limit on $(0,\tau_1)$ as $f_0(t,x)=4t^{-2}e^{-2x/t}$. Thus both the local coefficient convergence and the moment convergence through order three hold along the whole sequence.

Fix $t_0\in(0,\tau_1)$ and set $N=n/t_0$. Then
$n^2w_n(k)=t_0^2F_N(t_0,(k-1)/N)$, so local uniform convergence gives~\eqref{eq:critical-local} for bounded $k/n$. Lemma~\ref{lem:upper} controls the remaining tail, since
$n^2w_n(k)\le Cn^2(n+1)/(n+k+1)^3$. In particular,
\begin{equation}\label{eq:critical-domination}
 n^2w_n(k)\le C\qquad(n,k\ge1).
\end{equation}
Dominated convergence against $k^\vartheta m^{-k}$ now gives, for every $\vartheta\ge0$,
\begin{equation}\label{eq:critical-all-moments}
 n^2\sum_{k\ge1}k^\vartheta\P(X_n=k)
 \longrightarrow\frac4\beta\sum_{k\ge1}k^\vartheta m^{-k}.
\end{equation}
The cases $\vartheta=0,1$ give survival and mean. Dividing by the survival probability gives the conditional moments and pointwise convergence of the conditional mass functions to $\beta m^{-k}$; Scheff\'e's lemma gives total variation convergence.

For a compact interval $I\subset(0,m)$, set $b=\sup I<m$.
By~\eqref{eq:critical-domination}, the summands
$n^2|s^k-1|\P(X_n=k)$ are bounded by $C(1+b^k)m^{-k}$, uniformly
for $s\in I$. The coefficient limit and dominated convergence therefore give
\[
 n^2\bigl(G_n(s)-1\bigr)
 \longrightarrow\frac4\beta\sum_{k\ge1}(s^k-1)m^{-k}
 =\frac{4m(s-1)}{\beta^2(m-s)}
\]
locally uniformly for $0<s<m$, proving~\eqref{eq:critical-pgf}.

The tilted moments use the moment convergence of Lemma~\ref{lem:compact}, rather than~\eqref{eq:critical-domination}. Indeed, if
$\mathfrak m_j=N^{1-j}\sum_k k^jw_n(k)$, integration over the lattice cells gives
$\mathfrak m_0=\mathcal M_0(F_N(t_0,\cdot))$ and
$0\le\mathfrak m_j-\mathcal M_j(F_N(t_0,\cdot))\le j\mathfrak m_{j-1}/N$
for $1\le j\le3$. Induction yields
\begin{equation}\label{eq:critical-low-moments}
 n^{1-j}\sum_{k\ge1}k^jw_n(k)\longrightarrow
 \omega_j:=\frac{j!}{2^{j-1}}\qquad(j=0,1,2,3).
\end{equation}
Since $\sum_kw_n(k)=\beta(g_n-\zeta_n)$ and $1-\zeta_n=O(n^{-2})$, this gives $n(g_n-1)\to2/\beta$. The definitions of $K_n,P_n$ then give $K_n/n\to1$, $P_n/n^2\to3/2$, and the cubic invariant gives
\begin{equation}\label{eq:critical-Pi}
 \Pi_n\sim \frac3{2P_c}n^2.
\end{equation}

Let $r\ge4$ with $\E[Y^rm^Y]<\infty$. This moment stays finite since
$\E[X_{n+1}^rm^{X_{n+1}}]\le m^r g_n^{m-1}\E[X_n^rm^{X_n}]$.
Thus~\eqref{eq:h} may be differentiated through order $r$ at $0^+$. For $2\le j\le r$ put
\begin{equation}\label{eq:M}
 D_{j,n}:=\frac{(-1)^jh_n^{(j)}(0)}{\beta^{j-1}}
 =\beta^{-j}\sum_{k\ge1}w_n(k)\prod_{i=0}^{j-1}(\beta k-1+i).
\end{equation}
Its leading term is $\sum_kk^jw_n(k)$, and
$D_{2,n}=K_n$, $D_{3,n}=P_n-(\beta-1)K_n/\beta$.
Since $h_n'(0)=0$, the Leibniz rule gives
\begin{equation}\label{eq:M-recursion}
 D_{j,n+1}=g_n^\beta D_{j,n}
 +\sum_{a=2}^{\min(m,\lfloor j/2\rfloor)}c_ag_n^{m-a}
 \sum_{\substack{i_1+\cdots+i_a=j\\i_1,\ldots,i_a\ge2}}
 \frac{j!}{i_1!\cdots i_a!}\prod_{t=1}^a D_{i_t,n}
 +O_j(1),
\end{equation}
where the bounded term comes from the zero-state polynomial in~\eqref{eq:h}.

Suppose $D_{i,n}\sim\omega_i n^{i-1}$ for $2\le i<j$. There are $j-3$ ordered pairs $i_1+i_2=j$ with both indices at least two; each contributes $2\omega_jn^{j-2}(1+o(1))$. Since $c_2=1/2$ and $g_n\to1$, the quadratic contribution is $(j-3)\omega_jn^{j-2}+o(n^{j-2})$. Terms with $a\ge3$ are $O(n^{j-3})$. Dividing by $\Pi_{n+1}=g_n^\beta\Pi_n$,
\begin{equation*}
 \frac{D_{j,n+1}}{\Pi_{n+1}}
 -\frac{D_{j,n}}{\Pi_n}
 =\frac{2P_c(j-3)\omega_j}{3}n^{j-4}+o(n^{j-4}).
\end{equation*}
Summation and~\eqref{eq:critical-Pi} yield
$D_{j,n}\sim\omega_jn^{j-1}$. The lower-degree terms in~\eqref{eq:M} are $O(n^{j-2})$, by the induction hypothesis, proving the same asymptotic for $\sum_kk^jw_n(k)$. This completes the induction and~\eqref{eq:higher-moments}.
\end{proof}
\section{Geometric comparison}\label{sec:energy}

We continue the entrance profile by exponential barriers, using a global upper bound and a lower bound inside a cone. The same comparison relates the pole of the parameter flow to the free energy, even when the limiting tilted moments are infinite.

\subsection{Comparison of initial laws}\label{sec:energy-comparison}

For an integrable law $\mu$ on $\{0,1,\ldots\}$, write
$F(\mu)=\lim_nm^{-n}\E_\mu X_n$, whose existence follows from Lemma~\ref{lem:representation}(i). We use subscripts $\mu,n$ when the initial law needs to be specified, and write $\mu\ge_{\rm st}\nu$ for stochastic domination.

\begin{lemma}[Comparison of initial laws]\label{lem:F}
For every integrable initial law $\mu$,
\begin{align}
 m^{-n}(\E_\mu X_n-\beta^{-1})&\le F(\mu)\le m^{-n}\E_\mu X_n,\label{eq:F-bounds}\\
 0\le F(\mathcal L(X))-F(\mathcal L(\widetilde X))&\le\E[X-\widetilde X]\quad(X\ge\widetilde X),\qquad
 F(\mu)=m^{-n}F(\mathcal L_\mu(X_n)).\label{eq:F-comparison}
\end{align}
In the comparison in~\eqref{eq:F-comparison}, $X,\widetilde X$ are integrable nonnegative integer-valued random variables on a common probability space.
Stochastic domination propagates through the recursion and through $F$; it holds in particular when $\mu(k)\ge\nu(k)$ for every $k\ge1$.
If $X_0^L=X_0\one_{\{X_0\le LN\}}$, $LN\ge2$, the common-tree coupling satisfies, for every $j\ge0$,
\begin{equation}\label{eq:truncation-coupling}
 d_{\rm TV}(\mathcal L(X_j),\mathcal L(X_j^L))
 \le\E[X_j-X_j^L]\le m^j\E[X_0\one_{\{X_0>LN\}}]
 \le LN\,m^{j-LN}\E[m^{X_0}].
\end{equation}
Consequently, for fixed $L>0$ and $\log\E[m^{X_0}]=o(N)$,
\begin{equation}\label{eq:truncation-error}
 \E[X_j-X_j^L]\le
 \exp\{-(L-j/N)N\log m+o(N)\},
\end{equation}
uniformly in $j\ge0$.
\end{lemma}

\begin{proof}
The mean bounds are Lemma~\ref{lem:representation}(i), also recorded in Hu and Shi~\cite[(1.6)]{HS2018}. The recursion map is nondecreasing and $1$-Lipschitz for the sum norm. Placing independent copies of a pair $X\ge\widetilde X$ at the leaves of the same tree therefore gives
$0\le\E X_n-\E\widetilde X_n\le m^n\E[X-\widetilde X]$. This proves the comparison, and restarting gives the identity for $F$. A quantile coupling proves the stochastic-domination assertion; positive-atom domination implies domination of all tails.

Apply the same coupling to $X_0,X_0^L$. Integer-valuedness gives the total-variation bound, and $x\mapsto xm^{-x}$ is decreasing for $x\ge2$, so
$\E[X_0\one_{\{X_0>LN\}}]\le LN\,m^{-LN}\E[m^{X_0}]$.
The error $\log(LN)+\log\E[m^{X_0}]=o(N)$ does not depend on $j$.
\end{proof}

\subsection{Exponential profiles and their parameter flow}\label{sec:energy-barriers}

For $a>0$, $b\in\R$ and sufficiently large real $R$, let $\gamma_R(a,b)$ be the law with
$\beta m^k\gamma_R(k)=aR^{-2}e^{bk/R}$ for $k\ge1$, and remaining mass at zero. Its truncation $\gamma_R^L(a,b)$ moves the mass above $\lfloor LR\rfloor$ to zero. The parameter flow below is the exponential ansatz of Derrida and Retaux~\cite[Section~3.2]{DR2014} and Chen, Dagard, Derrida and Shi~\cite[(24)--(29)]{CDDS2020}; related exponential-tail flows appear in Tang and Chat\'e~\cite[(10)--(12)]{TC2001}.

\begin{lemma}[Geometric trajectories]\label{lem:geometric}
Let $(A,B)$ solve $A'=AB$, $B'=A/2$ from $(a,b)$. For the recursion started from $\gamma_R(a,b)$ or $\gamma_R^L(a,b)$, on every fixed interval $[0,t]$ before the pole,
\begin{equation}\label{eq:geometric-limit}
 R^2w_n(k)=A(n/R)e^{B(n/R)k/R}+O(R^{-1})
 \quad(n\le tR,\ k+n\le LR),\qquad \E X_n=O(R^{-2}).
\end{equation}
More generally, suppose $0<a^-\le a^+$, $b^-\le b^+$ and
\begin{equation}\label{eq:barrier-initial}
 R^2w_0(k)\le a^+e^{b^+k/R}\quad(k\ge1),\qquad
 R^2w_0(k)\ge a^-e^{b^-k/R}\quad(1\le k\le LR).
\end{equation}
Let $(A^\pm,B^\pm)$ be the corresponding trajectories. Before both poles,
\begin{equation*}
 A^-(n/R)e^{B^-(n/R)k/R}-O(R^{-1})
 \le R^2w_n(k)\le
 A^+(n/R)e^{B^+(n/R)k/R}+O(R^{-1})
\end{equation*}
uniformly for $n\le tR$, $k+n\le LR$, and $\E X_n=O(R^{-2})$ uniformly for $n\le tR$. Constants depend only on the initial parameters, $L,t,m$.
\end{lemma}

\begin{proof}
\emph{The global upper barrier.}
The coefficient recursion~\eqref{eq:w} holds for every initial law on the nonnegative integers: each fixed coefficient involves only finite sums. In particular, it remains valid when a tilted moment is infinite.
The coefficients in~\eqref{eq:w} satisfy $c_1=1$ and
$c_{i+1}/c_i=(m-i)/((i+1)\beta)\le1/2$. If
$w_n(k)\le\alpha e^{bk/R}$ globally, counting compositions of $k+1$ gives
\begin{equation*}
 w_{n+1}(k)\le
 \alpha e^{b(k+1)/R}\sum_{i=1}^mc_i\alpha^{i-1}\binom{k}{i-1}
 \le\alpha e^{b/R}e^{(b+R\alpha/2)k/R}.
\end{equation*}
Thus the parameters
\begin{equation}\label{eq:upper-parameters}
 a^+_{n+1}=a_n^+e^{b_n^+/R},\qquad
 b^+_{n+1}=b_n^++a_n^+/(2R)
\end{equation}
propagate the bound
\begin{equation}\label{eq:upper-barrier}
 R^2w_n(k)\le a_n^+e^{b_n^+k/R}\qquad(k\ge1).
\end{equation}
On a compact neighbourhood of the trajectory, this is an Euler scheme with local error $O(R^{-2})$. Its error satisfies
$E_{n+1}\le(1+C/R)E_n+C/R^2$ up to exit from that neighbourhood. Discrete Gronwall gives $E_n=O(R^{-1})$ for $n\le tR$ and prevents exit. Hence the parameters remain bounded and
\begin{equation}\label{eq:upper-profile-error}
 R^2w_n(k)\le A^+(n/R)e^{B^+(n/R)k/R}+O(R^{-1})
 \quad(k+n\le LR).
\end{equation}
Summing the global bound against $m^{-k}$ and $km^{-k}$ gives
\begin{equation}\label{eq:q-mean-geometric}
 1-\zeta_n=O(R^{-2}),\qquad \E X_n=O(R^{-2})
 \quad(n\le tR),
\end{equation}
since $|b_n^+|/R\le(\log m)/2$ for large $R$.

\emph{The lower barrier in the cone.}
Choose $C_{\rm low}$ using the preceding bounds, and set
\begin{equation}\label{eq:lower-parameters}
 a^-_{n+1}=a_n^-e^{b_n^-/R-C_{\rm low}/R^2},\qquad
 b^-_{n+1}=b_n^-+a_n^-/(2R).
\end{equation}
The parameter maps are increasing in $a>0,b$, so $a_n^-\le a_n^+$ and $b_n^-\le b_n^+$; in particular the lower amplitudes are bounded independently of $C_{\rm low}$. Suppose the lower bound holds at time $n$ inside the cone. For $k+n+1\le LR$, all unary and binary inputs lie in that cone. Keeping these terms in~\eqref{eq:w}, and using $\zeta_n^{m-2}\ge\zeta_n^\beta$, gives
\begin{equation*}
 w_{n+1}(k)\ge
 \zeta_n^\beta R^{-2}a_n^-e^{b_n^-(k+1)/R}
 \left(1+\frac{a_n^-k}{2R^2}\right).
\end{equation*}
Here $\log\zeta_n\ge-C/R^2$ by~\eqref{eq:q-mean-geometric}, and
$\log(1+a_n^-k/(2R^2))\ge a_n^-k/(2R^2)-C/R^2$, uniformly in the cone. A fixed sufficiently large $C_{\rm low}$ therefore gives, by induction,
\begin{equation}\label{eq:lower-barrier}
 R^2w_n(k)\ge a_n^-e^{b_n^-k/R}\qquad(k+n\le LR).
\end{equation}
The lower scheme has the same $O(R^{-2})$ local error. The preceding stopped Euler argument yields
$(a_n^-,b_n^-)=(A^-(n/R),B^-(n/R))+O(R^{-1})$.
This proves the general assertion; taking equal initial parameters proves~\eqref{eq:geometric-limit}.
\end{proof}

\subsection{Continuation of the entrance profile}\label{sec:energy-window}

\begin{proof}[Proof of Theorem~\ref{thm:window}]
\emph{Coefficient convergence.}
Lemma~\ref{lem:compact} and Proposition~\ref{prop:entrance} give convergence of the coefficients and the tilted moments of orders zero through three on a common short interval, since every subsequence has a further subsequence with the same limit. Fix a small $t_0>0$ in that interval, put $n_0=\lfloor Nt_0\rfloor$, and restart from $\mu_N=\mathcal L(X_{n_0}(p_N))$. With
$a=4/u_c(t_0)^2$ and $b=-2u_c'(t_0)/u_c(t_0)$,
\begin{equation}\label{eq:restart-local}
 \sup_{1\le k\le LN}|N^2w_{\mu_N}(k)-ae^{bk/N}|\longrightarrow0
 \qquad(L<\infty).
\end{equation}
The entrance moment bounds give $g_{n_0}=1+O(N^{-1})$, so
$\log\E_{\mu_N}[m^X]=o(N)$.

Fix an elapsed time $t<T_c-t_0$ and mass cutoff $L_0$, and choose $L>t+L_0+1$. For each $\delta\in(0,a)$, the law $\mu_N^L$ truncated at $\lfloor LN\rfloor$ satisfies, for large $N$,
\begin{equation}\label{eq:restart-barriers}
 (a-\delta)e^{bk/N}\le N^2w_{\mu_N^L}(k)
 \le(a+\delta)e^{bk/N}\quad(1\le k\le LN),
\end{equation}
and the upper bound is global. By~\eqref{eq:sine-invariant},
\begin{equation*}
 A(s)=4/u_c(t_0+s)^2,\qquad
 B(s)=-2u_c'(t_0+s)/u_c(t_0+s)
\end{equation*}
solve the parameter flow. Continuous dependence on initial data puts both trajectories started from $(a\pm\delta,b)$ before their poles on $[0,t]$, for small $\delta$, and makes them converge uniformly to $(A,B)$ as $\delta\downarrow0$. Lemma~\ref{lem:geometric}, followed by this limit, gives
\begin{equation}\label{eq:truncated-continuation}
 N^2w_{\mu_N^L,j}(k)\longrightarrow f_c(t_0+s,x)
 \quad\text{when }j/N\to s\le t,\quad k/N\to x\le L_0,
\end{equation}
uniformly on these compact ranges. The truncation error in a coefficient is at most
\begin{equation*}
 N^2\beta m^k\E[X_j-X_j^L]
 \le\exp\{-(L-t-L_0)N\log m+o(N)\},
\end{equation*}
by~\eqref{eq:truncation-coupling}. This proves~\eqref{eq:window-local} on the full domain, by taking $j=\lfloor Nt'\rfloor-n_0$ and varying $t_0,t,L_0$.

\emph{Survival and mean.}
For the truncated law, the summands in the scaled survival probability and mean are
\[
 \frac{N^2}{\beta}m^{-k}w_{\mu_N^L,j}(k)
 \quad\text{and}\quad
 \frac{N^2}{\beta}km^{-k}w_{\mu_N^L,j}(k),
\]
respectively. The upper parameters remain bounded on $[0,t]$, so these summands
are bounded by constant multiples of $m^{-k/2}$ and $km^{-k/2}$, respectively.
The sums therefore converge uniformly in time by~\eqref{eq:truncated-continuation}.
Since $\sum_{k\ge1}m^{-k}=1/\beta$ and $\sum_{k\ge1}km^{-k}=m/\beta^2$, their limits are
$4/(\beta^2u_c(t')^2)$ and $4m/(\beta^3u_c(t')^2)$.
Equation~\eqref{eq:truncation-coupling} removes the truncation for both observables. This proves~\eqref{eq:window-survival}.

\emph{Tilted moments.}
Set $\mathcal S_{N,n}=\beta N(g_n-1)$. The exact identities
\begin{gather}
 N\sum_kw_n(k)=\mathcal S_{N,n}+\beta N(1-\zeta_n),\qquad
 \sum_kkw_n(k)=g_n+d_n,\notag\\
 \sum_kk^2w_n(k)=K_n+(g_n+d_n)/\beta,\qquad
 \sum_kk^3w_n(k)=P_n-\frac{\beta-1}{\beta}K_n
                       +(g_n+d_n)/\beta^2\label{eq:moment-identities}
\end{gather}
relate the recursions to the moments. Integration over the lattice cells, as in~\eqref{eq:critical-low-moments}, and the entrance convergence imply
\begin{equation}\label{eq:restart-moments}
 (\mathcal S_{N,n_0},d_{n_0},K_{n_0}/N,P_{n_0}/N^2)
 \longrightarrow(\mathfrak m_0,\mathfrak m_1-1,\mathfrak m_2,\mathfrak m_3),
\end{equation}
where $\mathfrak m_j(t)=\int_0^\infty x^jf_c(t,x)\dd x$ and the right-hand side is evaluated at $t=t_0$.

Fix $t_2>t_0$ such that $u_c'>0$ on $[t_0,t_2]$. Survival convergence gives
$(1-\zeta_n)=O(N^{-2})$ there and
$\beta^2N^2(1-\zeta_n)\to4/u_c(n/N)^2$ uniformly. On bounded sets of $\mathcal S_{N,n}$, expansion of~\eqref{eq:G} at $m$ gives
\begin{equation}\label{eq:scalar-Euler}
 N(\mathcal S_{N,n+1}-\mathcal S_{N,n})
 =\tfrac12\mathcal S_{N,n}^2-\beta^2N^2(1-\zeta_n)+O(N^{-1}).
\end{equation}
The function $S=2/(u_cu_c')$ solves $S'=S^2/2-4/u_c^2$ with the initial value in~\eqref{eq:restart-moments}. The stopped Euler argument in the proof of Lemma~\ref{lem:geometric} applies: the drift is locally Lipschitz and the forcing converges uniformly. Its error is bounded by a constant times the initial error, the forcing error and $N^{-1}$. Hence $\mathcal S_{N,\lfloor Nt\rfloor}\to S(t)$ uniformly on $[t_0,t_2]$.

Writing $d_{N,n}=d_n$, $K_{N,n}=K_n/N$, $P_{N,n}=P_n/N^2$, the exact recursions similarly give, on bounded sets,
\begin{align}
 N(d_{N,n+1}-d_{N,n})&=\mathcal S_{N,n}d_{N,n}+O(N^{-1}),\notag\\
 N(K_{N,n+1}-K_{N,n})&=\mathcal S_{N,n}K_{N,n}+d_{N,n}^2-1+O(N^{-1}),\label{eq:moment-Euler}\\
 N(P_{N,n+1}-P_{N,n})&=\mathcal S_{N,n}P_{N,n}+3d_{N,n}K_{N,n}+O(N^{-1}).\notag
\end{align}
This triangular system is locally Lipschitz. Its solution from the entrance values is given by the moment functions of $f_c$ (with the argument $t$ suppressed):
\begin{equation}\label{eq:fc-moments}
 \mathfrak m_0=\frac2{u_cu_c'},\qquad \mathfrak m_1=\frac1{u_c'^2},\qquad
 \mathfrak m_2=\frac{u_c}{u_c'^3},\qquad \mathfrak m_3=\frac{3u_c^2}{2u_c'^4}.
\end{equation}
Indeed, direct differentiation gives~\eqref{eq:off-continuum} for
$(d,K,P)=(\mathfrak m_1-1,\mathfrak m_2,\mathfrak m_3)$. The same stopped Euler argument and~\eqref{eq:moment-identities} therefore prove part (ii) while $u_c'>0$.

For $c>0$ and $t\in[T_c/2,T_c)$, local coefficient convergence gives, for every $L$ and $0\le j\le3$,
\begin{equation*}
 \liminf_N N^{1-j}\sum_{k\ge1}k^jw_{\lfloor Nt\rfloor}(k)
 \ge\int_0^Lx^jf_c(t,x)\dd x
 \ge\frac4{u_c(t)^2}\frac{L^{j+1}}{j+1}.
\end{equation*}
Let $L\to\infty$. Finally, the argument applies to every converging sequence of window parameters. Failure of uniformity on an admissible compact parameter set would give a convergent subsequence contradicting the result just proved and continuity of $f_c$ in $(c,t,x)$.
\end{proof}

\subsection{The supercritical energy}\label{sec:energy-free}

The exit-time interpretation of the free energy goes back to Derrida and Retaux~\cite[Section~3.2]{DR2014}; see also Chen, Dagard, Derrida, Hu, Lifshits and Shi~\cite[Section~1.2]{CDDHLS2021} and the quantitative exit-time analysis for a geometric-offspring
model in Alsmeyer, Hu and
Mallein~\cite[Section~5, especially Lemma~5.1]{AHM2025}.
Here a family of truncated exponential seeds connects the parameter pole to a fixed law with positive free energy.

\begin{lemma}[Geometric-profile transfer]\label{lem:transfer}
Suppose that, for every $L<\infty$,
\begin{equation*}
 \sup_{1\le k\le LN}|N^2\beta m^k\mu_N(k)-ae^{bk/N}|\longrightarrow0,
 \qquad \log\E_{\mu_N}[m^X]=o(N),
\end{equation*}
where $a>b^2$. Then
\begin{equation}\label{eq:transfer}
 \frac{-\log F(\mu_N)}{N\log m}\longrightarrow
 T(a,b):=\frac2{\sqrt{a-b^2}}
 \left(\frac\pi2-\arctan\frac b{\sqrt{a-b^2}}\right).
\end{equation}
\end{lemma}

\begin{proof}
\emph{A fixed positive-energy seed.}
Put $\sigma_R=\gamma_R^4(1,1)$. Its trajectory is
$A(t)=(1-t/2)^{-2}$, $B(t)=(1-t/2)^{-1}$. At
$n_R=\lfloor3R/2\rfloor$, Lemma~\ref{lem:geometric} gives
$R^2w_{\sigma_R,n_R}(k)=16e^{4k/R}+O(R^{-1})$ for $1\le k\le2R$.
Since $16e^{4y}-4e^{2y}\ge12$ for $y\ge0$, for all sufficiently large real $R$,
\begin{equation}\label{eq:seed-one-step}
 \mathcal L_{\sigma_R}(X_{n_R})\ge_{\rm st}\sigma_{R/2}.
\end{equation}
Fix a sufficiently large $R_0$ and iterate until the scale $R_1$ lies in $[R_0,2R_0)$. The total time is at most $3R$. The terminal seed dominates
$\sigma_*=\gamma_{2R_0}^2(1,1)$: its support contains $1\le k\le4R_0$, and there
$R_1^{-2}e^{k/R_1}\ge(2R_0)^{-2}e^{k/(2R_0)}$.
For this fixed seed,
\begin{equation*}
 d_0(\sigma_*)\longrightarrow\int_0^2xe^x\dd x-1=e^2>0
 \quad(R_0\to\infty).
\end{equation*}
Indeed, $\beta\E_{\sigma_*}[X_0m^{X_0}]$ is a Riemann sum for the displayed integral with mesh $1/(2R_0)$, and $\E_{\sigma_*}[m^{X_0}]=1+O(R_0^{-1})$. Choose $R_0$ so that the supercritical criterion of Chen, Derrida, Hu, Lifshits and Shi~\cite[Theorem~1]{CDHLS2019} gives $F_*:=F(\sigma_*)>0$. Restarting and domination yield
\begin{equation}\label{eq:seed-exit}
 F(\sigma_R)\ge F_*m^{-3R}\qquad(R\ge R_0).
\end{equation}

\emph{Comparison with the pole.}
The invariant $A-B^2=a-b^2>0$ reduces the flow to
$B'=(B^2+a-b^2)/2$. Its solution has pole $T(a,b)$, and
\begin{equation}\label{eq:pole-asymptotics}
 \varepsilon^2A(T(a,b)-\varepsilon)\longrightarrow4,\qquad
 \varepsilon B(T(a,b)-\varepsilon)\longrightarrow2.
\end{equation}
Fix $0<\delta<a-b^2$, write $T_\pm=T(a\pm\delta,b)$, and choose $L>T_-$. The local hypothesis implies
$\gamma_N^L(a-\delta,b)\le_{\rm st}\mu_N$, while $\mu_N^L$ is bounded globally above by the profile with parameters $(a+\delta,b)$. For every $t<T_+$, Lemmas~\ref{lem:geometric} and~\ref{lem:F} give
\begin{equation*}
 F(\mu_N)\le C_tN^{-2}m^{-\lfloor tN\rfloor}
                  +\exp\{-LN\log m+o(N)\}.
\end{equation*}
Letting $t\uparrow T_+$ and then $\delta\downarrow0$ proves
\begin{equation}\label{eq:transfer-lower-limit}
 \liminf_N\frac{-\log F(\mu_N)}{N\log m}\ge T(a,b).
\end{equation}

For the reverse bound, let $(A^-,B^-)$ start from $(a-\delta,b)$. Choose $\varepsilon>0$ small enough that $T_-+3\varepsilon<L$ and
\begin{equation}\label{eq:seed-profile-inequality}
 \varepsilon^2A^-(T_--\varepsilon)
       e^{\varepsilon B^-(T_--\varepsilon)y}>e^y
       \qquad(0\le y\le4).
\end{equation}
This follows uniformly from~\eqref{eq:pole-asymptotics}, since the left side tends to $4e^{2y}$. At generation $n=\lfloor(T_--\varepsilon)N\rfloor$, the lower barrier for $\gamma_N^L(a-\delta,b)$ is valid for $k\le4\varepsilon N$, because $k+n\le(T_-+3\varepsilon)N<LN$. Equation~\eqref{eq:seed-profile-inequality} therefore makes the evolved law dominate $\sigma_{\varepsilon N}$. Thus
\begin{equation*}
 F(\mu_N)\ge F(\gamma_N^L(a-\delta,b))
 \ge m^{-n}F(\sigma_{\varepsilon N})
 \ge F_*m^{-(T_-+2\varepsilon)N}.
\end{equation*}
Let $\varepsilon\downarrow0$, then $\delta\downarrow0$. This proves~\eqref{eq:transfer}.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:energy}]
Set $N=(p-p_c)^{-1/2}$ and restart at $n_0=\lfloor Nt_0\rfloor$, for a fixed small entrance time $t_0>0$. Here $c=\kappa^2$. The restart law $\mu_N=\mathcal L(X_{n_0}(p))$ satisfies the hypotheses of Lemma~\ref{lem:transfer}, with
\begin{equation*}
 a=4/u_c(t_0)^2,\qquad b=-2u_c'(t_0)/u_c(t_0),\qquad
 a-b^2=4c>0,\qquad G_{n_0}(m)=1+O(N^{-1}).
\end{equation*}
The remaining pole time is $T(a,b)=T_c-t_0$. By~\eqref{eq:F-comparison},
\begin{equation*}
 \frac{-\log F_\infty(p)}{N\log m}
 =\frac{n_0}{N}+\frac{-\log F(\mu_N)}{N\log m}
 \longrightarrow t_0+(T_c-t_0)=\frac\pi\kappa,
\end{equation*}
which is~\eqref{eq:energy}.
\end{proof}
\section{The subcritical decay constant}\label{sec:dual}

The window theorem concerns generations of order $(p_c-p)^{-1/2}$, whereas the decay rate is defined by letting the generation tend to infinity at fixed $p$. We connect these scales through the radius of exponential moments bounded uniformly over all generations. A scalar recursion then gives trapping and escape criteria which remain valid after the critical window.

\subsection{The uniform moment radius}\label{sec:dual-radius}

We first consider an arbitrary initial law on $\{0,1,\ldots\}$. Write $G_n(s)=\E[s^{X_n}]$, $\zeta_n=\P(X_n=0)$ and $g_n=G_n(m)$, as in Section~\ref{sec:discrete}.

\begin{lemma}[Uniform moment radius]\label{lem:radius}
Suppose $\E[X_0m^{X_0}]<\infty$ and $d_0<0$, and set
$$
 \mathcal R=\sup\{s\ge1:\sup_{n\ge0}G_n(s)<\infty\}.
$$
Then $\mathcal R\ge m$ and, with $\log0=-\infty$,
\begin{equation}\label{eq:radius-rate}
 \lim_{n\to\infty}\frac1n\log\P(X_n>0)
 =\lim_{n\to\infty}\frac1n\log\E X_n
 =\log(m/\mathcal R).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Recursions under a tilted first moment.}
The generating-function identity~\eqref{eq:G} holds for every $s\ge1$, with values in $[1,\infty]$, and gives
\begin{equation}\label{eq:radius-recursion}
 G_{n+1}(s)=\frac{G_n(s)^m}{s}+\left(1-\frac1s\right)\zeta_n^m,
 \qquad \frac{G_n(s)^m}{s}\le G_{n+1}(s)\le G_n(s)^m.
\end{equation}
Indeed, it follows by separating the event that all inputs vanish, including when $G_n(s)=\infty$. For finite $v_n=G_n(s)-1$, expansion and $\zeta_n\le1$ yield
\begin{align}
 v_{n+1}-v_n
 &=\left(\frac ms-1\right)v_n+
   \frac1s\sum_{\ell=2}^m\binom m\ell v_n^\ell
   -\left(1-\frac1s\right)(1-\zeta_n^m),\label{eq:excess-exact}\\
 v_{n+1}&\le\frac{(1+v_n)^m-1}{s}
 \le\frac{mG_n(s)^\beta}{s}\,v_n.\label{eq:mean-value}
\end{align}
The tilted first moment propagates since
$\E[X_{n+1}m^{X_{n+1}}]\le m\E[X_nm^{X_n}]g_n^\beta$.
Differentiating the identity for $1<s<m$ and letting $s\uparrow m$ by monotone convergence therefore gives $d_{n+1}=g_n^\beta d_n$ under the present assumptions.

\emph{The upper bound.}
Since $d_n=d_0\Pi_n\ge-1$, the products $\Pi_n=\prod_{j<n}g_j^\beta$ are bounded. Thus $g_n\to1$, $\sup_ng_n<\infty$ and $q_n:=\P(X_n>0)\to0$, proving $\mathcal R\ge m$.

For $1<s<s'<\mathcal R$, H\"older's inequality with $\alpha=\log s/\log s'$ gives
$$
 G_n(s)-1\le G_n(s')^\alpha q_n^{1-\alpha}\longrightarrow0.
$$
Consequently~\eqref{eq:mean-value} gives $v_{n+1}\le(m/s+o(1))v_n$ for $v_n=G_n(s)-1$. Since $\E X_n\le v_n/(s-1)$, iteration yields
$$
 \limsup_{n\to\infty}n^{-1}\log\E X_n\le\log(m/s).
$$
Letting $s\uparrow\mathcal R$ proves the upper bound, including the case $\mathcal R=\infty$, in which both limits equal $-\infty$.

\emph{The lower bound.}
Suppose $\mathcal R<\infty$ and fix $s>\mathcal R$. Some generation $j$ satisfies $G_j(s)>s^{1/\beta}$. By truncation, there is a bounded integer-valued $\widehat X\le X_j$ with $\E[s^{\widehat X}]>s^{1/\beta}$, even if $G_j(s)=\infty$. Put $W=\widehat X-\beta^{-1}$, $\theta=\log s$ and $\chi=\log\E[e^{\theta W}]>0$. Under the exponential tilt with density $e^{\theta W-\chi}$, the mean $a$ of $W$ satisfies $a\ge\chi/\theta>0$. Fix $0<\delta<a$ with $2\theta\delta<\chi$.

We use a block of logarithmic height, adapting the construction of Chen, Hu and Shi~\cite[proof of Lemma~3.4]{CHS2024}. The first $J$ leaves in lexicographic order of a complete $m$-ary tree of height $\ell=\lceil\log_mJ\rceil$ have at most
$$
 \sum_{i=1}^\ell\left\lceil Jm^{-i}\right\rceil\le J/\beta+\ell
$$
internal ancestors. Put independent copies of $\widehat X$ at these leaves and zero elsewhere. Each internal ancestor removes at most one unit, so the root mass is at least $\sum_{i\le J}W_i-\ell$. By monotonicity, this also bounds from below a copy of $X_{j+\ell}$.

For large $n$, take
$$
 J=\left\lceil\frac{n-j+1}{a-\delta}\right\rceil,
 \qquad \ell=\lceil\log_mJ\rceil,\qquad r=n-j-\ell.
$$
On the event $(a-\delta)J\le\sum_{i\le J}W_i\le(a+\delta)J$, the block root has mass at least $r+1$. The law of large numbers under the product tilt, followed by the change of measure, gives
$$
 Q_n:=\P(X_{j+\ell}\ge r+1)
 \ge e^{[\chi-\theta(a+\delta)]J}(1-o(1))
 \ge e^{-\theta n+o(n)}.
$$
For the last inequality, the exponent divided by $n$ tends to
$-\theta+(\chi-2\theta\delta)/(a-\delta)>-\theta$. This is the usual Cram\'er change of measure; see Dembo and Zeitouni~\cite[Section~2.2]{DZ2010}.

At depth $r$ below the root there are $m^r$ independent blocks. One block of mass at least $r+1$ forces a positive root, since a mass loses at most one unit along each ancestral edge. Hence
$$
 \P(X_n>0)\ge1-(1-Q_n)^{m^r}
 \ge(1-e^{-1})\min\{1,m^rQ_n\}.
$$
As $\ell=O(\log n)$ and $s>m$, this gives
$\liminf n^{-1}\log\P(X_n>0)\ge\log(m/s)$. Let $s\downarrow\mathcal R$ and use $\P(X_n>0)\le\E X_n$ to conclude.
\end{proof}

\subsection{The scalar limit}\label{sec:dual-critical}\label{sec:dual-scalar}

We return to the family in~\eqref{eq:model} under~\eqref{eq:hyp}.
Through the end of the proof of~\eqref{eq:dual}, we additionally assume
$\E[s_0^Y]<\infty$ for some $s_0>m$.
The following bounds are uniform over all generations, including those beyond the critical window.

\begin{lemma}[Critical derivative and exponential-moment bounds]\label{lem:critical-derivatives}\label{lem:subcritical-bounds}
There are $C_0,C<\infty$ and $\omega>0$, depending only on $m$, the law of $Y$ and $s_0$, such that
$$
 (G_n^c)^{(k)}(m)\le k!\,C_0^k(n+1)^{k-1}
 \qquad(n\ge0,\ k\ge1),
$$
and, for every $n\ge0$ and $0\le p\le p_c$,
\begin{equation}\label{eq:dual-exp-entrance}
 G_n\left(m+\frac{\omega}{n+1};p\right)-1\le\frac C{n+1},
 \qquad \P(X_n(p)>0)\le\frac C{(n+1)^2}.
\end{equation}
Moreover $G_n(s_0;p)<\infty$ for every such $n,p$.
\end{lemma}

\begin{proof}
The exponential moment at $s_0$ propagates by~\eqref{eq:radius-recursion}. The derivative estimate is Chen and Shi~\cite[Theorem~1.2 in arXiv:2006.06140v1]{CS2021}, whose assumptions are criticality, an exponential moment beyond $m$, and positive probability of an initial mass at least two. If $\P(Y\ge2)>0$, they hold at generation zero. Otherwise $Y\equiv1$ and $p_c<1$ implies $m\ge3$; with probability $p_c^m>0$, the mass at generation one equals $m-1\ge2$. Criticality and the exponential moment persist, so the theorem applies after that generation. The first two generations are absorbed into $C_0$, since their generating functions are finite at a fixed argument larger than $m$.

Choose $\omega<(s_0-m)/2$ with $C_0\omega<1/2$. Expanding at $m$, using nonnegative Taylor coefficients and~\eqref{eq:coarse}, gives
$$
 G_n^c\left(m+\frac{\omega}{n+1}\right)-1
 \le g_n^c-1+\frac1{n+1}\sum_{k\ge1}(C_0\omega)^k
 \le\frac C{n+1}.
$$
The critical survival bound follows from Corollary~\ref{cor:critical}, after adjusting $C$ for the first generations. Both bounds transfer to $p\le p_c$ by the coupling in the proof of Lemma~\ref{lem:matching}.
\end{proof}

Put $p_N=p_c-N^{-2}$. For $a>0$, write
$$
 s_N=me^{a/N},\qquad
 V_{N,n}=\beta N\{G_n(s_N;p_N)-1\},
$$
and define
$$
 A(t)=4\kappa^2\operatorname{csch}^2(\kappa t),\qquad
 b(t)=2\kappa\coth(\kappa t),\qquad
 t_*(a)=\inf\{t>0:b(t)\le a\},
$$
with $\inf\emptyset=\infty$. Thus $f_{-\kappa^2}(t,x)=A(t)e^{-b(t)x}$; the positive decay rate $b$ is the negative of the logarithmic slope $B$ in Section~\ref{sec:energy-barriers}.

\begin{lemma}[Scalar limit]\label{lem:dual-scalar}
Locally uniformly on $0<t<t_*(a)$,
\begin{equation}\label{eq:dual-scalar}
 V_{N,\lfloor Nt\rfloor}\longrightarrow
 V_a(t):=\frac{A(t)}{b(t)-a}.
\end{equation}
The limit solves $V_a'=V_a^2/2-aV_a-A$. If $a<2\kappa$, then $t_*(a)=\infty$ and $V_a(t)\to0$ as $t\to\infty$. If $a>2\kappa$, then $t_*(a)<\infty$ and $V_a(t)\to\infty$ as $t\uparrow t_*(a)$.
\end{lemma}

\begin{proof}
We first identify the transform at a small positive time. Fix $a'>a$ and choose $t_0>0$ so small that $b(t_0)>a'$ and
$$
 me^{a'/N}\le m+\frac{\omega}{\lfloor Nt_0\rfloor+1}
$$
for all large $N$. With $n_0=\lfloor Nt_0\rfloor$, Lemma~\ref{lem:subcritical-bounds} gives
$$
 N\sum_{k\ge1}e^{a'k/N}w_{n_0}(k;p_N)\le C_{t_0}.
$$
Consequently the contribution of $k>LN$ at exponent $a$ is at most $C_{t_0}e^{-(a'-a)L}$. On $k\le LN$, the local limit and Riemann sums apply, while $N\P(X_{n_0}>0)\to0$. Since
$$
 V_{N,n_0}
 =N\sum_{k\ge1}e^{ak/N}w_{n_0}(k;p_N)
   -\beta N\P(X_{n_0}>0),
$$
we obtain $V_{N,n_0}\to\int_0^\infty e^{ax}f_{-\kappa^2}(t_0,x)\dd x=V_a(t_0)$.

Uniformly for $n/N$ in compact subsets of $(0,\infty)$ and $V_{N,n}$ in bounded sets, expansion of~\eqref{eq:excess-exact} gives
\begin{equation}\label{eq:dual-euler}
 N(V_{N,n+1}-V_{N,n})
 =\frac12V_{N,n}^2-aV_{N,n}
   -\beta^2N^2\P(X_n(p_N)>0)+O(N^{-1}).
\end{equation}
The forcing term converges locally uniformly to $A(t)$ by Theorem~\ref{thm:window}. Also $A'=-Ab$ and $b'=-A/2$, so direct differentiation gives the stated equation for $V_a$.

Fix $t_0<t_1<t_*(a)$. The stopped Euler argument from Lemma~\ref{lem:geometric} applies to~\eqref{eq:dual-euler}: on a bounded neighbourhood of $V_a([t_0,t_1])$, the drift is Lipschitz, the forcing converges uniformly, and the initial values converge. It gives uniform convergence on $[t_0,t_1]$; $t_0$ may be chosen below any prescribed compact subinterval. Finally, $b(t)\downarrow2\kappa$ and $A(t)\downarrow0$, giving the asserted behaviour on either side of $a=2\kappa$.
\end{proof}

\subsection{Trapping and escape}\label{sec:dual-proof}

The contraction statement in part~\textup{(i)} below is the estimate
proved by Chen, Hu and Shi~\cite[Lemma~4.5 and its proof]{CHS2022},
also recalled in~\cite[Fact~2.4]{CHS2024}. We record it with the
initial-excess prefactor used in that proof.

\begin{lemma}[Trapping and escape]\label{lem:trap-escape}
\textup{(i)} If $s>1$, $G_{n_0}(s)<\infty$ and $q_*=mG_{n_0}(s)^\beta/s<1$, then
$$
 G_{n_0+j}(s)-1\le q_*^j\{G_{n_0}(s)-1\}\qquad(j\ge0).
$$
\textup{(ii)} Fix $a,t_b>0$. There is $D<\infty$ such that, for all large $N$, if
$$
 G_n(me^{a/N};p_N)-1\ge D/N
 \quad\text{at some }n\ge t_bN,
$$
then $\sup_jG_j(me^{a/N};p_N)=\infty$.
\end{lemma}

\begin{proof}
For~(i), \eqref{eq:mean-value} gives the first contraction. Since $G_{n_0+1}(s)\le G_{n_0}(s)$, its factor remains at most $q_*$, and induction applies.

For~(ii), let $v_n=G_n(me^{a/N};p_N)-1$. The survival bound~\eqref{eq:dual-exp-entrance} holds for every $n\ge t_bN$. Hence~\eqref{eq:excess-exact}, retaining the quadratic term and using $e^{-a/N}\ge1-a/N$, gives
$$
 v_{n+1}-v_n\ge-\frac aN v_n+\frac\beta4v_n^2-\frac{C_b}{N^2}
 \qquad(n\ge t_bN)
$$
for all large $N$, without an upper restriction on $v_n$. Choose $D$ with $a/D+C_b/D^2\le\beta/8$. Once $v_n\ge D/N$, the inequality becomes
$$
 v_{n+1}\ge v_n+\frac\beta8v_n^2.
$$
The threshold persists and the sequence is unbounded, proving~(ii).
\end{proof}

\begin{proof}[Proof of~\eqref{eq:dual}]
For $0<p<p_c$, $d_0(p)=p/p_c-1<0$, so Lemma~\ref{lem:radius} identifies both rates and gives $r(p)=\log(\mathcal R(p)/m)$.

Fix $0<a<2\kappa$. By Lemma~\ref{lem:dual-scalar}, choose $T$ with $V_a(T)<a/2$. Then
$$
 \frac{mG_{\lfloor NT\rfloor}(s_N;p_N)^\beta}{s_N}
 =1+\frac{V_a(T)-a+o(1)}N<1.
$$
Lemma~\ref{lem:trap-escape}(i) bounds all subsequent moments. Earlier ones are finite since $s_N<s_0$ for large $N$. Thus $\mathcal R(p_N)\ge s_N$ and $Nr(p_N)\ge a$.

If $a>2\kappa$, fix $0<t_b<t_*(a)$ and let $D$ be as in Lemma~\ref{lem:trap-escape}(ii). The pole of $V_a$ supplies $T\in(t_b,t_*(a))$ with $V_a(T)>\beta D$. By~\eqref{eq:dual-scalar}, $G_{\lfloor NT\rfloor}(s_N;p_N)-1\ge D/N$ for large $N$. Therefore $\mathcal R(p_N)\le s_N$ and $Nr(p_N)\le a$. Letting $a$ tend to $2\kappa$ from either side proves $Nr(p_N)\to2\kappa$. Since $N=(p_c-p)^{-1/2}$ may be real, this is~\eqref{eq:dual}.

The rate is positive near $p_c$, and hence throughout $(0,p_c)$ by monotonicity in $p$. It is finite there: $p_c<1$ implies that some $k>1/\beta$ has $\P(Y=k)>0$, so, for each $p>0$ and sufficiently large finite $s$, $G_0(s;p)>s^{1/\beta}$. The lower bound in~\eqref{eq:radius-recursion} then makes $G_n(s;p)$ unbounded, and $\mathcal R(p)<\infty$.
\end{proof}

\begin{remark}\label{rem:extra-moment}
Chen, Hu and Shi~\cite[Remark~1.2]{CHS2024} show that, at a fixed $p>0$, positive exponential decay of the mean requires an exponential moment beyond $m$. For example, if $\P(Y=k)\asymp m^{-k}k^{-5}$, then~\eqref{eq:hyp} holds but $r(p)=0$ for every $0<p<p_c$.
\end{remark}

\begin{proof}
For this law, $\E[Y^3m^Y]<\infty$ and $\E[s^Y]=\infty$ for every $s>m$. Its unbounded support gives $p_c<1$. For $0<p<p_c$, the initial exponential moments force $\mathcal R(p)\le m$, while Lemma~\ref{lem:radius} gives the reverse inequality and hence $r(p)=0$.
\end{proof}
\section{Genealogical convergence}\label{sec:tree}

We transfer local coefficient limits to conditioned genealogies. Conditional branching and uniform division estimates give convergence on finite truncations; control of terminal masses then gives marked completion. The finite-genealogy argument follows Hu, Mallein and Pain~\cite[Lemma~4.2, Remark~4.3 and proof of Theorem~4.5]{HMP2020}. Related discrete constructions are the open paths of Chen, Dagard, Derrida, Hu, Lifshits and Shi~\cite[Section~4.3]{CDDHLS2021}, which may start at a zero-mass vertex, and the pivotal vertices of Chen, Hu and Shi~\cite[Definition~2.1]{CHS2022}.

Throughout, $H_N=\lfloor Nh\rfloor$, and limits may be taken along any sequence of real $N\to\infty$.

\subsection{Genealogies and convergence}\label{sec:tree-defs}

\paragraph{Cells and skeletons.}
Realize the recursion on the complete ordered $m$-ary tree of height $H_N$, with independent initial masses at its leaves. A vertex is red if it and all its ancestors have positive mass. The children of a vertex are ordered by their slots in $\{1,\ldots,m\}$. A \emph{cell} is a maximal unary chain, starting at the root or at a child of a branching red vertex. Cells receive Ulam--Harris labels in slot order.

Fix $T<h$ and put $j_T=\lfloor NT\rfloor$. The truncated genealogy contains the cells born at depths at most $j_T$. A cell born at a vertex of depth $j$ and mass $k$ has birth data $(b_u,y_u)=(j/N,k/N)$. If its chain first branches at depth $l<j_T$, its division time is $\tau_u=(l+1)/N$, the birth time of its daughters. Otherwise set $\tau_u=\infty$. Its mass path is
\begin{equation}\label{eq:tree-discrete-path}
 y_u^N(s)=y_u+\frac{\lfloor Ns\rfloor}{N}-b_u,
 \qquad b_u\le s<\tau_u,\quad s\le T.
\end{equation}
At a division, include the left limit
$y_u^N(\tau_u-)=y_u+\tau_u-b_u-1/N$ as the parent's endpoint mark.
An undivided path ends at its value at $T$.

A \emph{skeleton} consists of a finite plane tree $\mathbf t$, with birth data $(b_u,y_u)\in[0,T]\times[0,\infty)$ for every cell and a division time $\tau_u\in[b_u,T]$ for every internal cell. Write $\mathbf t^\circ$ for the set of internal vertices. We require $b_\varnothing=0$ and $b_{ui}=\tau_u$, and set $\tau_u=\infty$ at leaves. Let $\mathbb S_T$ be the space of such skeletons, with distance one between different plane trees and, on a common tree,
\begin{equation*}
 d_{\mathbb S}(\mathbf s,\mathbf s')=
 1\wedge\left\{\max_u(|b_u-b'_u|+|y_u-y'_u|)
                  +\max_{u\in\mathbf t^\circ}|\tau_u-\tau'_u|\right\}.
\end{equation*}
Empty maxima are zero. We denote the discrete skeleton by $\mathbf S_T^N$. Convergence of ordered genealogies with division times and mass paths means convergence in $\mathbb S_T$, with the paths compared after linear identification of their lifetimes and with the endpoint convention above.

\paragraph{The mass process.}
Finite counting measures carry the weak topology on $[0,\infty)$, including the atom at zero. One compatible metric is $d_{\mathcal N}(\nu,\nu')=1$ when their total masses differ, and otherwise
\begin{equation*}
 d_{\mathcal N}(\nu,\nu')=1\wedge\max_{i\le z}|y_{(i)}-y'_{(i)}|,
 \qquad \nu=\sum_{i=1}^z\delta_{y_i},\quad \nu'=\sum_{i=1}^z\delta_{y'_i},
\end{equation*}
where atoms are sorted. Path space has the usual $J_1$ topology. For a skeleton, its continuous-growth process is
\begin{equation*}
 \mu[\mathbf s](s)=\sum_{u:\,b_u\le s<\tau_u}\delta_{y_u+s-b_u}.
\end{equation*}
For a discrete skeleton, replacing $s$ by $\lfloor Ns\rfloor/N$ in the atom locations gives $\mu_N[\mathbf s]$; its birth times are on the grid, so all these atoms are nonnegative.

\paragraph{Chronological trees and incident marks.}
Given a finite plane tree $\mathbf t$ and end heights $e_u$, put $\underline e_\varnothing=0$ and $\underline e_{ui}=e_u$, and suppose $\underline e_u\le e_u$. The chronological tree $\mathcal C(\mathbf t,e)$ is obtained by gluing the segments $[\underline e_u,e_u]$, attaching each daughter at the upper endpoint of its parent. Its root is at height zero. For representatives $(u,s)$ and $(v,r)$, its distance is
\begin{equation}\label{eq:tree-chrono-metric}
 d((u,s),(v,r))=s+r-2\,\operatorname{ht}((u,s)\wedge(v,r)),
\end{equation}
where the last term is the height of their last common ancestor.

For data $(b_u,y_u)$ satisfying
\begin{equation}\label{eq:tree-mark-domain}
 y_u+\underline e_u-b_u\ge0\qquad(u\in\mathbf t),
\end{equation}
define the incident-mass graph
\begin{equation*}
 \mathcal G(\mathbf t,e,b,y)=
 \{((u,s),y_u+s-b_u):u\in\mathbf t,\ \underline e_u\le s\le e_u\}.
\end{equation*}
It includes the root mark and all one-sided marks at a branch point. Condition~\eqref{eq:tree-mark-domain} ensures that the graph lies in $\mathcal C(\mathbf t,e)\times\R_+$.

The discrete real tree $\mathcal T^N$ has edges of length $1/N$. On an edge $v\to w$, the mark at height $s$ is $X(w)/N-(|w|/N-s)$; the incoming mark $X(v)/N$ is retained at every vertex. Write $\mathcal G_N$ for this graph. The truncation $\mathcal T^N_{\le T}$ contains the edges whose endpoints have depth at most $j_T$, and $\mathcal G_N^{\le T}$ contains their marks and the root mark. For its skeleton the physical end heights are
\begin{equation}\label{eq:tree-discrete-ends}
 e_u^N=\tau_u-1/N\quad(u\in\mathbf t^\circ),\qquad
 e_u^N=j_T/N\quad(u\notin\mathbf t^\circ).
\end{equation}
Thus the branching height is one grid step before the division time. The initial segment of a daughter runs from the branching height to its birth height.

For a locally finite limiting cell system, use $e_u=\tau_u$ at divided cells and $e_u=T$ at leaves to define $\mathcal T_{\le T}$ and $\mathcal G_{\le T}$. Set
\begin{equation*}
 \mathcal T^\circ=\bigcup_{T<h}\mathcal T_{\le T},\qquad
 \mathcal G^\circ=\bigcup_{T<h}\mathcal G_{\le T},
\end{equation*}
let $\bar{\mathcal T}$ be the metric completion of $\mathcal T^\circ$, and let $\mathcal G$ be the closure of $\mathcal G^\circ$ in $\bar{\mathcal T}\times\R_+$. Compactness and the terminal marks will be established below.

For compact rooted trees carrying nonempty compact incident graphs, define the decorated distance by isometric embeddings in a common metric space $E$:
\begin{equation}\label{eq:tree-decorated-distance}
 d_{\rm dec}(\mathbf A,\mathbf A')=
 \inf_E\max\left\{d_E(\rho,\rho'),\,
 d_H^E(\mathcal T,\mathcal T'),\,
 d_H^{E\times\R_+}(\mathcal G,\mathcal G')\right\}.
\end{equation}
The product metric is $d_E(a,b)+|y-z|$. Trees are identified by root-preserving isometries carrying one graph onto the other. Dropping the graph term gives the rooted Gromov--Hausdorff distance $d_{GH}$.

\begin{lemma}[Reconstruction and comparison]\label{lem:tree-skeleton}\label{lem:tree-chrono}\label{lem:tree-compare}
The space $\mathbb S_T$ is Polish, and $\mathbf s\mapsto\mu[\mathbf s]$ is Borel. The discrete skeleton reconstructs the mass process on $[0,T]$ and the pair $(\mathcal T^N_{\le T},\mathcal G_N^{\le T})$ through~\eqref{eq:tree-discrete-path} and~\eqref{eq:tree-discrete-ends}.

For two chronological trees with the same plane tree, suppose $\max_u|e_u-e'_u|\le\epsilon$ and $\max_u|(y_u-b_u)-(y'_u-b'_u)|\le\epsilon'$, and assume~\eqref{eq:tree-mark-domain} for both sets of data. Then
\begin{equation}\label{eq:tree-comparison}
 d_{GH}\le2\epsilon,\qquad d_{\rm dec}\le3\epsilon+\epsilon'.
\end{equation}
The distance $d_{\rm dec}$ is a metric on the corresponding isometry classes.
\end{lemma}

\begin{proof}
For a fixed plane tree, skeletons form a closed subset of a finite-dimensional coordinate space. There are countably many plane trees. The process map is continuous on each Borel piece specified by the relative order of its finitely many birth and division times, including ties with each other and with $0,T$: align these times linearly. This proves the assertions about $\mathbb S_T$ and measurability.

A positive parent of mass $k$ has positive children of total mass $k+1$. Thus every red vertex has a red child until height $H_N$, and a unary step increases the mass by one. The unary chains partition the red vertices, proving reconstruction of the process. In the real tree, the edge from a branching parent to a daughter is the initial segment of the daughter's chronological edge. This gives~\eqref{eq:tree-discrete-ends} and the affine marks above. At its lower endpoint a daughter has mark $(X(w)-1)/N\ge0$, so~\eqref{eq:tree-mark-domain} holds. The discrete and continuous-growth paths on the same skeleton differ by at most $1/N$, including the parent endpoint values.

For~\eqref{eq:tree-comparison}, pair points with the same cell label and heights differing by at most $\epsilon$. Clamping a height to the other segment supplies a partner for every point. Last-common-ancestor heights differ by at most $\epsilon$, so~\eqref{eq:tree-chrono-metric} gives distortion at most $4\epsilon$. The usual correspondence construction for Gromov--Hausdorff distance embeds the trees with paired points at distance at most $2\epsilon$. Paired marks differ by at most $\epsilon+\epsilon'$, which proves both bounds; the case $\epsilon=0$ follows by approximation.

Gluing the ambient spaces along the middle tree proves the triangle inequality for $d_{\rm dec}$. If the distance is zero, take approximate embeddings with all three errors tending to zero. Their induced correspondences have a Hausdorff-convergent subsequence in the product of the two compact trees; the limit has zero distortion and is the graph of a root-preserving onto isometry. The graph errors, together with compactness of the two incident graphs, show that this isometry also matches their marks. Thus $d_{\rm dec}$ separates isometry classes.
\end{proof}

\subsection{The local-limit transfer}\label{sec:tree-transfer}

For binary offspring, the conditional division law and the
unary-chain survival product appear in
Chen, Dagard, Derrida and Shi~\cite[equations~(64)--(65)]{CDDS2020}.
Their continuum lifetime and splitting formulas
\cite[Section~5, equations~(66)--(72)]{CDDS2020} yield the kernel
in~\eqref{eq:tree-general-kernel}. The following theorem establishes
this transfer under the uniform local-limit hypothesis
\eqref{eq:tree-LLT} for every fixed $m$, including root masses that
vanish after rescaling.

\begin{theorem}[Local-limit transfer]\label{thm:tree-transfer}
Fix $m$ and consider a triangular family for~\eqref{eq:model}. Write $w_n^{(N)}(k)=\beta m^k\P(X_n^{(N)}=k)$ and $\zeta_n^{(N)}=\P(X_n^{(N)}=0)$. Fix $h>0$. Suppose $f:(0,h]\times[0,\infty)\to(0,\infty)$ is continuous and, for every $0<\eta<h$ and $0<R<\infty$,
\begin{equation}\label{eq:tree-LLT}
 \sup_{\substack{\eta N\le n\le H_N\\1\le k\le RN}}
 |N^2w_n^{(N)}(k)-f(n/N,k/N)|\longrightarrow0,
 \qquad
 \sup_{\eta N\le n\le H_N}|\zeta_n^{(N)}-1|\longrightarrow0.
\end{equation}
If $k_N$ are positive integers with $k_N/N\to x\ge0$, the red tree conditioned on $X_{H_N}^{(N)}=k_N$ converges on every $[0,T]$, $T<h$, in the process and marked-genealogy topologies of Theorem~\ref{thm:tree}. Limiting cells grow at speed one and divide independently with kernel
\begin{equation}\label{eq:tree-general-kernel}
 \Lambda_s(y,\dd z)=
 \frac{f(h-s,z)f(h-s,y-z)}{2f(h-s,y)}
 \one_{\{0<z<y\}}\dd z.
\end{equation}
Their total division rate is $\ell_s(y)=\Lambda_s(y,(0,y))$, with $\ell_s(0)=0$. The complete unmarked rooted trees converge in Gromov--Hausdorff distribution after compact completion. All conclusions hold under survival conditioning, with $x=0$, if $X_{H_N}^{(N)}/N\to0$ in probability under that conditioning.
\end{theorem}

Write $\vartheta_s(z,y)=f(h-s,z)f(h-s,y-z)/(2f(h-s,y))$ for $0\le z\le y$. For a cell born at $(b,y)$, define
\begin{equation}\label{eq:tree-survival}
 S_{b,y}(t)=\exp\left\{-\int_b^t\ell_r(y+r-b)\dd r\right\},\qquad b\le t<h,
\end{equation}
and set $S_{b,y}(t)=1$ for $t\le b$. At a division time $\tau$, a parent of mass $y'>0$ has first-daughter distribution function
\begin{equation*}
 \mathsf F_{\tau,y'}(z)=\frac1{\ell_\tau(y')}\int_0^{z\wedge y'}\vartheta_\tau(v,y')\dd v,
 \qquad z\ge0.
\end{equation*}
Thus $\Lambda$ is a rate measure; the split distribution is $\Lambda/\ell$.
For a fixed $T<h$, encode the next event by an isolated symbol $\partial$
if there is no division by $T$, and otherwise by $(\tau,z)$, the
division time and first-daughter mass. These are \emph{reduced event
coordinates}: the second mass is $y+\tau-b-z$ for birth data $(b,y)$.

We use the usual recursive construction from independent lifetime
and splitting variables. For the critical cell system, see
Hu, Mallein and Pain~\cite[Theorem~4.5]{HMP2020} and the
Poisson construction of Derrida, Duquesne and
Shi~\cite[Section~2.1]{DDS2024}.

\begin{proposition}[The limiting cell system]\label{prop:tree-construction}\label{lem:tree-limit-kernel}
Starting from a cell of mass $x\ge0$, the lifetime survival functions~\eqref{eq:tree-survival} and split distributions $\mathsf F$ define a unique cell system. It has finitely many cells and divisions on every $[0,T]$, $T<h$, and every mass at time $s$ is at most $x+s$. Almost surely, lifetimes are positive, finite division times are distinct, and no division occurs at a fixed time $T<h$.

Conditionally on the birth data of a generation and the preceding generations, its cells have independent next events with these laws. On compact time and mass ranges, the laws of the reduced event coordinates vary continuously in total variation, including at birth mass zero. The full event data $(\tau,z,y+\tau-b-z)$, with the same no-division symbol, vary continuously in distribution.
\end{proposition}

\begin{proof}
On $\{0\le s\le T,\ 0\le z\le y\le R\}$, continuity and positivity of $f$ give constants $0<a\le A<\infty$ such that
\begin{equation*}
 a\le\vartheta_s(z,y)\le A,\qquad ay\le\ell_s(y)\le Ay.
\end{equation*}
Consequently $1-S_{b,y}$ is continuous and strictly increasing after $b$, even if $y=0$, and $\mathsf F_{\tau,y'}$ is continuous and strictly increasing on $[0,y']$ when $y'>0$.

Take independent uniform variables $(U_u^{(1)},U_u^{(2)},U_u^{(3)},U_u^{(4)})$ for every word $u$ over $\{1,\ldots,m\}$. The second and fourth coordinates will be used for the discrete coupling. A cell born at $(b_u,y_u)$ divides at the inverse of $1-S_{b_u,y_u}$ evaluated at $U_u^{(1)}$, or does not divide before $h$ if this level is not reached. At a division $\tau_u$, put $y'_u=y_u+\tau_u-b_u$ and give its daughters masses $\mathsf F_{\tau_u,y'_u}^{-1}(U_u^{(3)})$ and the remainder. This recursive construction is measurable, and its conditional laws are the prescribed ones because the seed at $u$ is independent of its strict ancestors. Daughter masses are at most the parent mass, so every mass is at most $x+s$.

Let $L_T=\max_{[0,T]\times[0,x+T]}\ell$. For any fixed lineage of $q$ divisions, successive conditional lifetime densities are at most $L_T$. Integrating over their ordered times gives probability at most $L_T^qT^q/q!$ that the lineage is born by $T$. Summing over the $2^q$ binary labels,
\begin{equation}\label{eq:tree-generation-bound}
 \E\#\{u:|u|=q,\ b_u\le T\}\le\frac{(2L_TT)^q}{q!}.
\end{equation}
The expected total number of cells born by $T$ is therefore at most $e^{2L_TT}$. This proves local finiteness, simultaneously for all $T<h$ by a countable exhaustion. Lifetimes are positive, and their conditional laws have densities on $(b,h)$; conditioning on the other seeds excludes coincidences between incomparable cells and division at any fixed $T$. Comparable cells divide in their ancestral order.

For $b\le T$, the reduced event law has an atom $S_{b,y}(T)$ at $\partial$ and density
\begin{equation*}
 S_{b,y}(\tau)\vartheta_\tau(z,y+\tau-b)
 \one_{\{b<\tau\le T,\ 0<z<y+\tau-b\}}
\end{equation*}
in $(\tau,z)$. Its total mass is one. The atom and density depend continuously on $(b,y)$, the latter in $L^1$ by bounded convergence on compact ranges. This proves total-variation continuity in the reduced coordinates. Reconstructing the second mass by the continuous map $y+\tau-b-z$ gives weak continuity of the full event data. Independence of the unused seeds gives the generation property. Induction determines all finite-generation laws, and local finiteness then gives uniqueness of the truncated skeleton.
\end{proof}

\subsection{Proof of the transfer theorem}\label{sec:tree-transfer-proof}

Fix $T<h$, a sequence $k_N/N\to x$, and suppress $N$ in $w_n$, $\zeta_n$ and $X_n$. Constants below may depend on $m,f,h,T,x$. All coefficient estimates are on a fixed compact time interval bounded away from zero and a fixed mass interval containing $[0,x+2T+2]$.

\begin{lemma}[Conditional branching]\label{lem:tree-kernel}\label{lem:tree-stopping}\label{lem:tree-chain}\label{lem:tree-generations}
For a positive parent of mass $k$ whose children have remaining height $n$, the number $J$ of positive children satisfies
\begin{equation}\label{eq:tree-kernel}
 \P(J=r\mid X_{n+1}=k)=
 \frac{\binom mr\zeta_n^{m-r}}{m\beta^{r-1}w_{n+1}(k)}
 \sum_{\substack{i_1+\cdots+i_r=k+1\\i_t\ge1}}\prod_{t=1}^r w_n(i_t).
\end{equation}
Given their masses, the positive-child subtrees in slot order are independent, each with the law of a tree conditioned on its own root mass. This remains true at the frontier of an exploration which reveals no strict descendants of that frontier. In particular it holds for the roots of a generation of cells after the preceding generations have been explored.
\end{lemma}

\begin{proof}
The children are independent copies of $X_n$ before conditioning, and $X_{n+1}=k\ge1$ is exactly the event that their sum is $k+1$. For any prescribed set of $r$ positive slots and positive masses summing to $k+1$, its probability is
\begin{equation*}
 \zeta_n^{m-r}\prod_t\P(X_n=i_t)
 =\frac{\zeta_n^{m-r}}{\beta^rm^{k+1}}\prod_tw_n(i_t).
\end{equation*}
Summing over slots and dividing by $\P(X_{n+1}=k)$ proves~\eqref{eq:tree-kernel}; the positive slots are uniform and independent of the ordered masses.

For the branching assertion, first fix a frontier $\mathcal A$ of incomparable vertices and its root masses $(k_v)$. The leaf arrays below distinct $v\in\mathcal A$ are independent. All masses outside their strict descendants are functions of $(k_v)$ and of the remaining leaves. Hence conditioning on any exterior event and on these root masses factors the descendant arrays into their separately root-conditioned laws. An exploration of unary chains and preceding cell generations reads children only until it reaches the next frontier, so it reveals no strict descendants of that frontier. Condition first on its actual vertex locations and then forget those locations: the product law depends only on the frontier depths and masses. This proves the last assertion and also the multiplicative law for successive unary steps.
\end{proof}

At depth $j<j_T$, put $n=H_N-j-1$ and let $\sigma_j(k)$ be the conditional probability of at least two positive children. Define
\begin{equation*}
 \vartheta_j^N(i,k)=
 \frac{\zeta_n^{m-2}(N^2w_n(i))(N^2w_n(k+1-i))}{2N^2w_{n+1}(k)},
 \qquad
 \Lambda_j^N(k,\dd z)=\frac1N\sum_{i=1}^k\vartheta_j^N(i,k)\delta_{i/N}(\dd z).
\end{equation*}
The measure $\Lambda_j^N$ is $N$ times the binary-division probability measure of the first daughter's rescaled mass.

\begin{lemma}[Uniform division estimates]\label{lem:tree-bounds}\label{lem:tree-riemann}\label{lem:tree-population}
Uniformly for $j<j_T$ and $1\le k\le RN-1$, where $R$ is fixed, there are $a,C>0$ such that, for large $N$,
\begin{gather}
 a k/N^2\le\P(J=2\mid X_{H_N-j}=k)\le Ck/N^2,
 \qquad \P(J\ge3\mid X_{H_N-j}=k)\le Ck^2/N^4,\label{eq:tree-rates}\\
 \P(J\ge3\mid J\ge2,X_{H_N-j}=k)\le C/N.\label{eq:tree-rates-three}
\end{gather}
There is $\epsilon_N\to0$ such that, with $s=j/N$ and $y=k/N$, for every test function bounded by one and with Lipschitz constant at most one,
\begin{equation}\label{eq:tree-riemann-bound}
 \left|\int\phi\dd\Lambda_j^N(k)-\int\phi\dd\Lambda_s(y)\right|\le y\epsilon_N,
 \qquad |N\sigma_j(k)-\ell_s(y)|\le y\epsilon_N.
\end{equation}
The first estimate also holds for tests of both daughter masses, at $(i/N,(k+1-i)/N)$ and $(z,y-z)$. For distribution functions,
\begin{equation}\label{eq:tree-cdf-bound}
 \sup_{z\ge0}|\Lambda_j^N(k,(0,z])-\Lambda_s(y,(0,z])|
 \le y\epsilon_N+C/N.
\end{equation}
Under root conditioning, the discrete population $Z_{N,j}=\#\mathcal R_{N,j}$ satisfies
\begin{equation}\label{eq:tree-population}
 \E Z_{N,j}\le(1+C/N)^j\le e^{CT},\qquad
 \P\bigl(\max_{j\le j_T}Z_{N,j}>L\bigr)\le e^{CT}/L.
\end{equation}
The probability of a division into at least three daughters before $j_T$ is $O(N^{-1})$.
\end{lemma}

\begin{proof}
By~\eqref{eq:tree-LLT}, all $N^2w_n(i)$ on the relevant compact range are bounded above and away from zero. The times $n/N$ and $(n+1)/N$ differ from $h-j/N$ by at most $2/N$, and the second daughter's argument $(k+1-i)/N$ differs from $(k-i)/N$ by $1/N$. Uniform continuity of $f$ therefore gives
\begin{equation*}
 \sup_{j,i,k}|\vartheta_j^N(i,k)-\vartheta_{j/N}(i/N,k/N)|\longrightarrow0,
\end{equation*}
and bounds $\vartheta_j^N$ above and away from zero. Formula~\eqref{eq:tree-kernel} with $r=2$ gives the binary probability $N^{-2}\vartheta_j^N(i,k)$. For $r\ge3$, there are $\binom{k}{r-1}\le k^{r-1}$ positive compositions, and the same formula gives $Ck^{r-1}N^{2-2r}$. Summing over $3\le r\le m$ proves~\eqref{eq:tree-rates}; division by the binary lower bound proves~\eqref{eq:tree-rates-three}.

Partition $(0,y]$ into the $k$ intervals $((i-1)/N,i/N]$. The coefficient error and uniform continuity of $\vartheta$ give an error $o(1)/N$ on each interval. For Lipschitz tests, the two daughter vectors $(i/N,(k+1-i)/N)$ and $(z,y-z)$ are at sum-distance $1/N$ on that interval. Summing the errors gives $y\epsilon_N$. For an indicator $(0,z]$, only the interval containing $z$ adds an error $C/N$, proving~\eqref{eq:tree-cdf-bound}. Taking $\phi=1$ and adding $N\P(J\ge3\mid k)\le Cy^2/N$ proves the second assertion of~\eqref{eq:tree-riemann-bound}, after enlarging $\epsilon_N$.

Every descendant at depth $j$ has mass at most $k_N+j$, by the parent-child inequality $X(w)\le X(v)+1$. Conditional branching and~\eqref{eq:tree-rates} therefore give $\E[Z_{N,j+1}\mid\mathcal F_j]\le(1+C/N)Z_{N,j}$, where $\mathcal F_j$ records masses down to depth $j$. The population is nondecreasing, so iteration and Markov's inequality prove~\eqref{eq:tree-population}. Summing the $O(N^{-2})$ probability of three daughters over the expected $O(N)$ visited vertices gives the last assertion.
\end{proof}

The factor $y$ in~\eqref{eq:tree-riemann-bound} retains control when $k$ is microscopic. The distribution-function estimate is only absolute; we shall normalize it at division times, where the limiting parent mass is positive.

For a cell born at depth $j_0$ with mass $k_0$, its probability of remaining unary through depth $j-1$ is
\begin{equation*}
 S_{j_0,k_0}^N(j)=\prod_{i=j_0}^{j-1}
       (1-\sigma_i(k_0+i-j_0)),\qquad j_0\le j\le j_T.
\end{equation*}

\begin{lemma}[Survival along a chain]\label{lem:tree-survival}
Uniformly over birth data whose unary paths stay in a fixed bounded mass range,
\begin{equation*}
 S_{j_0,k_0}^N(j)-S_{j_0/N,k_0/N}(j/N)\longrightarrow0,
 \qquad j_0\le j\le j_T.
\end{equation*}
\end{lemma}

\begin{proof}
By~\eqref{eq:tree-riemann-bound}, $\sigma_i(k_0+i-j_0)$ differs from $N^{-1}\ell_{i/N}(k_0/N+(i-j_0)/N)$ by $o(N^{-1})$, uniformly. Also $\sigma_i\le C/N$, so replacing the logarithm of the product by minus the sum costs $O(N^{-1})$. The sum is a Riemann sum for the exponent of~\eqref{eq:tree-survival}, uniformly by continuity of $\ell$ on the compact range.
\end{proof}

\begin{proposition}[Coupling of the truncated genealogies]\label{prop:tree-coupling}\label{lem:tree-next-event}\label{lem:tree-discrete-law}
There are copies $\tilde{\mathbf S}_T^N$ of the root-conditioned discrete skeletons and a limiting skeleton $\mathbf S_T$ such that, almost surely, their plane trees agree for all large $N$ and
\begin{equation}\label{eq:tree-coupling-error}
 \Delta_N:=\max_u(|b_u^N-b_u|+|y_u^N-y_u|)
       +\max_{u\in\mathbf t^\circ}|\tau_u^N-\tau_u|\longrightarrow0.
\end{equation}
\end{proposition}

\begin{proof}
\emph{The coupled construction.}
Use the uniforms of Proposition~\ref{prop:tree-construction}. A discrete cell born at $(j_0,k_0)$ remains undivided by $T$ if $U_u^{(1)}\ge1-S_{j_0,k_0}^N(j_T)$. Otherwise choose its branching depth $\hat j$ by
\begin{equation*}
 1-S_{j_0,k_0}^N(\hat j)\le U_u^{(1)}
       <1-S_{j_0,k_0}^N(\hat j+1),
\end{equation*}
and put $\hat k=k_0+\hat j-j_0$. Use $U_u^{(2)}$ to choose the binary branch with probability $\P(J=2\mid J\ge2,X_{H_N-\hat j}=\hat k)$. On this branch, use $U_u^{(3)}$ to sample the first mass from weights $\vartheta_{\hat j}^N(i,\hat k)$, the second mass being $\hat k+1-i$. On the complementary branch, $U_u^{(4)}$ samples the conditional law with at least three daughters. All daughters are born at depth $\hat j+1$. Lemma~\ref{lem:tree-kernel} shows, by induction over generations, that this construction has the required discrete law. Each finite-$N$ construction stops after at most $j_T$ generations.

\emph{Convergence of one event.}
Suppose $j_0/N\to b$ and $k_0/N\to y$. Lemma~\ref{lem:tree-survival} and continuity of $S$ imply uniform convergence of the lifetime distribution functions on $[0,T]$. Outside the null event $U_u^{(1)}=1-S_{b,y}(T)$, an undivided limiting cell is eventually undivided discretely. If the limit divides at $\tau<T$, strict increase of $1-S_{b,y}$ gives $(\hat j+1)/N\to\tau$. Its parent mass converges to $y'=y+\tau-b>0$. By~\eqref{eq:tree-rates-three}, the binary branch is eventually selected, since the fixed seed $U_u^{(2)}$ is less than one. By~\eqref{eq:tree-cdf-bound}, the distribution functions of the normalized binary split converge uniformly to $\mathsf F_{\tau,y'}$: their denominators converge to $\ell_\tau(y')>0$. Strict increase of this limiting distribution function gives convergence of the two daughter masses using the common seed $U_u^{(3)}$. This normalization is used only at the positive mass $y'$, not at a microscopic birth mass.

\emph{The whole skeleton.}
Almost surely the limiting skeleton has finitely many cells, no division at $T$, and all its relevant seeds avoid the preceding null events. Induct over its generations. Matching birth data and the one-event argument give matching division status and convergent daughter data in the next generation. After the last limiting generation, all its undivided cells are also eventually undivided discretely, so there are no extra discrete cells. This proves eventual equality of the plane trees and~\eqref{eq:tree-coupling-error}. Sampling the full discrete red array conditionally on its skeleton extends the coupling to complete discrete trees; this conditional law exists because the array has countable range.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tree-transfer}]
The conditioning is well defined for all sufficiently large $N$ by~\eqref{eq:tree-LLT} and positivity of $f$.

\emph{Finite truncations.}
The coupling proves skeleton convergence. For each edge, linear identification of its lifetimes bounds the difference of its mass paths by the birth-mass error, the lifetime error and $1/N$, including the parent endpoint values. This proves the marked-genealogy conclusion.

For the process convergence, align the finitely many limiting division times with their discrete counterparts by an increasing piecewise-linear homeomorphism of $[0,T]$. They are distinct and avoid the endpoints, so their order eventually agrees. The time displacement is at most $\Delta_N$, and the alive labels match. Their masses then differ by at most $3\Delta_N+1/N$. Hence the $J_1$ distance tends to zero. When $T=0$ the assertion is simply $\delta_{k_N/N}\to\delta_x$, with the atom at zero retained.

\emph{Complete unmarked trees.}
Each limiting truncation is a finite tree. Every point above height $T$ is within $h-T$ of its ancestor at height $T$; thus the completion is totally bounded and compact. Points added by completion have height $h$, since a Cauchy sequence staying below a fixed $T<h$ converges in that finite tree. Moreover,
\begin{equation*}
 d_{GH}(\bar{\mathcal T},\mathcal T_{\le T})\le h-T,
 \qquad d_{GH}(\mathcal T^N,\mathcal T^N_{\le T})\le h-T+1/N.
\end{equation*}
On the coupled skeletons, the end heights differ by at most $\Delta_N+1/N$, owing to~\eqref{eq:tree-discrete-ends}. Lemma~\ref{lem:tree-compare} therefore gives
\begin{equation*}
 d_{GH}(\tilde{\mathcal T}^N,\bar{\mathcal T})
 \le2(h-T)+2\Delta_N+3/N
\end{equation*}
when the plane trees match. First let $N\to\infty$, then $T\uparrow h$. The usual coupling criterion, or the closed-set form of the Portmanteau theorem, proves convergence in distribution. The finite trees are measurable functions of their skeletons, and their completions are metric limits along a countable sequence of truncations, so these are random compact trees.

\emph{Survival conditioning.}
Let $\varphi$ be bounded and continuous on any of the asserted state spaces, and let $a=\E\varphi(\mathbf A^0)$ for the limit started from zero. The conclusions just proved for every deterministic sequence $k_N/N\to0$ imply that, for each $\epsilon>0$, there are $\delta>0$ and $N_0$ such that
\begin{equation*}
 \sup_{1\le k\le\delta N}|\E[\varphi(\mathbf A_N)\mid X_{H_N}=k]-a|\le\epsilon
 \qquad(N\ge N_0).
\end{equation*}
Otherwise a sequence of violating masses with $k_N/N\to0$ would contradict deterministic-root convergence. The conditioning events in this range have positive probability for large $N$ by~\eqref{eq:tree-LLT}. Mixing over the root mass bounds the survival-conditioned error by
\begin{equation*}
 \epsilon+2\|\varphi\|_\infty\P(X_{H_N}>\delta N\mid X_{H_N}>0),
\end{equation*}
which tends to $\epsilon$. The same argument applies to the decorated trees once we prove convergence for deterministic root masses.
\end{proof}

\subsection{The Derrida--Retaux cell system}\label{sec:tree-window}

\begin{lemma}[Behaviour at time $h$]\label{lem:tree-terminal-behaviour}
For $f(t,y)=f_c(t+a,y)$ with $a\ge0$ and $a+h<T_c$, the division kernel is uniform:
\begin{equation*}
 \Lambda_s(y,\dd z)=\frac2{u_c(a+h-s)^2}\one_{\{0<z<y\}}\dd z.
\end{equation*}
If $a=0$, every cell divides before $h$ almost surely and the population tends to infinity as $s\uparrow h$. This need not hold for a general transfer profile: under~\eqref{eq:hyp}, the triangular family $X_0^{(N)}\overset d=X_{\lfloor aN\rfloor}(p_c)$, $a>0$, satisfies~\eqref{eq:tree-LLT} with $f(t,y)=f_0(t+a,y)$, and its limiting system has only finitely many cells born before $h$.
\end{lemma}

\begin{proof}
The exponential factors in~\eqref{eq:tree-general-kernel} cancel, and the amplitude of~\eqref{eq:profile-family} gives the stated kernel. When $a=0$, $u_c(t)\sim t$ at zero. A cell born at $b<h$ has, while undivided, mass at least $r-b$ at time $r$, and
\begin{equation*}
 \int_b^h\frac{2(y+r-b)}{u_c(h-r)^2}\dd r=\infty.
\end{equation*}
It therefore divides before $h$ almost surely. This holds for every label, while only finitely many divisions occur before each $T<h$; hence the population tends to infinity.

For the shifted critical family, $X_n^{(N)}\overset d=X_{n+\lfloor aN\rfloor}(p_c)$, so Theorem~\ref{thm:window}, with the time shift and its $O(N^{-1})$ rounding error, gives~\eqref{eq:tree-LLT}. Its division rate is at most $2(x+h)/a^2$ throughout $[0,h)$. The generation bound~\eqref{eq:tree-generation-bound} then applies up to $h$ and gives a finite expected number of cells.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tree}\textup{(i)--(ii)}]
Theorem~\ref{thm:window} supplies~\eqref{eq:tree-LLT} with $f=f_c$: uniform continuity absorbs the shifts between $k/N$ and $(k-1)/N$, and the survival estimate gives $1-\zeta_n=O(N^{-2})$ on every compact time interval. Lemma~\ref{lem:tree-terminal-behaviour} with $a=0$ identifies the limiting rate as $2y/u_c(h-s)^2$ and the split as uniform, so the limit is $\mu^{c,h,x}$. Moreover,
\begin{equation*}
 \E[X_{H_N}\mid X_{H_N}>0]
 =\frac{N^2\E X_{H_N}}{N^2\P(X_{H_N}>0)}\longrightarrow\frac m\beta.
\end{equation*}
Markov's inequality gives $X_{H_N}/N\to0$ under survival conditioning. The transfer theorem proves \textup{(i)--(ii)} and the unmarked convergence in \textup{(iii)}.
\end{proof}

At $c=0$ and $h=1$, the limiting first-division law is that of
Hu, Mallein and Pain~\cite[equation~(4.9) and Remark~4.6]{HMP2020};
Derrida, Duquesne and Shi~\cite[Proposition~2.6(i)]{DDS2024} also
identify its joint law with the daughter masses.

\subsection{Completion and incident mass marks}\label{sec:tree-completion}

We now take $f=f_c$ and $0<h<T_c$. Write $M(s)$ for the largest
limiting mass and $M_N(s)$ for the largest rescaled discrete mass,
extending the latter to $s=H_N/N$. To control both increases and
decreases of the marks near height $h$, we use the vanishing of
$M(s)$ at the terminal time. For $c=0$, this is already a consequence
of the sharper maximum theorem of Derrida, Duquesne and
Shi~\cite[Theorem~3.14 and equation~(1.6)]{DDS2024}.
The following direct proof applies throughout the signed critical
window.

\begin{proposition}[The largest mass vanishes at time $h$]\label{prop:tree-max}
For $x\ge0$, almost surely $M(s)\to0$ as $s\uparrow h$.
\end{proposition}

\begin{proof}
Fix $t_0\in(0,h)$. Divide the masses present at $t_0$ along later divisions in the same proportions as the actual masses, but without subsequent growth. These old masses $o_u$ have conserved sum $O>0$. For a cell alive at $s\ge t_0$, induction along its lineage gives $0\le y_u(s)-o_u\le s-t_0$. Thus, with $Q(s)=\sum_{u\text{ alive at }s}o_u^2$,
\begin{equation}\label{eq:tree-max-Q}
 M(s)\le\sqrt{Q(s)}+s-t_0.
\end{equation}

Use the clock $\theta(s)=\int_{t_0}^s2u_c(h-r)^{-2}\dd r$, which tends to infinity as $s\uparrow h$. In this clock, a cell of actual mass $y$ divides at rate $y$. A uniform split of an old mass $o$ decreases its square by $2U(1-U)o^2$, of mean $o^2/3$. The compensator identity therefore gives, with $v(\theta)=\E Q(s(\theta))$,
\begin{equation}\label{eq:tree-max-compensator}
 v'(\theta)=-\frac13\E\sum_u y_uo_u^2
 \le-\frac13\E\frac{Q^2}{O}
 \le-\frac{v(\theta)^2}{3\E O}
 \quad\text{for almost every }\theta.
\end{equation}
Here $Q^2\le O\sum_uo_u^3$ and $y_u\ge o_u$ give the first inequality, and Cauchy--Schwarz gives the second. The identity is justified by local finiteness and an integrable drift bound: $y_u\le x+h$, $Q(s)\le Q(t_0)\le(x+t_0)O$, and $\E O\le(x+t_0)e^{2L_{t_0}t_0}<\infty$ by~\eqref{eq:tree-generation-bound}. Hence $v$ is locally absolutely continuous.

Integrating~\eqref{eq:tree-max-compensator} yields $v(\theta)\le(v(0)^{-1}+\theta/(3\E O))^{-1}\to0$. Since $Q$ is nonincreasing, $Q(s)\to0$ almost surely. Equation~\eqref{eq:tree-max-Q} gives $\limsup_{s\uparrow h}M(s)\le h-t_0$; take a countable sequence $t_0\uparrow h$.
\end{proof}

\begin{lemma}[Terminal graphs and truncation]\label{lem:tree-graph}\label{lem:tree-truncation}\label{lem:tree-terminal-marks}
Almost surely, $\mathcal G$ is compact, agrees with $\mathcal G^\circ$ below height $h$, and has fibre $\{0\}$ over every point added by completion. For every $T<h$,
\begin{gather}
 d_{\rm dec}((\bar{\mathcal T},\mathcal G),(\mathcal T_{\le T},\mathcal G_{\le T}))
 \le M(T)+2(h-T),\label{eq:tree-mark-truncation}\\
 d_{\rm dec}((\mathcal T^N,\mathcal G_N),(\mathcal T^N_{\le T},\mathcal G_N^{\le T}))
 \le M_N(T)+2(h-T)+2/N,\label{eq:tree-discrete-mark-truncation}
\end{gather}
where roots are suppressed from the notation and $j_T<H_N$ in the discrete bound.
Under either conditioning of Theorem~\ref{thm:tree}, for every $\delta>0$,
\begin{equation}\label{eq:tree-terminal-marks}
 \lim_{T\uparrow h}\limsup_N
 \P\left(\sup_{T\le s\le H_N/N}M_N(s)>\delta\right)=0.
\end{equation}
\end{lemma}

\begin{proof}
All marks lie in $[0,x+h]$, and $\bar{\mathcal T}$ is compact by the transfer theorem's proof. Thus $\mathcal G$ is compact. Below any $T<h$ it is a finite union of closed affine edge graphs, including their incident endpoints, so taking the closure adds no interior mark. At height $s<h$, every mark is bounded by $\max\{M(s),M(s-)\}$. Both terms tend to zero as $s\uparrow h$ by Proposition~\ref{prop:tree-max}. Every added tree point has height $h$ and is approached by marked interior points, which proves the assertion about its fibre.

Embed the limiting truncation in the full tree. A marked point above $T$ has an ancestor at height $T$ carrying the mark $a$ of its lineage just after any division at $T$; this mark belongs to $\mathcal G_{\le T}$ and is at most $M(T)$. Along a lineage the mass grows at speed one and decreases at divisions. A descendant mark $z$ at height $s$ therefore satisfies $0\le z\le a+s-T$, so $|z-a|\le\max\{a,s-T\}$. Adding the spatial distance $s-T$ proves~\eqref{eq:tree-mark-truncation}, first on $\mathcal G^\circ$ and then on its closure.

Discretely, use the ancestor at depth $j_T$ with incoming mark $a\le M_N(T)$. The parent-child bound gives the same mark inequality with elapsed height at most $(H_N-j_T)/N\le h-T+1/N$. The edge marks are nonnegative, and their ancestor's incoming mark belongs to $\mathcal G_N^{\le T}$. Adding the spatial and mark bounds proves~\eqref{eq:tree-discrete-mark-truncation}.

The same ancestor bound gives $\sup_{s\ge T}M_N(s)\le M_N(T)+h-T+1/N$. At a fixed $T<h$, the mass-process convergence under either conditioning implies $M_N(T)\Rightarrow M(T)$, since evaluation at the terminal time of a $J_1$ interval and the largest-atom map are continuous. Portmanteau and $M(T)\to0$ prove~\eqref{eq:tree-terminal-marks}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tree}\textup{(iii)}]
Fix $T<h$ and extend the coupling of Proposition~\ref{prop:tree-coupling} to the complete discrete tree. When the plane trees agree, Lemma~\ref{lem:tree-compare} and~\eqref{eq:tree-discrete-ends} give
\begin{equation*}
 d_{\rm dec}((\tilde{\mathcal T}^N_{\le T},\tilde{\mathcal G}_N^{\le T}),
             (\mathcal T_{\le T},\mathcal G_{\le T}))
 \le4\Delta_N+3/N.
\end{equation*}
The cells alive at $T$ correspond, with mass error at most $\Delta_N+1/N$, so $|\tilde M_N(T)-M(T)|\le\Delta_N+1/N$. Combining with the truncation bounds,
\begin{equation*}
 d_{\rm dec}((\tilde{\mathcal T}^N,\tilde{\mathcal G}_N),(\bar{\mathcal T},\mathcal G))
 \le2M(T)+4(h-T)+5\Delta_N+6/N.
\end{equation*}
For each fixed $T$, almost surely the underlying plane trees eventually agree and $\Delta_N\to0$. Proposition~\ref{prop:tree-max} then allows $T\uparrow h$, so the coupling criterion gives convergence in distribution for a deterministic root sequence.

These decorated objects are random elements for~\eqref{eq:tree-decorated-distance}: finite marked trees are continuous functions of their skeletons on each fixed plane tree by~\eqref{eq:tree-comparison}, with separable images. The full limiting object is their almost sure metric limit along a countable sequence $T\uparrow h$, in the closure of the union of these images. The discrete full trees have countable ranges. Thus all the laws along the chosen sequence are carried by a common separable metric subspace. Finally the mixing argument at the end of the transfer theorem's proof, with the root estimate already established in the critical window, gives survival conditioning.
\end{proof}

These chronological trees carry mass marks, but no measure on their leaves. The Brownian-tree representation of Duquesne and Shi~\cite[Theorem~1.6]{DS2026} concerns the same critical cell system; it does not identify the chronological metric with the Brownian-tree metric.

For $c=0$ and $h=1$, the notes~\cite[H38]{DRNotes} report the same
limiting genealogy for the red tree and for the \emph{open tree},
under either conditioning in Theorem~\ref{thm:tree}.
The open tree is the union of paths from leaves to the root along
which the children of each internal vertex have total mass at least
one. Equality allows a vertex of mass zero on such a path.
For both trees the notes report convergence of the mass paths up to
each height $T<1$ and rooted Gromov--Hausdorff convergence of the
complete trees. For the open tree of height $n$ with distances
divided by $n$, they also report rooted Gromov--Hausdorff--Prokhorov
convergence with the measure assigning mass $n^{-2}$ to each open
leaf~\cite[H42]{DRNotes}.


\begin{thebibliography}{10}

\bibitem{AHM2025}
Gerold Alsmeyer, Yueyun Hu, and Bastien Mallein.
\newblock The {Derrida--Retaux} model on a geometric {Galton--Watson} tree,
  2025.
\newblock \href{https://arxiv.org/abs/2502.02991v2}{arXiv:2502.02991v2}, 9
  April 2026.

\bibitem{Bertoin2017}
Jean Bertoin.
\newblock Markovian growth-fragmentation processes.
\newblock {\em Bernoulli}, 23(2):1082--1101, 2017.

\bibitem{Chen2026}
Xinxing Chen.
\newblock Infinite differentiability of the free energy for a {Derrida--Retaux}
  system.
\newblock {\em Acta Mathematica Sinica, English Series}, 42:1457--1480, 2026.

\bibitem{CDDHLS2021}
Xinxing Chen, Victor Dagard, Bernard Derrida, Yueyun Hu, Mikhail Lifshits, and
  Zhan Shi.
\newblock The {Derrida--Retaux} conjecture on recursive models.
\newblock {\em The Annals of Probability}, 49(2):637--670, 2021.

\bibitem{CDDS2020}
Xinxing Chen, Victor Dagard, Bernard Derrida, and Zhan Shi.
\newblock The critical behaviors and the scaling functions of a coalescence
  equation.
\newblock {\em Journal of Physics A: Mathematical and Theoretical},
  53(19):195202, 2020.

\bibitem{CDHLS2019}
Xinxing Chen, Bernard Derrida, Yueyun Hu, Mikhail Lifshits, and Zhan Shi.
\newblock A max-type recursive model: some properties and open questions.
\newblock In Vladas Sidoravicius, editor, {\em Sojourns in Probability Theory
  and Statistical Physics---III: Interacting Particle Systems and Random Walks,
  A Festschrift for {Charles M. Newman}}, volume 300 of {\em Springer
  Proceedings in Mathematics \& Statistics}, pages 166--186. Springer,
  Singapore, 2019.

\bibitem{CHS2022}
Xinxing Chen, Yueyun Hu, and Zhan Shi.
\newblock The sustainability probability for the critical {Derrida--Retaux}
  model.
\newblock {\em Probability Theory and Related Fields}, 182:641--684, 2022.

\bibitem{CHS2024}
Xinxing Chen, Yueyun Hu, and Zhan Shi.
\newblock The dual {Derrida--Retaux} conjecture.
\newblock {\em Stochastic Processes and their Applications}, 171:104332, 2024.

\bibitem{CS2021}
Xinxing Chen and Zhan Shi.
\newblock The stable {Derrida--Retaux} system at criticality.
\newblock In {\em In and Out of Equilibrium 3: Celebrating {Vladas
  Sidoravicius}}, volume~77 of {\em Progress in Probability}, pages 239--264.
  Birkh\"auser, 2021.

\bibitem{CEGM1984}
Pierre Collet, Jean-Pierre Eckmann, Vladimir Glaser, and Andr{\'e} Martin.
\newblock Study of the iterations of a mapping associated to a spin glass
  model.
\newblock {\em Communications in Mathematical Physics}, 94:353--370, 1984.

\bibitem{deBranges1961}
Louis de~Branges.
\newblock Some {Hilbert} spaces of entire functions. {II}.
\newblock {\em Transactions of the American Mathematical Society},
  99(1):118--152, 1961.

\bibitem{deBranges1968}
Louis de~Branges.
\newblock {\em Hilbert Spaces of Entire Functions}.
\newblock Prentice-Hall Series in Modern Analysis. Prentice-Hall, Englewood
  Cliffs, NJ, 1968.

\bibitem{DZ2010}
Amir Dembo and Ofer Zeitouni.
\newblock {\em Large Deviations Techniques and Applications}, volume~38 of {\em
  Stochastic Modelling and Applied Probability}.
\newblock Springer, Berlin, Heidelberg, second edition, 2010.
\newblock Corrected printing of the 1998 edition.

\bibitem{DHV1992}
B.~Derrida, V.~Hakim, and J.~Vannimenus.
\newblock Effect of disorder on two-dimensional wetting.
\newblock {\em Journal of Statistical Physics}, 66(5--6):1189--1213, 1992.

\bibitem{DDS2024}
Bernard Derrida, Thomas Duquesne, and Zhan Shi.
\newblock The critical tree of a renormalization model as a
  growth-fragmentation process.
\newblock {\em Annales de l'Institut Henri Poincar\'e, Probabilit\'es et
  Statistiques}, 60(3):1985--2024, 2024.
\newblock Numbered citations refer to the
  \href{https://perso.lpsm.paris/~tduquesne/Documents/Derrida_Duquesne_Shi_revised_02_I_2023.pdf}{revised
  manuscript}.

\bibitem{DR2014}
Bernard Derrida and Martin Retaux.
\newblock The depinning transition in presence of disorder: a toy model.
\newblock {\em Journal of Statistical Physics}, 156:268--290, 2014.

\bibitem{DS2020}
Bernard Derrida and Zhan Shi.
\newblock Results and conjectures on a toy model of depinning.
\newblock {\em Moscow Mathematical Journal}, 20(4):695--709, 2020.

\bibitem{DS2026}
Thomas Duquesne and Zhan Shi.
\newblock The continuous {Derrida--Retaux} branching process in the {Brownian
  CRT}, 2026.
\newblock \href{https://arxiv.org/abs/2609.11435v1}{arXiv:2609.11435v1},
  September 2026.

\bibitem{HMP2020}
Yueyun Hu, Bastien Mallein, and Michel Pain.
\newblock An exactly solvable continuous-time {Derrida--Retaux} model.
\newblock {\em Communications in Mathematical Physics}, 375:605--651, 2020.

\bibitem{HS2018}
Yueyun Hu and Zhan Shi.
\newblock The free energy in the {Derrida--Retaux} recursive model.
\newblock {\em Journal of Statistical Physics}, 172:718--741, 2018.

\bibitem{KL2024}
A.~A. Kotova and A.~S. Lotnikov.
\newblock Criticality conditions in the {Derrida--Retaux} model with a random
  number of terms.
\newblock {\em Zapiski Nauchnykh Seminarov POMI}, 535:141--149, 2024.
\newblock In Russian.

\bibitem{LZScaling2024}
Zenghu Li and Run Zhang.
\newblock {Derrida--Retaux} type models and related scaling limit theorems,
  2024.
\newblock \href{https://arxiv.org/abs/2411.12189v2}{arXiv:2411.12189v2}, 21
  November 2024.

\bibitem{LZ2025Discrete}
Zenghu Li and Run Zhang.
\newblock Asymptotic behavior of the generalized {Derrida--Retaux} recursive
  model.
\newblock {\em Journal of Statistical Physics}, 192:98, 2025.

\bibitem{TC2001}
Lei-Han Tang and Hugues Chat{\'e}.
\newblock Rare-event induced binding transition of heteropolymers.
\newblock {\em Physical Review Letters}, 86(5):830--833, 2001.

\bibitem{ShmaloNonuniversal}
Yitzchak Shmalo.
\newblock Critical {Derrida--Retaux} recursions with nonuniversal survival
  probabilities.
\newblock
  \href{https://github.com/yspennstate/derrida-retaux-survival-constant/blob/5807279deddd1157ec009de5f89de7dbf2c9dcf5/paper/main.pdf}{Preprint},
  November 2026.

\bibitem{ShmaloMoments}
Yitzchak Shmalo.
\newblock Survival and moments in critical {Derrida--Retaux} recursions.
\newblock
  \href{https://github.com/yspennstate/derrida-retaux-moment-conjecture/blob/75c8d8e0567dc7c8a25989880c5e3b4847fa11f8/main.pdf}{Preprint},
  November 2026.

\bibitem{ShmaloHeavy}
Yitzchak Shmalo.
\newblock The survival probability of a heavy-tailed critical {Derrida--Retaux}
  system.
\newblock
  \href{https://github.com/yspennstate/derrida-retaux-critical-survival/blob/97411ebb1db38c794668b159ec1d5078aec76dc1/paper/main.pdf}{Preprint},
  5 November 2026.

\bibitem{DRAmplitudes}
Critical amplitudes and geometric comparison in the {Derrida--Retaux}
  recursion.
\newblock
  \href{https://github.com/jackelinemontalvo221-cyber/derrida-retaux-criticality/blob/78276a4f774d9b5bccebddac46a4ede821e31cb3/11-W/critical-dr.pdf}{Working
  paper}, 2 December 2026.

\bibitem{DRNotes}
Critical behaviour of the {Derrida--Retaux} model.
\newblock Research notes in Chinese, 14 December, 2026.
\newblock {GitHub} repository
  \href{https://github.com/jackelinemontalvo221-cyber/derrida-retaux-criticality/tree/78276a4f774d9b5bccebddac46a4ede821e31cb3}{\texttt{jackelinemontalvo221-cyber/derrida-retaux-criticality}}.
  \href{https://github.com/jackelinemontalvo221-cyber/derrida-retaux-criticality/blob/78276a4f774d9b5bccebddac46a4ede821e31cb3/progress.md}{Index},
  \href{https://github.com/jackelinemontalvo221-cyber/derrida-retaux-criticality/blob/78276a4f774d9b5bccebddac46a4ede821e31cb3/61-\%E9\%98\%B6\%E6\%AE\%B5\%E6\%8A\%A5\%E5\%91\%8A-\%E4\%B8\%B4\%E7\%95\%8C\%E5\%BC\%80\%E6\%94\%BE\%E6\%A0\%91\%E4\%B8\%8E\%E8\%87\%AA\%E7\%94\%B1\%E8\%83\%BD\%E5\%B8\%B8\%E6\%95\%B0.md}{interim
  report} and notes
  \href{https://github.com/jackelinemontalvo221-cyber/derrida-retaux-criticality/blob/78276a4f774d9b5bccebddac46a4ede821e31cb3/22-H10-\%E4\%B8\%89\%E9\%98\%B6\%E5\%80\%BE\%E6\%96\%9C\%E7\%9F\%A9\%E4\%B8\%8B\%E7\%9A\%84\%E4\%B8\%B4\%E7\%95\%8C\%E6\%8C\%AF\%E5\%B9\%85.md}{H10},
  \href{https://github.com/jackelinemontalvo221-cyber/derrida-retaux-criticality/blob/78276a4f774d9b5bccebddac46a4ede821e31cb3/23-H11-\%E5\%AD\%98\%E6\%B4\%BB\%E5\%B0\%BE\%E5\%92\%8C\%E4\%B8\%8E\%E9\%80\%90\%E4\%BB\%A3\%E6\%8C\%AF\%E5\%B9\%85.md}{H11},
  \href{https://github.com/jackelinemontalvo221-cyber/derrida-retaux-criticality/blob/78276a4f774d9b5bccebddac46a4ede821e31cb3/50-H38-\%E4\%B8\%B4\%E7\%95\%8C\%E5\%BC\%80\%E6\%94\%BE\%E6\%A0\%91\%E7\%9A\%84\%E6\%A0\%87\%E5\%BA\%A6\%E6\%9E\%81\%E9\%99\%90.md}{H38},
  \href{https://github.com/jackelinemontalvo221-cyber/derrida-retaux-criticality/blob/78276a4f774d9b5bccebddac46a4ede821e31cb3/54-H42-\%E5\%8F\%B6\%E6\%B5\%8B\%E5\%BA\%A6\%E4\%B8\%8E\%E6\%95\%B4\%E6\%A0\%91\%E7\%9A\%84\%E8\%81\%94\%E5\%90\%88\%E6\%94\%B6\%E6\%95\%9B.md}{H42},
  \href{https://github.com/jackelinemontalvo221-cyber/derrida-retaux-criticality/blob/78276a4f774d9b5bccebddac46a4ede821e31cb3/58-H46-\%E5\%90\%91\%E4\%B8\%8A\%E5\%8D\%95\%E4\%BD\%8D\%E6\%89\%B0\%E5\%8A\%A8\%E7\%9A\%84\%E8\%BF\%91\%E4\%B8\%B4\%E7\%95\%8C\%E7\%AA\%97\%E5\%8F\%A3.md}{H46},
  \href{https://github.com/jackelinemontalvo221-cyber/derrida-retaux-criticality/blob/78276a4f774d9b5bccebddac46a4ede821e31cb3/59-H47-\%E6\%9C\%89\%E9\%99\%90\%E5\%B0\%BA\%E5\%BA\%A6\%E6\%94\%BE\%E5\%A4\%A7\%E4\%B8\%8E\%E8\%87\%AA\%E7\%94\%B1\%E8\%83\%BD\%E5\%B8\%B8\%E6\%95\%B0.md}{H47},
  \href{https://github.com/jackelinemontalvo221-cyber/derrida-retaux-criticality/blob/78276a4f774d9b5bccebddac46a4ede821e31cb3/62-H48-\%E6\%AC\%A1\%E4\%B8\%B4\%E7\%95\%8C\%E8\%A1\%B0\%E5\%87\%8F\%E7\%8E\%87\%E7\%9A\%84\%E4\%B8\%A4\%E4\%BE\%A7\%E4\%BC\%B0\%E8\%AE\%A1.md}{H48},
  \href{https://github.com/jackelinemontalvo221-cyber/derrida-retaux-criticality/blob/78276a4f774d9b5bccebddac46a4ede821e31cb3/67-H53-\%E6\%A0\%87\%E5\%87\%86\%E4\%BA\%8C\%E5\%8F\%89\%E8\%87\%AA\%E7\%94\%B1\%E8\%83\%BD\%E7\%9A\%84\%E5\%AF\%B9\%E6\%95\%B0\%E6\%AC\%A1\%E9\%A1\%B9\%E4\%B8\%8E\%E8\%BD\%AC\%E6\%8A\%98\%E6\%B3\%A2\%E5\%8A\%A8.md}{H53},
  \href{https://github.com/jackelinemontalvo221-cyber/derrida-retaux-criticality/blob/78276a4f774d9b5bccebddac46a4ede821e31cb3/82-H68-\%E7\%9B\%B8\%E4\%BD\%8D\%E5\%87\%BD\%E6\%95\%B0\%E6\%95\%B4\%E5\%91\%A8\%E6\%9C\%9F\%E5\%8F\%AA\%E6\%9C\%89\%E4\%B8\%A4\%E4\%B8\%AA\%E9\%A9\%BB\%E7\%82\%B9.md}{H68},
  \href{https://github.com/jackelinemontalvo221-cyber/derrida-retaux-criticality/blob/78276a4f774d9b5bccebddac46a4ede821e31cb3/83-H69-\%E6\%95\%B4\%E6\%95\%B0\%E7\%9B\%B8\%E4\%BD\%8D\%E5\%9F\%BA\%E5\%87\%86\%E7\%9A\%84\%E4\%BA\%8C\%E8\%BF\%9B\%E6\%8C\%AF\%E8\%8D\%A1\%E4\%B8\%8E\%E6\%9E\%81\%E9\%99\%90.md}{H69}
  and
  \href{https://github.com/jackelinemontalvo221-cyber/derrida-retaux-criticality/blob/78276a4f774d9b5bccebddac46a4ede821e31cb3/85-H71-\%E8\%87\%AA\%E7\%94\%B1\%E8\%83\%BD\%E7\%9A\%84\%E5\%AF\%BC\%E6\%95\%B0\%E7\%9B\%B8\%E4\%BD\%8D\%E4\%B8\%8E\%E4\%B9\%9D\%E9\%98\%B6\%E5\%8F\%98\%E5\%8F\%B7.md}{H71}.

\bibitem{DeepMindKL}
{Google DeepMind}.
\newblock Formalization of {Lotnikov} and {Kotova}, {Criticality} conditions in
  the {Derrida--Retaux} model with a random number of terms.
\newblock
  \href{https://github.com/google-deepmind/formal-papers-2025/blob/c35046c6f54f42487dcdc813a46d326f771723eb/arxiv/2502.02535/README.md}{Lean~4
  formalization and notes on amendments to arXiv:2502.02535v1}, 2026.

\bibitem{OMAChen}
{Open Math Agents}.
\newblock Decay of the mass at one in the binary {Derrida--Retaux} system.
\newblock
  \href{https://github.com/lefttosolve2/open-math-agents/blob/16dd1136348a02edc4db8a3eb5e5854613ce5293/proofs/arxiv-2405.09741.lean}{Lean~4
  proof} of {Chen}'s {Lemma}~4.4 in {arXiv:2405.09741v1}, 2026.
\newblock See also the
  \href{https://github.com/oneski/left-to-solve-dossiers/blob/f00a399112df5c782256b13c3c20d466b72821de/dossiers/arxiv-2405.09741.md}{Left
  to Solve dossier}.

\bibitem{BinaryDR}
{Math Research Skills}.
\newblock Fixed-binary {Derrida--Retaux} finite-law certificate.
\newblock
  \href{https://github.com/alizeisnotalice/Math-Research-Skills/blob/f2172ccec47d642207e422b581a038b2462fc7b2/skills/probability-nonlinear-law-dynamics/references/fixed-binary-derrida-retaux.md}{Identities
  and exact rational computations}, 2026.

\end{thebibliography}
\end{document}